\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\ifdefined\pdfglyphtounicode\pdfglyphtounicode{Eth}{0110}\fi
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en},unicode=true,pdfauthor={Santiago Pineda Montoya; Vedran Menđušić}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}

\newcommand{\rk}{\operatorname{rk}}

\newcommand{\im}{\operatorname{im}}

\newcommand{\tor}{\mathrm{tors}}
\newcommand{\abcproof}[1]{\hfill\textup{\small\hyperref[#1]{Proof in Section~\ref*{#1}.}}}
\tikzset{block/.style={draw,rounded corners=2pt,inner sep=4pt,align=center,font=\small,text width=38mm,minimum height=11mm},ext/.style={block,dashed,draw=citeblue},hyp/.style={block,draw=urlgreen,densely dotted,thick},main/.style={block,thick,fill=black!5},arr/.style={-{Stealth[length=2mm]},line width=.55pt}}
\newcommand{\legendtext}{\par\smallskip{\footnotesize Blue dashes mark external results. Green dots mark hypotheses. Thin borders mark internal steps and heavy borders mark main results. Arrows point to consequences.\par}}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\@setauthors}{\endtrivlist}{\par\smallskip{\normalfont\small Research manuscript\par}\endtrivlist}{}{\PackageError{common}{Author subtitle not inserted}{}}
\makeatother
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address{Independent researcher, Medellín, Colombia}
\author[V. Men\dj{}u\v{s}i\'{c}]{Vedran Men\dj{}u\v{s}i\'{c}}
\date{January 1, 2027.}
\allowdisplaybreaks[2]

\title[Equal sums of eighth powers]{Equal sums of eighth powers, exceptional octics and the distribution of hyperelliptic twists}
\hypersetup{pdftitle={Equal sums of eighth powers, exceptional octics and the distribution of hyperelliptic twists},pdfsubject={Research manuscript}}
\begin{document}
\begin{abstract}
We count normalized seven-full and eight-full sums on three exceptional plane octics. A single character of the elliptic parameter curve determines which points lift to a diagonal surface. Infinitely many nondegenerate equal sums of two eighth powers above these octics force every dyadic ramification index to be divisible by eight. We give an explicit example of minimal degree and construct \(\gg X^{1/2}\) degree-eight fields of absolute discriminant at most \(X\) supporting such infinitude without containing an eighth root of two.

For a number field \(F\) and a nonzero cross difference \(b=X_0^8-X_2^8\), let \(R_q(b)\) be the product of the norms of the primes at which \(q\nmid v(b)\). There are \(O_{F,\epsilon}(Y^{1/2+\epsilon})\) projective solutions with \(R_4(b)\le Y\). For \(R_2(b)\le Y\) we obtain \(O_{F,\epsilon}(Y^{1/3+\epsilon})\) when the relative height of \([X_0:X_2]\) is at most \(R_2(b)^{1/4}\). We also give moment estimates for unions of supports and state the radical hypotheses under which height restrictions can be removed.

Over a fixed number field we count distinct quadratic twists with a nonbranch point in a growing range of abscissa heights. For hyperelliptic double covers of \(\mathbb P^1_F\) of genus \(g\ge2\) whose branch orbits have size at most five, we obtain a main term of order \(Y^{1/(g+1)}\) and a power saving, with prescribed local square classes and ordering by discriminant norm. Almost every represented twist has one orbit of abscissae in this range. Assuming the fixed-field \(abc\) inequality, we remove the height cutoff for \(g\ge12\) with orbits of size at most five, for \(g\ge6\) with orbits of size at most four, or for \(g\ge4\) if all branch points are rational over the field.
We also determine the distribution of the least admissible height, uniformly in projective and local square class tests of modulus norm up to \(T^{2-\eta}\), where \(T=Y^{1/(2g+2)}\) and \(0<\eta<1\). Over the rationals the result extends to branch orbits of size six with a logarithmically growing height window and a logarithmic saving.
There we also allow simultaneous restrictions on
directions and on the signed squarefree integer.
For fixed tests of positive mass the tail of the limiting law
at \(Z\) is \(Z^{1-g}\) times a polynomial in \(\log Z\) of
degree \(\ell-1\), up to a power saving, where \(\ell\) counts
the irreducible factors over the base field. We determine the
moment threshold and the growth of the critical moment in
finite families. For fixed tests, counts of ramified primes
in disjoint sets with divergent root-weighted harmonic sums
have independent Gaussian limits after normalization, independent
also of the limiting least height. With moving tests
and intervals of least heights, we approximate in total
variation the entire vector of exterior ramification indicators
up to any subpower of \(T\), by conditioning on the exterior
square part. This range is sharp for the product model.

Assuming truncated Vojta on log resolutions of powers of the line,
we remove the height cutoff in the twist asymptotic and the local
laws for every genus \(g\ge2\) without restrictions on branch
orbits. Under this input, the count of ordered tuples of any fixed
length with union of odd supports of the cross differences of
norm at most \(Y\) is \(O_{F,\epsilon,j}(Y^{1/4+\epsilon})\),
where \(j\) is the tuple length.
For octics both conclusions also follow from the ordinary
canonical height inequality with empty boundary at points of
degree at most two on a single fivefold. For split octics
a threefold suffices for both conclusions.
On the exceptional elliptic images the fixed-field \(abc\)
inequality alone gives the leading constant for any nonempty
union of the three support tests.
\end{abstract}
\maketitle
\clearpage
\tableofcontents
\section{Introduction}
Write \(E:y^2=x^3+x+2\) and let \(O\) denote its origin. We study the three images of \(E\) given by the parametrization of Alp\"oge, Anonymous and Claude \cite{octgeom}. The distinction between these curves and the whole surface is essential. Their results on heights and equal sums \cite{octheight,octequal} motivate the question of which fields actually admit infinitely many lifts. On the exceptional curves all arguments below are independent of these external finiteness assertions. 

A normalized nondegenerate \(k\)-full tuple outside \(S\) is an ordered zero sum of four nonzero elements with first entry one, no vanishing pair and, at every finite place outside \(S\), each valuation either minimal or at least \(k\) above the minimum. Heights denoted by \(H\) are absolute multiplicative heights, with \(h=\log H\). For a point \(u\) over \(F\) we write \(H_F(u)=H(u)^{[F:\Q]}\) and \(h_F(u)=\log H_F(u)\). A bare size parameter \(H\) in a condition \(H_F(u)\le H\) always bounds the relative height. The symbols \(R_j(b)\) and \(T_j(b)\) denote the product of norms and the set, respectively, of finite places where \(j\) does not divide the normalized valuation of \(b\). We use \textup{(SH)} for the boundedness assertion for seven-full tuples off the three curves, \textup{(LG8)} for the low-genus curve bound and \textup{(ND)} for arithmetic non-density of the diagonal surface. Precise versions appear in Sections~\ref{sec:octic} and~\ref{sec:octicsurfaces}. A generating tuple is one whose coordinate ratios generate the field.

\begin{introtheorem}[Height and field of definition]\label{mainheight}
Let \(F\) be a number field, \(r=\rk E(F)>0\), \(S\) a finite set containing all dyadic places. For \(k=7,8\), among the nondegenerate normalized \(k\)-full tuples outside \(S\) the three octics of Section~\ref{sec:octic} contribute, up to absolute logarithmic height \(T\),
\[
 B_F T^{r/2}+O_F(1+T^{(r-1)/2}),
\]
with \(B_F\) given there. In the degree-\(2^m\) fields of the sextic construction in Corollary~\ref{cor:octprimitive}, \(\gg_F T^m\) such tuples generate \(F\). Under the height bound \textup{(SH)} of \cite{octheight}, the formula counts all such tuples with error \(O_{F,S}(1+T^{(r-1)/2})\). Under that input nondegenerate equal sums of two eighth powers are projectively finite over every abelian number field. Over any number field containing an eighth root of two they are infinite unconditionally.
The equal-sum conclusions use also Corollary~\ref{cor:octequal}. \abcproof{sec:octic}
\end{introtheorem}
\begin{introtheorem}[Sharp ramification obstruction for equal sums]\label{mainoctequal}
Let \(F\) be a number field. Consider projective points of
\[
 X_0^8+X_1^8=X_2^8+X_3^8,\quad
 X_0^8+X_1^8\ne0,\quad X_0^8\ne X_2^8,\quad X_0^8\ne X_3^8.
\]
If infinitely many have \([X_0^8:X_1^8:-X_2^8:-X_3^8]\) on the three curves of Lemma~\ref{lem:octgeom}, then every normalized dyadic valuation satisfies
\[
 8\mid v(2).
\]
The least possible degree for this infinitude is eight. It is attained over \(\Q(2^{1/4},\sqrt{4+\sqrt2})\), even though this field contains no eighth root of two. The restriction to those curves can be removed under \textup{(SH)} or the alternative inputs \textup{(LG8)} and \textup{(ND)} of Proposition~\ref{prop:octnd}.
See also Proposition~\ref{prop:octsharp}, Corollary~\ref{cor:octseed} and Proposition~\ref{prop:octnd}. \abcproof{octnew}
\end{introtheorem}

\begin{introtheorem}[Many fields of minimal degree]\label{manyfields}
Let the number field \(K\) contain a fourth root of two and fix a finite extension \(B/K\). The number of quadratic extensions \(L/K\) disjoint from \(B\) over \(K\), with absolute discriminant at most \(X\) and infinitely many nondegenerate equal sums above the first octic, is
\[
 \gg_{K,B} X^{1/2}.
\]
In particular at least this order of magnitude of pairwise nonisomorphic degree-eight fields over \(\Q\) have no eighth root of two and admit infinitely many such points generating the field.
\abcproof{pencil}
\end{introtheorem}

\begin{introtheorem}[Generating points in composita]\label{composita8}
Fix \(K,B\) as in Theorem~\ref{manyfields} and \(m\ge1\). There exists a family of multiquadratic \(L/K\) of degree \(2^m\), disjoint from \(B\) over \(K\), counted up to \(K\)-isomorphism, for which
\[
 \#\{L:|\operatorname{disc}L|\le X\}
 \sim c X^{1/2^m}(\log X)^{m-1},\qquad c>0 .
\]
For the elliptic curve \(E:y^2=x^3+x+2\) one has
\[
 r=\rk E(L)\ge\rk E(K)+m,\qquad
 \rk E(M)<r\quad(\Q\subseteq M\subsetneq L).
\]
The unconditional asymptotic of Proposition~\ref{prop:octsurfaces} for equal sums has positive leading constant and the same error when restricted to points generating \(L\) over \(\Q\). The field generated by a projective point is generated by its coordinate ratios. For \(K=\Q(2^{1/4})\) the family may be required to contain no eighth root of two.
\abcproof{proofcomposita8}
\end{introtheorem}

Theorem~\ref{pairbound} and Corollary~\ref{threepairs} concern a different ordering. The proof combines descent on cyclic covers with a count of relative scalars. The bound depends on the norms of primes where a partial sum fails divisibility of its valuation.

Corollary~\ref{octmean} gives a moment asymptotic for permitted supports even when either cross difference may be used. Theorem~\ref{orbittest} refines this count by recording which irreducible factor vanishes at each such prime. It suffices for finiteness to bound the contribution of one collection of factors of sufficiently large total degree. For equal sums, either \(X_0^4-X_2^4\) or \(X_0^4+X_2^4\) suffices with divisibility by four. The argument uses the count of rational directions in Lemma~\ref{fixedmarks}. It applies on the entire open set where the common value is nonzero, independently of any conjectural height bound.

Theorem~\ref{arbitrary11} treats support unions without assuming a factorization. For degree \(n\ge5\) and any divisor \(q>1\) of \(n\), the unrestricted argument uses the fixed-field radical inequality and gives exponent \(2(q-1)/(n(q-1)-2q)\) whenever this is less than one. The tuple step itself only needs a height bound on one direction.

The higher-dimensional truncated inequality \textup{(TVP)}
specified in Section~\ref{repsec21} gives an alternative route.
For a tuple we charge previously used primes only once across
all coordinates of an auxiliary power of the line.
Corollary~\ref{newcost21} then gives the unrestricted exponent
\(2/n\) in Theorem~\ref{arbitrary11} at every fixed order.
Proposition~\ref{full21} applies the same estimate to distinct
twists, retaining the full moving-modulus range. These deductions
require more than the one-dimensional inequality used earlier
in the proof strategy.

A second route uses a specific quadratic cover of a product
of lines. The single square root of the product of the values
charges the union of ramified primes, even in high dimension.
The canonical divisor after two blowups measures the approach
to the small diagonal. Proposition~\ref{covertuple24} and
Corollary~\ref{coverall24} need only the ordinary canonical
inequality of Section~\ref{coversec24}, on the same fivefold
for octics, at points of degree at most two. The dimension
is independent of the moment order and the desired error in
the exponent. On the exceptional images themselves,
Corollary~\ref{octjoint24} gives the leading support constant
from the fixed-field radical inequality alone.

\subsection{Two simultaneous divisibility budgets}
Fix a number field \(F\). All implied constants here may depend on \(F\).
For \(F\)-points of the projective locus
\(X_0^8-X_2^8=X_3^8-X_1^8=b\ne0\)
write \(U_a(X)\) for the nondyadic places with valuation of \(b\) not divisible by \(a\), for \(a=2,4\). Put \(D_a(X)=\prod_{v\in U_a(X)}Nv\) and \(D_a(\mathbf X)=\prod_{v\in\cup_i U_a(X_i)}Nv\) for an ordered tuple. These sets are independent of scalar representatives. For \(0\le\tau<3,\ j\ge1\) set
\[
 \alpha_j(\tau)=\min\left\{\frac{1+j\tau}{2},\
 1-\frac{3(3-\tau)}{7(3+(j-1)\tau)}\right\}.
\]

\begin{introtheorem}[Two unions and one restricted union]\label{double12}
For every fixed integer \(j\ge1\) and \(\epsilon>0\), without height restrictions, the number of ordered \(j\)-tuples with \(D_2(\mathbf X)\le Y,\ D_4(\mathbf X)\le Z\), where \(1\le Y\le Z\), is
\[
 \ll_{j,\epsilon}(YZ)^\epsilon
 \min\{Y,(Y^3Z)^{1/7},Z^{1/2}\}.
\]
For fixed \(B\ge1\) put \(\mathcal X(\tau,B)=
 \{X:D_4(X)\le B D_2(X)^{1+\tau}\}\). Then
\[
 \#\{\mathbf X\in\mathcal X(\tau,B)^j:D_2(\mathbf X)\le Y\}
 \ll_{j,\epsilon,\tau,B}Y^{\alpha_j(\tau)+\epsilon}.
\]
In particular, on any fixed set on which \(D_4(X)\ll_\eta D_2(X)^{1+\eta}\) for every \(\eta>0\), the exponent \(1/2+\epsilon\) works for every fixed \(j\).
\abcproof{doubleproof12}
\end{introtheorem}
The last condition controls the primes where the order is twice an odd number. It leaves the size of the coordinates unrestricted. Section~\ref{doubleproof12} gives the corresponding moment constants and a separate enlargement of the height range without the fourth-divisibility budget.

\subsection{Odd supports with several quartics}
Let \(P,Q\) be separable binary forms over the fixed number field \(F\)
of the same even degree \(n\). Suppose \(P\) has \(k\ge2\) pairwise
coprime quartic factors over \(F\). Consider projective points with
\(P(X_0,X_1)=Q(X_2,X_3)=b\ne0\). Set
\(U(X)=T_2(b)\), \(D(X)=R_2(b)\), \(u=[X_0:X_1]\).
For \(A\ge1,\ C_0\ge1\) take
\[
 \mathcal Y_A=\{X:\log(2H(u))\le C_0(\log(2D(X)))^A\}.
\]
If \(Q\) also has \(k\) such factors one can use the smaller
direction height. For a tuple, its multiplicity at a prime is the
number of its members whose support \(U(X)\) contains that prime.

\begin{introtheorem}[Rank cost and repeated primes]\label{rankcost13}
Fix an integer \(j\ge1\), \(1\le m\le j\), and \(\epsilon>0\).
The number of ordered tuples in \(\mathcal Y_A^j\) with union
product at most \(Y\) and prime multiplicities at most \(m\) is
\[
 \ll_{\epsilon,j,A,C_0} Y^{\gamma+\epsilon},\qquad
 \gamma=\max\left\{\frac1k,\frac{m(A-1)}{k-1+m(A-1)}\right\}.
\]
One can ignore any fixed finite set in the multiplicity test.
Taking \(m=j\) gives all tuples and the moment asymptotic of
Theorem~\ref{arbitrary11} for \(\mathcal Y_A\) with exponent
\(\alpha=\gamma\).
\abcproof{rankcostproof13}
\end{introtheorem}
For the octic difference and \(m=j\) this gives exponent one half
through \(A=1+1/j\). For disjoint odd supports the endpoint is two
at every order. Only odd supports are charged. The proof uses the
coefficient two in a two-descent bound and the saving from
specifying the exact number of new primes.

Corollary~\ref{free13} and Proposition~\ref{repeated13} give
height-free estimates when the supports contain many primes.
Proposition~\ref{weighted13} allows overlapping quartics together
with larger sets of roots. For a split form of even degree
\(n\ge6\), Corollary~\ref{splitweight13} gives exponent \(4/n\)
through \(A=1+1/m\).
The estimates do not remove the height condition on the full locus.

\subsection{Ordering the support tests}
Allow any two separable forms of the same even degree \(n\ge6\) on the
open surface above. On either side take a fixed factor \(G\) over
\(F\) of degree at least four. At a prime in \(U(X)\) outside
a fixed set \(S_0\) of bad primes, assign the prime to \(G\)
if \(G\) vanishes on the corresponding primitive direction modulo
that prime. Write \(U_G(X)\) for this subset. Take \(S_0\)
large enough for the roots to be distinct after unramified base
change, and the forms and factors to have unit content.
The full form is always available.

Define \(C_G(X)=1\) for degree at least five. For a quartic, take
the smooth double cover \(d y^2=G\) of the line in weighted
projective coordinates, where \(d\) represents the square class
of the value on the direction. Fix one representative and one
basis of the free quotient of its Jacobian over \(F\) per class,
before counting. If \(P'\) lies above the direction, write
\(b_i\) for the coordinates of the class \(2P'-H_0\) in this
basis, where \(H_0\) is a fiber divisor. Put
\(C_G(X)=\prod_i(1+|b_i|)\), with empty product one.
The direction lifts by construction. Changing the lift negates the
class since the two lifts sum to a fiber. Thus the cost is
well defined for the chosen bases.

For an ordered tuple allow a permutation of its members and a
choice of \(G_i\) on either side at each step. Use \(X_i\) in
the chosen order, put \(W_i=\bigcup_{l<i}U(X_l)\), and let
\[
 \mathcal C(\mathbf X)=
 \min\prod_{i=1}^j
 \left(C_{G_i}(X_i)\prod_{v\in U_{G_i}(X_i)\setminus W_i}Nv\right),
\]
the minimum being over the orders and choices just described.
Write \(D(\mathbf X)\) for the norm product on the union of
all supports. One can omit any quartic choices throughout.

\begin{introtheorem}[A count with adaptive tests]\label{adapt14}
For \(1\le Z\le Y\) the number of ordered \(j\)-tuples with
\(D(\mathbf X)\le Y\), \(\mathcal C(\mathbf X)\le Z\)
is \(O_{\epsilon,j}(Z Y^\epsilon)\), uniformly in the bases.
On any individual family with
\(\mathcal C(X)\le B D(X)^\theta\), \(0\le\theta<1\),
the union bound and moment formula of Theorem~\ref{arbitrary11}
hold at order \(j\) with exponent
\[
 \alpha=\frac{j\theta}{1+(j-1)\theta}.
\]
Here \(B\ge1\) and the forms and field are fixed. Neither estimate
assumes a bound on the direction heights.
\abcproof{adaptproof14}
\end{introtheorem}
The first estimate permits the best test to change when earlier
support primes are removed. The second does not require the
individual hypothesis to persist under such removals.

\subsection{Translated tests on the free quotient}
For each quartic and square class above let \(L\) be
the free Mordell--Weil lattice of its Jacobian with norm the
square root of the canonical height. Write \(r'\) for its rank.
Its \(i\)-th successive minimum \(\lambda_i\) is the least radius
containing \(i\) independent vectors in the closed ball about zero.
For \(r'=0\) use the empty list. Put
\[
 V_L(R)=\prod_{i=1}^{r'}\max(1,R/\lambda_i),\qquad R\ge0.
\]
Allow a fixed rule giving a nonempty list of at most \(M_0\)
centers in \(L\otimes\R\) for each test, twist and already
ordered prefix. The rule is fixed before counting and cannot
use the next point except through the test and twist.
For the vector \(u'\) of \(2P'-H_0\) define the cost
\[
 C_G^\circ(X\mid\text{prefix})=
 \min\{ C_G(X),\ \min_{\xi,\ \varepsilon=\pm1}
               V_L(\|\varepsilon u'-\xi\|)\},
\]
where \(\xi\) ranges over the centers. The entry \(C_G(X)\) may
be omitted for a rule independent of bases. Use cost one in
degrees at least five. Denote by \(\mathcal C^\circ\) the old
minimum with these replacements in the chosen order.

\begin{introtheorem}[Translated tests and fractional weights]\label{geom15}
The tuple bound in Theorem~\ref{adapt14} holds with
\(\mathcal C^\circ\), uniformly in the center rules for fixed
\(M_0\). Its individual-family implication holds for rules that
always include the empty-prefix centers.

Attach weights \(w_G\ge0\) of sum one to a fixed list of tests
on either side. For a family \(\mathcal X\) suppose each prime
of \(U(X)\) outside \(S_0\) belongs to tests of total weight
at most \(\rho<1\) for every \(X\in\mathcal X\).
If for each \(\eta>0\)
\[
 \prod_G C_G^\circ(X\mid\varnothing)^{w_G}
 \ll_\eta D(X)^\eta\qquad(X\in\mathcal X),
\]
then the union estimate and the moment formula in
Theorem~\ref{arbitrary11} hold at every fixed order with
exponent \(\rho\). Only the empty-prefix rule is needed here.
\abcproof{geomproof15}
\end{introtheorem}
In particular, two disjoint quartics with equal weights give the
half exponent even when their centers move with the twist. We do
not know this cost condition for all points of the octic surface.

\subsection{A saving inside the polynomial height range}
Write \(H_F\) for multiplicative height to the power \([F:\Q]\). For this statement take separable degree \(n\) forms \(P,Q\) over \(F\) with \(n\ge6\) even. On the projective surface \(P(X_0,X_1)=Q(X_2,X_3)=b\ne0\) put \(u=[X_0:X_1]\), let \(U(X)\) consist of the finite primes of odd order in \(b\), and write \(D(U)\) for the product of their norms. These tests are projectively invariant. The count concerns rational points over \(F\).

\begin{introtheorem}[Small factors and square divisors]\label{smallfactor16}
Let \(s\) be the largest degree of an irreducible factor of \(P\) over \(F\). Assume \(s\le5\) and take
\[
 \sigma=\begin{cases}
 8/7 & s=1,\\
 4/3 & 2\le s\le4,\\
 5/3 & s=5.
 \end{cases}
\]
Fix \(B\ge1,\ 1/n\le\beta<1/2\) and retain points satisfying
\(H_F(u)\le B D(U(X))^\beta\). Put
\[
 \tau=\max(2/n,\sigma\beta),\quad
 \rho=\frac{\tau}{1+\tau-2\beta},\qquad
 \gamma_j=\frac{j\tau\rho}{\rho+(j-1)\tau}.
\]
For every fixed integer \(j\ge1\) the number of ordered tuples with
\(D(\bigcup_i U(X_i))\le Y\) is \(O_{j,\epsilon}(Y^{\gamma_j+\epsilon})\) for every \(\epsilon>0\).
For \(n\ge8\), assuming the fixed-field radical inequality in Section~\ref{radical11} for every coefficient greater than one, the same bound holds without the height condition at the limiting value \(\beta=1/(n-4)\).
\abcproof{smallproof16}
\end{introtheorem}
For \(P=x^8-z^8\) this gives \(\gamma_j=2j/(5j+1)\) at \(\beta=1/4\), in particular \(1/3\) for one point and a bound strictly below \(2/5\) for every fixed tuple length. Here one can always use \(\sigma=4/3\). Over fields containing \(\mu_8\), the split estimate improves this to \(\gamma_j=4j/(11j+3)\), in particular \(2/7\) for one point. The proof counts the directions forced to have a large square divisor. For a quartic factor use a second quadratic twist. For a quintic, the five marked roots already give a hyperbolic cover after passage to the splitting field. This argument uses the ideal of a value at fixed content, avoiding any choice of square class for a projective value of odd degree. No uniformity in the coefficients is asserted.

\subsection{Distinct twists over a number field}\label{granintro17}
Consider a separable binary form \(P\in\mathcal O_F[x,z]\) of even degree \(n=2g+2\ge6\). One can make a form integral by multiplication by a square. For a direction \(u=[x:z]\) off the zero divisor, \(d(u)=[P(x,z)]\in F^\times/F^{\times2}\) is independent of the representative. Thus \(d(u)\) is the unique twist class of
\[
                 d y^2=P(t,1)
\]
with a nonbranch point above \(u\), using the other chart at infinity. Let \(A_P\) be the group of projective linear transformations over \(F\) with a matrix representative \(A\) satisfying \(P(Av)=c^2P(v)\) for some \(c\in F^\times\). The definition is independent of the representative. The group is finite since each permutation of the roots determines at most one projective transformation.

For \(Y\ge2\) write \(T=Y^{1/n}\). Count distinct classes \(d=d(u)\) with \(R_2(d)\le Y\) and \(H_F(u)\le T^a\), where \(a>1\) is fixed. At finitely many places prescribe local square classes \(\Sigma\) of nonzero values of \(P\). Write \(S_{P,\Sigma}(Y,a)\) for this count with these prescriptions. Here classes are distinguished in \(F^\times/F^{\times2}\), even if two of the underlying curves become isomorphic over \(F\) by changing the coordinate on the line. The direction at infinity can be omitted at a cost of at most one.

\begin{introtheorem}[Distinct quadratic twists with prescribed local classes]\label{gran16}
Let \(s\le5\) and \(\sigma\) be as in Theorem~\ref{smallfactor16}.
Assume \(1<a<2/\sigma\), so the upper endpoints are
\(7/4\) for split forms, \(3/2\) for \(2\le s\le4\) and \(6/5\) for \(s=5\).
Put \(b=[F:\Q]\), \(\delta=\min\{(a-1)/2,1/(200b)\}\) and
\(\kappa=\min\{\delta/4,(2-a\sigma)/2\}\). Then
\[
 S_{P,\Sigma}(Y,a)=
 \frac{c_{P,\Sigma}}{|A_P|}\,Y^{2/n}
 +O_{F,P,\Sigma,a}(Y^{(2-\kappa)/n}).
\]
The positive constant \(c_{P,\Sigma}\) is independent of \(a\) and is given by \eqref{const17}. All but \(O_{F,P,\Sigma,a}(Y^{(2-\kappa)/n})\) of these classes have exactly one full \(A_P\)-orbit of directions in the indicated height range, of size \(|A_P|\). The same conclusions hold for nontrivial classes when ordering by the norm of the relative discriminant of \(F(\sqrt d)/F\), with the adjustment in Corollary~\ref{disctwist17}.

Assume \(\mathrm{ABC}_F(\lambda)\) of Section~\ref{radical11} for all \(\lambda>1\). Then one can omit the height bound in both orderings if \(n\ge26\) with \(s\le5\), if \(n\ge14\) with factors of degree at most four, or if \(n\ge10\) with all factors linear over \(F\). In this unrestricted conclusion one can use \(\kappa=1/(800b)\).
\abcproof{granproof16}
\end{introtheorem}

Over \(\Q\) let \(f\in\Z[t]\) be squarefree over \(\Q\) of degree \(n\) or \(n-1\), and take \(P(x,z)=z^n f(x/z)\). A root at infinity in the second case has multiplicity one. Let \(S_f(Y,a)\) count both signs of the squarefree integer \(d\), with \(0<|d|\le Y\), for which there is a rational point with \(y\ne0\) and \(H(t)\le T^a\). Write \(V_P\) for the area of \(\{v\in\R^2:|P(v)|\le1\}\). For \(m\ge1\) let \(\delta_P(m)\) be the product over primes \(\ell\) of the Haar probabilities on \(\Z_\ell^2\) of
\[
 \min(v_\ell(x),v_\ell(z))=0,\qquad
 v_\ell(P(x,z))\in\{2v_\ell(m),2v_\ell(m)+1\}.
\]
With no local prescriptions, the formula becomes
\[
 S_f(Y,a)=\frac{V_P}{2|A_P|}
        \left(\sum_{m\ge1}m^{4/n}\delta_P(m)\right)Y^{2/n}
        +O_{P,a}(Y^{(2-\kappa)/n}).
\]
The unrestricted implication gives the asymptotic of Granville's Conjecture~1(ii) in the author manuscript of \cite{granville11}, with exponent \(1/(g+1)\), for the indicated classes of forms. Theorem~2 there assumes the radical inequality and treats rational points for products of distinct rational linear factors of degree at least \(25\) in total. Here the radical inequality enters only when removing the cutoff. For split octics the argument using just the fixed-field radical inequality leaves a gap. With a stronger input on powers of the line, Proposition~\ref{full21} removes the height restriction in all even degrees \(n\ge6\). The proof counts directions by the square part of the value, estimates the contribution of large heights, then removes coincidences between distinct directions. Counting one representative per symmetry orbit is essential to the constant.

Le Boudec \cite{minboudec18} considers the least canonical
height of a nontorsion point in elliptic twist families. Our
statistic is instead the relative height of a point on the base
line in genus at least two, subject to local tests.
For a related large-square estimate over \(\Q\), Gao \cite{gao17} gives an asymptotic for the probability that the square part of a linear form times an irreducible cubic exceeds a threshold on a primitive half-disk. That result tracks the change of scale of the linear factor. Here we need an upper bound uniform over small archimedean regions, followed by a count of distinct global square classes.

\subsection{The least height and moving local conditions}
Keep \(F,P,\Sigma,n,T\) and \(A_P\) as above. For \(Z>0\)
look for a direction with \(H_F(u)\le ZT\). The following extra
test is optional. Choose integral matrix representatives for \(A_P\),
using the identity for the identity element. Let \(\mathfrak q\)
be an ideal supported away from two, the determinants, the primes
of bad reduction of the form and the prescribed places. Choose
an arbitrary subset \(\Omega\) of
\[
 \mathbb P^1(\mathcal O_F/\mathfrak q)\times
 \prod_{\mathfrak p\mid\mathfrak q} F_{\mathfrak p}^{\times}/
                                 F_{\mathfrak p}^{\times2}.
\]
Here the projective coordinate is obtained by taking primitive
local coordinates at the prime powers of the modulus. For the unit
ideal the test space is a singleton. Require the reduction of
\(u\) and the indicated square classes of \(d(u)\) jointly to
belong to \(\Omega\). This includes tests for ramification at the
moving odd primes.

Over \(\Q\) one may append the residue of the signed squarefree
representative modulo any positive integer \(q_*\) and take
\(\Omega\) to be an arbitrary subset of the enlarged product.
This allows dependence between that residue, the direction and
the local classes. In particular the two moduli may share prime
factors. Taking the projective modulus to be the unit ideal
gives a test on the signed integer alone. Set \(q_*=1\)
in the absence of this extra test.
Write \(S(Y,Z;\Omega)\) for the number of distinct
classes meeting the height and local tests with \(R_2(d)\le Y\).
In particular the minimum height is taken among all directions
passing the tests, with an empty minimum interpreted as infinity.

\begin{introtheorem}[Uniform distribution of the least height]\label{height18}
Fix \(0<\eta<1\) and put \(Q=N\mathfrak q\).
Allow the moduli to vary subject to
\begin{equation}\label{joint19}
             Q q_*^2/\gcd(Q,q_*)\le T^{2-\eta}.
\end{equation}
This permits \(Q\le T^{2-\eta}\) in the
projective test alone and \(q_*\le T^{1-\eta/2}\) in the
signed integer test alone. There is an explicit coefficient
\(c(Z;\Omega)\) given by \eqref{heightconstant18}, independent
of \(T\) for fixed tests and \(Z\), such that
\[
 S(Y,Z;\Omega)=\frac{T^2}{|A_P|}c(Z;\Omega)+O(T^2 E(T)).
\]
The error is uniform in \(Z\), the modulus and the subset within
the following ranges.
\begin{enumerate}
\item Under the factor and exponent assumptions of
Theorem~\ref{gran16}, take \(0<Z\le T^{a-1}\) and
\(E(T)=T^{-\kappa'}\), where, for \(b=[F:\Q]\),
\[
 \delta'=\min\{(a-1)/2,\eta/(400b)\},\qquad
 \kappa'=\min\{\delta'/4,(2-a\sigma)/2\}.
\]
\item Over \(\Q\), if the largest factor degree is six,
fix \(0<\rho<0.35215\). Take \(0<Z\le(\log T)^\rho\) and
\[
 E(T)=(\log T)^{-(0.7043-2\rho)} .
\]
\end{enumerate}
In either case all but \(O(T^2 E(T))\) represented classes
have their qualifying directions in a single \(A_P\)-orbit
with trivial stabilizer. The tests may select just part of that orbit.
With no extra test,
\(c(Z;\Omega)=c_{P,\Sigma}+O(Z^{-1/2})\) for \(Z\ge1\).
\abcproof{heightproof18}
\end{introtheorem}

For example, in the rational case a signed modulus divisible by
the projective modulus \(Q\) costs just \(q_*^2\) on the left
of \eqref{joint19}. In that case the ordinary pair modulo
\(q_*\), if primitive there, already gives the projective
direction modulo \(Q\).

In particular every rational hyperelliptic model of genus two
in this setting admits an asymptotic at a growing cutoff, including
an irreducible sextic. At \(Z=(\log T)^{1/4}\), the error on
using the full coefficient without extra tests is
\(O(T^2(\log T)^{-1/8})\). By contrast, the displayed error
for the coefficient with its height dependence retained is
\(O(T^2(\log T)^{-0.2043})\) in the sextic case. The errors
are absolute. No relative estimate is asserted for sets of
arbitrarily small mass. Proposition~\ref{tail18} gives the exact
tail expansion for all fixed tests, including the joint rational
test. Corollary~\ref{empirical19} transfers this to moments of
the least height on finite families. For an irreducible sextic over \(\Q\), Corollary~\ref{logcut18}
improves the saving with the full coefficient to the exponent
\(0.7043/3\) by changing the cutoff.

\subsection{A ramification model with a moving conditioning event}
Keep the two ranges, fixed parameters and error \(E(T)\) of
Theorem~\ref{height18}. The main term will be a mixture of
independent local laws. The mixing variable is the square part of
a representative, retained outside the primes used in the tests.

For a direction of content \(\mathfrak c\), the ideal
\(\mathfrak m\) has local exponents
\(\lfloor v_{\mathfrak p}((P(x,z))\mathfrak c^{-n})/2\rfloor\).
Here \(\mathfrak c=(x,z)\) for integral coordinates.
Let \(S_T\) contain all primes of the test moduli and the fixed
exceptional primes, namely the finite prescriptions, the dyadic
and bad primes, those of norm at most \(n+1\), and those at
which one of the fixed symmetry matrices is noninvertible or
its scalar multiplier on \(P\) is not a unit. We may enlarge
\(S_T\) arbitrarily. Write \(\mathfrak m^\circ\) for the part
prime to \(S_T\). It is constant on an \(A_P\)-orbit.

Write \(W(d)\) for the least qualifying height divided by \(T\).
On classes with finite \(W(d)\), use a minimizing direction to
define \(\mathfrak m^\circ(d)\), breaking ties by any fixed order
on the countable set of directions. For a varying interval
\(I=(Z_-,Z_+]\), with \(0\le Z_-<Z_+\) and \(Z_+\) admissible in
Theorem~\ref{height18}, and any varying set of ideals \(\mathcal D\),
select classes by
\[
       R_2(d)\le Y,\quad W(d)\in I,\quad
                              \mathfrak m^\circ(d)\in\mathcal D.
\]
Let \(c_I(\mathfrak a)\) denote the contribution to
\(c(Z_+;\Omega)-c(Z_-;\Omega)\) from \(\mathfrak m^\circ=\mathfrak a\)
in \eqref{heightconstant18}, taking \(c(0;\Omega)=0\).
Put \(C_I=\sum_{\mathfrak a\in\mathcal D}c_I(\mathfrak a)\).
For \(\mathfrak p\notin S_T\) let \(q=N\mathfrak p\),
let \(s_{\mathfrak p}\) count projective roots in the residue field
and set
\[
 h_{\mathfrak p}=\frac{s_{\mathfrak p}(1-q^{-1})^2}{q},
 \qquad
 \pi_{\mathfrak p}(\mathfrak a)=
 \begin{cases}
 \displaystyle\frac{h_{\mathfrak p}}
 {1-q^{-2}-s_{\mathfrak p}(1-q^{-1})q^{-2}},
                             &\mathfrak p\nmid\mathfrak a,\\[5pt]
 1/(q+1),&\mathfrak p\mid\mathfrak a.
 \end{cases}
\]
Only ideals of positive weight matter. In particular a prime
without roots cannot divide such an ideal outside \(S_T\).
For \(y\ge3\) let \(B_y(d)\) be the set of primes outside
\(S_T\) of norm at most \(y\) with odd valuation on \(d\).
Let \(\mathbb P_{\mathfrak a,y}\) be the law on subsets of these
candidate primes with independent inclusion probabilities
\(\pi_{\mathfrak p}(\mathfrak a)\).

\begin{introtheorem}[Local ramification on distinct twists]\label{kub20}
Let \(N_I(\mathfrak a,B)\) count the selected classes with
\((\mathfrak m^\circ(d),B_y(d))=(\mathfrak a,B)\).
There exists \(c_0>0\) such that for \(3\le y\le T\) and
\(u=\log T/\log y\),
\[
 \sum_{\mathfrak a\in\mathcal D}\sum_B
 \left|\frac{|A_P|}{T^2}N_I(\mathfrak a,B)
       -c_I(\mathfrak a)\mathbb P_{\mathfrak a,y}(B)\right|
 \ll E(T)+ C_I\exp(-c_0 u\log(2+u)).
\]
The constants depend only on the fixed data of Theorem~\ref{height18}.
Consequently, if \(C_I/E(T)\to\infty\) and \(y=T^{o(1)}\), the
joint law for a uniform selected class approaches the indicated
mixture with weights \(c_I(\mathfrak a)/C_I\) in total variation.
\abcproof{kubproof20}
\end{introtheorem}

This includes shrinking intervals of least heights and
conditions of decreasing mass. The full vector approximation
can fail at every fixed positive power of \(T\), even without
moving tests. Corollaries~\ref{law20} and~\ref{limit20}
give the resulting normal and Poisson laws and the obstruction
at polynomial scale.

\section{Proof strategy and dependencies}
The distribution in Theorem~\ref{height18} uses the same
coincidence argument as Theorem~\ref{gran16}. Its added inputs
are the projective average in Lemma~\ref{proj18}, the orbit
union in \eqref{heightconstant18} and, for sextics over \(\Q\),
the separate large-prime estimate in Lemma~\ref{sextictail18}.
The radical input is needed only for the stated unrestricted
implications in the twist count.

For Theorem~\ref{kub20}, the finite sieve precedes the
comparison of local probabilities. This order is important
when only a logarithmic saving is available for large squares.
\begin{center}
\begin{tikzpicture}
\node[block] (a) at (-4.65,0) {Orbit and sieve bounds\\Theorem~\ref{height18}};
\node[block] (b) at (0,0) {Auxiliary residues\\Lemma~\ref{proj18}};
\node[block] (c) at (4.65,0) {Block sieve\\Lemma~\ref{block20}};
\node[main] (d) at (0,-2) {Ramification vector\\Theorem~\ref{kub20}};
\node[block] (e) at (0,-4) {Corollaries\\\ref{law20} and \ref{limit20}};
\draw[arr](a)--(d);
\draw[arr](b)--(d);
\draw[arr](c)--(d);
\draw[arr](d)--(e);
\end{tikzpicture}
\end{center}

\begin{center}
\begin{tikzpicture}
\node[block] (u) at (-4.65,0) {Square part and real size};
\node[block] (v) at (0,0) {Uniform tail beyond the natural scale};
\node[main] (w) at (4.65,0) {Quotient by rational symmetries};
\draw[arr](u)--(v);
\draw[arr](v)--(w);
\end{tikzpicture}
\end{center}
\begin{center}
\begin{tikzpicture}
\node[block] (u) at (-4.65,0) {Local projective separation};
\node[block] (v) at (0,0) {Large squares or a quartic twist};
\node[main] (w) at (4.65,0) {Interpolate old and new costs};
\draw[arr](u)--(v);
\draw[arr](v)--(w);
\end{tikzpicture}
\end{center}
\begin{center}
\begin{tikzpicture}
\node[block] (u) at (-4.65,0) {Quartic descent\\Theorem~\ref{adapt14}};
\node[block] (v) at (0,0) {Translated balls\\Lemma~\ref{minima15}};
\node[main] (w) at (4.65,0) {Weighted tests\\Theorem~\ref{geom15}};
\draw[arr](u)--(v);
\draw[arr](v)--(w);
\end{tikzpicture}
\end{center}
\begin{center}
\begin{tikzpicture}
\node[ext] (a) at (-4.65,0) {Marked directions\\Theorem~\ref{orbittest}};
\node[block] (b) at (0,0) {Free coordinates\\Lemma~\ref{tworank13}};
\node[main] (c) at (4.65,0) {Ordered supports\\Theorem~\ref{adapt14}};
\draw[arr](a)--(b);
\draw[arr](b)--(c);
\end{tikzpicture}
\end{center}

\begin{center}
\begin{tikzpicture}
\node[ext] (a) at (-4.65,0) {Two-descent\\Lemma~\ref{tworank13}};
\node[block] (b) at (0,0) {New primes\\and packing};
\node[main] (c) at (4.65,0) {Odd unions\\Theorem~\ref{rankcost13}};
\draw[arr](a)--(b);
\draw[arr](b)--(c);
\end{tikzpicture}
\end{center}

\begin{center}
\begin{tikzpicture}
\node[block] (a) at (-4.65,0) {Local costs\\Prop.~\ref{mixed9}};
\node[block] (b) at (0,0) {Two unions\\Theorem~\ref{double12}};
\node[main] (c) at (4.65,0) {Moments\\Cor.~\ref{budget12}};
\draw[arr](a)--(b);
\draw[arr](b)--(c);
\end{tikzpicture}
\end{center}
Here Lemma~\ref{pairdescent} bounds the second direction. The separate height result, Proposition~\ref{slow12}, uses Proposition~\ref{logwindow10}.
\begin{center}
\begin{tikzpicture}
\node[hyp] (a) at (-4.6,0) {External radical\\Prop.~\ref{abcsource11}};
\node[block] (b) at (0,0) {Height bound\\Lemma~\ref{belyi11}};
\node[block] (c) at (4.6,0) {Old primes\\Lemma~\ref{lattice11}};
\node[block] (d) at (-4.6,-1.8) {Second direction\\Lemma~\ref{pairdescent}};
\node[main] (e) at (0,-1.8) {Support unions\\Theorem~\ref{arbitrary11}};
\foreach \s/\t in {a/b,b/e,c/e,d/e}
\draw[arr](\s)--(\t);
\end{tikzpicture}
\end{center}
\begin{center}
\begin{tikzpicture}
\node[ext] (a) at (-4.6,0) {Parametrization\\\cite{octgeom}};
\node[block] (b) at (0,0) {Normalization\\Lemma~\ref{lem:octgeom}};
\node[block] (c) at (4.6,0) {Local orders\\Lemma~\ref{lem:octlocal}};
\node[hyp] (d) at (-4.6,-1.8) {Height input\\(SH)};
\node[block] (e) at (0,-1.8) {Lattice count\\Prop.~\ref{prop:octasym}};
\node[main] (f) at (4.6,-1.8) {Octic count\\Theorem~\ref{mainheight}};
\node[block] (g) at (-2.3,-3.6) {Total count\\Cor.~\ref{cor:octtotal}};
\node[block] (h) at (2.3,-3.6) {Generating tuples\\Cor.~\ref{cor:octprimitive}};
\foreach \s/\t in {a/b,b/c,b/e,c/e,e/f,d/g,e/g,e/h}
\draw[arr](\s)--(\t);
\end{tikzpicture}
\legendtext
\end{center}
\subsection{Equal sums and diagonal surfaces}
\begin{center}
\begin{tikzpicture}
\node[block] (a) at (-4.6,0) {Cosets\\Lemma~\ref{lem:octcosets}};
\node[block] (b) at (0,0) {Diagonal count\\Prop.~\ref{prop:octsurfaces}};
\node[hyp] (c) at (4.6,0) {Height input\\(SH)};
\node[block] (d) at (-4.6,-1.85) {Character\\Lemma~\ref{lem:octchar}};
\node[block] (e) at (0,-1.85) {Exact lists\\Prop.~\ref{prop:octclasses}};
\node[block] (f) at (4.6,-1.85) {First obstruction\\Cor.~\ref{cor:octequal}};
\node[block] (g) at (-4.6,-3.7) {Degree four covers\\Prop.~\ref{prop:octnd}};
\node[block] (h) at (0,-3.7) {Dyadic test\\Prop.~\ref{prop:octsharp}};
\node[block] (i) at (4.6,-3.7) {Quadratic seed\\Cor.~\ref{cor:octseed}};
\node[hyp] (l) at (-4.6,-5.55) {(LG8) and (ND)\\Prop.~\ref{prop:octnd}};
\node[main] (j) at (0,-5.55) {Equal sums\\Theorem~\ref{mainoctequal}};
\foreach \s/\t in {a/b,a/d,b/e,b/f,c/f,d/e,d/g,e/h,h/i,h/j,i/j}
\draw[arr](\s)--(\t);
\draw[arr](g)--(j);
\draw[arr](l)--(j);
\end{tikzpicture}
\legendtext
\end{center}
The two external routes concern only the passage to the entire surface.

For positive rank over a field containing \(\sqrt2\), it suffices to consider the rational point \((0,4)\) of \(Y^2=X^3+4X+16\). Its double has abscissa \(1/4\), hence infinite order by Nagell--Lutz \cite{silver}. This twist becomes isomorphic to \(E\) over that field. The count in Theorem~\ref{manyfields} combines the first coefficient list with Lemma~\ref{conics} and Proposition~\ref{cone7}.

\subsection{Ordering by exceptional primes}
\begin{center}
\begin{tikzpicture}
\node[block] (a) at (-4.6,0) {Marked points\\Lemma~\ref{fixedmarks}};
\node[block] (b) at (0,0) {Local factors\\Section~\ref{orbsec}};
\node[block] (c) at (4.6,0) {Cyclic covers\\Lemma~\ref{pairdescent}};
\node[block] (d) at (-4.6,-1.8) {First direction\\selected roots};
\node[block] (e) at (0,-1.8) {Averaging\\over root orbits};
\node[block] (f) at (4.6,-1.8) {Second direction\\fixed twist};
\node[main] (g) at (0,-3.6) {Orbit bound\\Theorem~\ref{orbittest}};
\node[block] (h) at (-4.6,-3.6) {Split forms\\Cor.~\ref{orbitsplit}};
\node[block] (i) at (4.6,-3.6) {Equal sums\\Cor.~\ref{orbitequal}};
\foreach \s/\t in {a/d,b/d,b/e,c/f,d/g,e/g,f/g,g/h,g/i}
\draw[arr](\s)--(\t);
\end{tikzpicture}
\legendtext
\end{center}
Only the first direction requires the estimate for selected marks. Once this direction is known, it determines the twist of the second cover. Proposition~\ref{mixed9} applies the same marked-point bound with orders two and four in a single test. Proposition~\ref{longheight9} combines that test with Lemma~\ref{dir7}. Proposition~\ref{logwindow10} uses Lemma~\ref{dir7} and an independent large-support estimate. Proposition~\ref{abcwindow10} separates the external radical hypothesis from these bounds. The averaging step is needed for the exponent in the norm bound and can be omitted for finiteness.

\section{Quantitative seven-full and eight-full sums}\label{sec:octic}

We use the explicit parametrization recorded in \cite{octgeom} by Alp\"oge, Anonymous and Claude. We give the geometric and local arguments here, so that the construction and the lower bounds need no external height or infinitude assertion. The upper bounds below use only the height input specified at the end of the section.

For any number field \(F\), let \(S\) be any finite set of finite places, now allowed to omit dyadic places. For \(k=7,8\) let \(\mathcal U_k(F,S)\) be the ordered quadruples \(a\in(F^\times)^4\) with \(a_0=1\), \(\sum_i a_i=0\), no vanishing pair sum, and
\[
 v(a_i)-\min_j v(a_j)\in\{0\}\cup\Z_{\ge k}\qquad(v\notin S,\ 0\le i\le3).
\]
Here \(v\) is normalized to have value group \(\Z\). Write \(N_k(F,S;T)\) for the number with absolute logarithmic projective height at most \(T\). Say that \(a\) generates \(F\) when \(\Q(a_1,a_2,a_3)=F\). We count ordered tuples, so the three different curves below are relevant even after normalization.

\subsection{Three explicit octics}
On the smooth projective curve \(E:y^2=x^3+x+2\), with origin \(O\), consider
\[
 \phi(x,y)=[(x^2+3-2y)^2:(x^2+3+2y)^2:-2(x+1)^4:-32].
\]
Write \(u_0,\ldots,u_3\) for the displayed entries and let \(\tau_j\) interchange positions \(1,j\) for \(j=1,2,3\), including the identity when \(j=1\). Set \(C_j=(\tau_j\phi)(E)\). For homogeneous coordinates \(u\) put
\[
 P=u_0u_1,\qquad D=u_2u_3,\qquad M=(u_0-u_1)^2-4D
\]
and define
\begin{align*}
 \mathcal O(u)=M^4-PD\big(&5248M^2+81920M(P+D)\\
                          &+262144(P^2+D^2)+192512PD\big).
\end{align*}

\begin{lemma}[Normalization of the three octics]\label{lem:octgeom}
Each \(\tau_j\phi\) is the normalization of the geometrically irreducible plane octic defined by \(\sum u_i=0\) and \(\mathcal O(\tau_j u)=0\). The three images are distinct. On each image, all but finitely many points have nonzero entries and no vanishing pair sum. For all \(Q\in E(\overline{\Q})\),
\[
 h(\tau_j\phi(Q))=8\widehat h(Q)+O_E(1),
\]
where \(\widehat h=\frac12 h(x)+O_E(1)\) is the absolute canonical height.
\end{lemma}
\begin{proof}
The four entries sum to zero by the equation of \(E\). The first three have poles of order eight at \(O\), and the fourth is constant. As sections of \(\mathcal O_E(8O)\) they have no common zero, including at \(O\), where \(\phi(O)=[1:1:-2:0]\). Consequently \(\phi\) is a morphism with pullback of the hyperplane bundle equal to \(\mathcal O_E(8O)\). This also proves the height estimate by functoriality of heights and \(x^*\mathcal O_{\mathbb P^1}(1)=\mathcal O_E(2O)\), using the canonical height comparison \cite[Ch.~VIII]{silver}.

On the chart with \(u_3=-32\) the image field contains \((x+1)^4\) and \((u_1-u_0)^2/64=(x^2+3)^2(x^3+x+2)\). Inside \(\overline{\Q}(x)\) these two functions generate the whole field since the degree of the extension over the subfield they generate divides both 4 and 7. The identical argument works over \(\Q\). The difference \(u_1-u_0=8(x^2+3)y\) then recovers \(y\). This proves birationality, and hence the image has degree eight.

For completeness, \((x^2+3-2y)(x^2+3+2y)=(x-1)^4\). On substituting into the equation of the octic one finds
\[
 P=(x-1)^8,\qquad D=64(x+1)^4,\qquad
 M=64(x-1)^2(x+1)(x^2+7)(x^2+x+2).
\]
For the cancellation put \(a=(x-1)^2\), \(b=x+1\), \(c=ab\) and \(T_0=(x^2+7)(x^2+x+2)\).
Then \(P=a^4,\ D=64b^4,\ PD=64c^4,\ M=64cT_0\), and substitution gives
\[
 \mathcal O(\phi)=64^4c^4
 \big((T_0^2+9c^2)^2-(10cT_0+P+D)^2\big).
\]
Indeed \(T_0-5c=a^2+8b^2\), so \((T_0-5c)^2=P+D+16c^2\)
and the difference of squares vanishes identically, including at \(c=0\).
On the plane, \(\mathcal O(0,1,1,-2)=6561\), so the nonzero equation of degree eight cuts out precisely the irreducible image of degree eight. A nonconstant morphism from a smooth projective curve to its image is finite, proving the normalization assertion. At \(\phi(O)\) the two other equations take value \(6561\), and \(\mathcal O(\tau_3\tau_2\phi(O))=6561\) as well, proving distinctness. Evaluation at \(x=0,\ y=\sqrt2\) gives \((17-12\sqrt2,17+12\sqrt2,-2,-32)\), which avoids all forbidden hyperplanes. Thus each exclusion removes only finitely many points.
\end{proof}

\subsection{Local divisibility and the dyadic test}
\begin{lemma}[Local valuations on the octics]\label{lem:octlocal}
Take \(Q=(x,y)\in E(F)\) with all four displayed entries nonzero.
\begin{enumerate}
\item At any nondyadic place the four normalized valuations belong to \(8\Z_{\ge0}\).
\item At a dyadic place write \(e=v(2)\). If \(e<k\), the \(k\)-full condition is equivalent to
\[
 4\mid e,\qquad v(x-1)=5e/4 .
\]
In that case every normalized valuation is zero. If \(e\ge k\), the \(k\)-full condition holds on a neighborhood of \(O\) away from the zero coordinates.
\end{enumerate}
These conclusions are unchanged by the permutations \(\tau_j\).
\end{lemma}
\begin{proof}
At any finite place with \(v(x)<0\), the curve equation gives \(v(x)=-2b\), \(v(y)=-3b\) for an integer \(b>0\). With \(e=v(2)\), the normalized valuations are \(0,0,e,5e+8b\). This settles that case, including the assertion near \(O\).

Suppose \(x\) is integral, hence so is \(y\). At an odd place the fourth coordinate is a unit. If either \(x^2+3\pm2y\) vanishes modulo the place, the product identity forces \(x\equiv1\), \(y\equiv\pm2\). The other factor is a unit, so the vanishing factor has valuation \(4v(x-1)\). If \(x+1\) vanishes modulo the place, its cofactor \(x^2-x+2\) in \(y^2\) is a unit, giving \(v(x+1)=2v(y)\). This proves the first assertion.

Now suppose \(e>0\), and put \(z=x+1,\ t=v(z)\). We have \(x^2+3=z^2-2z+4\) and \(y^2=z(z^2-3z+4)\). If \(t<e\), then \(v(y)\ge t\), with equality for \(0<t<e\). This follows from the three terms in \(z^2-3z+4\). Even at \(t=0\), \(v(2y)\ge e+t>2t=v(x^2+3)\). Hence the valuations of the four entries are \(4t,4t,e+4t,5e\). If \(t>e\), then \(v(y)>e\), and the valuations are \(4e,4e,e+4t,5e\). In either case a positive gap \(e\) from the minimum excludes \(e<k\).

For \(t=e\) write \(z=2s,\ y=2w\). Both \(s,w\) are units since \(w^2=s(2s^2-3s+2)\). With \(A=s^2-s+1\) the first two valuations are \(4e+2v(A\pm w)\) and the last two are \(5e\). Here
\[
 (A-w)(A+w)=(s-1)^4,\qquad (A+w)-(A-w)=2w .
\]
Let \(b=\min v(A\pm w)\le e\). The gap \(\lvert2b-e\rvert\) is a normalized valuation and is at most \(e\). For \(e<k\) it must vanish. Then \(b=e/2<e\), so both valuations \(v(A\pm w)\) equal \(e/2\) and \(v(s-1)=e/4\). Conversely, \(v(x-1)=5e/4\) forces \(t=e\) and \(v(s-1)=e/4\). The two valuations have sum \(e\), hence minimum less than \(e\), and the difference identity forces equality. All four entry valuations are \(5e\).
\end{proof}

\subsection{The height asymptotic}
At any dyadic \(v\notin S\), let \(U_{k,v}\) be the subset of \(E(F_v)\) on which every normalized valuation of \(\phi\) is zero or at least \(k\), with a zero coordinate given valuation \(+\infty\) for this local test only. This is a compact open set. Indeed, in a projective chart normalized at a coordinate of minimum valuation, the allowed ratios belong to \(\mathcal O_v^\times\cup\mathfrak p_v^k\), a closed and open condition. The excluded global zeros will still be removed. Let \(\delta_k\) be the proportion of the diagonal group \(E(F)\) satisfying all these tests, defined as follows. In the product of the local groups, the product of the \(U_{k,v}\) is a union of cosets of a common open subgroup, by compactness and the local formal group neighborhoods of the identity. Take the fraction of the finite image of \(E(F)\) in the resulting quotient lying in that union. Refining the subgroup preserves the fraction. If no such place occurs, \(\delta_k=1\).

Write \(r=\rk E(F)\), \(w_F=\#E(F)_{\tor}\), and let \(R_F\) be the determinant on a free basis of the pairing
\[
 (Q,Q')\longmapsto \tfrac12\big(\widehat h(Q+Q')-\widehat h(Q)-\widehat h(Q')\big).
\]
For \(r>0\) put
\[
 B_F=\frac{3w_F\,\pi^{r/2}}{8^{r/2}\Gamma(1+r/2)\sqrt{R_F}}.
\]
Denote by \(N_k^{\mathrm{oct}}(F,S;T)\) the contribution to \(N_k(F,S;T)\) from the union of the three octics.

\begin{proposition}[Counting the octic contribution]\label{prop:octasym}
For \(k=7,8\) and \(r>0\) one has unconditionally
\[
 N_k^{\mathrm{oct}}(F,S;T)=
 \delta_k B_F T^{r/2}+O_{F,S}\big(1+T^{(r-1)/2}\big).
\]
For \(r=0\) or \(\delta_k=0\) the contribution is finite. If \(r>0\) and every proper subfield \(F'\subset F\) has \(\rk E(F')<r\), the formula with the same main term and error holds when only tuples generating \(F\) are counted on the octics. In particular the unrestricted total count is bounded below by the corresponding octic count.
\end{proposition}
\begin{proof}
The normalizations are isomorphisms outside finitely many geometric points. The three curves intersect pairwise in finite sets. Removing these exceptional points and the forbidden hyperplanes costs \(O(1)\). Each remaining \(F\)-point has a unique \(F\)-rational preimage on its corresponding copy, since the inverse is defined over \(\Q\). Projective normalization \(a_0=1\) is unique. By Lemma~\ref{lem:octlocal} the only remaining restrictions are the dyadic tests, identical on the three copies.

Choose a splitting \(E(F)\simeq\Z^r\oplus E(F)_{\tor}\). On the free factor the canonical height is the positive definite quadratic form with determinant \(R_F\). For each torsion class the finite quotient above imposes a union of translates of a fixed finite-index sublattice. For a sublattice of index \(q\) each translate in \(\widehat h\le Y\) contributes
\[
 \frac{\pi^{r/2}Y^{r/2}}{q\,\Gamma(1+r/2)\sqrt{R_F}}
 +O_{F,q}(1+Y^{(r-1)/2}).
\]
Indeed, tile by fundamental parallelepipeds. The cells meeting the boundary lie in a shell of bounded thickness in the norm \(\sqrt{\widehat h}\), giving the error by subtraction of two volumes. Summing over the allowed translates and torsion elements multiplies the unrestricted free-lattice main term by \(w_F\delta_k\), as each element of the finite image has equally many representatives modulo a common sublattice. Lemma~\ref{lem:octgeom} sandwiches the height cutoff between \(Y=(T\pm O_E(1))/8\). The shifts fit in the stated error. Summing the three copies proves the formula. If no allowed coset exists or the group is finite, the octic contribution is bounded.

Away from the same finite exceptional set, a tuple defined over a proper subfield has its preimage over that subfield. There are only finitely many intermediate fields in a number field, by passage to a normal closure. The point count over each of smaller rank is \(O_F(1+T^{(r-1)/2})\), even without local restrictions. This proves the generating assertion.
\end{proof}

\begin{corollary}[Generating points without a rank drop]\label{allprimitive}
Suppose \(r>0\). In Proposition~\ref{prop:octasym} one can always count just the generating tuples by replacing \(\delta_k\) by the following fraction. For each proper intermediate field \(M\) with \(\rk E(M)=r\), mark the subgroup \(E(M)\subset E(F)\). In a common finite quotient of \(E(F)\) detecting the dyadic tests and all these subgroups, take the proportion passing the tests and lying in none of the marked subgroups. A zero proportion implies finiteness of generating tuples on the three curves.
\end{corollary}
\begin{proof}
Each marked subgroup has finite index by finite generation and equality of ranks. Intersect them with the kernel of the finite local test map. Membership in each subgroup and all tests is constant on translates of this intersection. Away from the exceptional points of the normalization, descent to a subfield is equivalent to descent of the unique preimage. Count retained cosets by the lattice argument above. The finitely many lower-rank subfields contribute only to the error. If the proportion vanishes, every permitted preimage descends and only the finite exceptional set can contribute.
\end{proof}

\subsection{Two multiquadratic families}
Fix \(m\ge1\). In the cubic construction take \(t_i=112n_i+16\) with \(n_i\) positive integers and put \(d_i=t_i^3+t_i+2\). In the sextic construction of Rubin and Silverberg \cite[Corollary~3.3]{rs}, take \(m\) pairs of positive integers \(u_i>4v_i\) congruent to \((15,1)\) modulo \(128\cdot3\cdot7\). For each pair, suppressing the index, put
\[
 B=u^2+4v^2,\quad C_\pm=B\pm3uv,\quad C=C_+C_-,\quad G=BC,\quad d=3G/16.
\]
Require in both cases that the classes of the \(d_i\) be independent modulo rational squares. In the sextic case also require for each pair that two primes outside \(42\) divide respectively \(B\) and \(C\) exactly once and miss the other factor. These conditions include the subfamilies with squarefree product of the \(d_i/2\) in the cubic case, or of the \(G_i/16\) in the sextic case. Indeed \(d_i/2\) in the first case is odd and greater than one. In the second, the prescribed residues give \(B\) odd, \(v_2(C_+)=1,\ v_2(C_-)=3\), with \(B,C/16\) prime to \(42\) and greater than one.

These local requirements give infinitely many fields for each \(m\). At distinct large primes splitting completely in the splitting fields of the relevant polynomials (use \(v=1\) for the sextic), prescribe a simple root of the designated factor and lift it to a nonroot modulo the prime squared. Prescribe nonroots in every other block. The Chinese remainder theorem allows these conditions together with the original progressions and size inequalities. Each generator then has a prime of odd valuation absent from all the others, proving independence. Taking such primes outside the ramification of any finite list of previous fields gives new fields.

\begin{corollary}[Generating solutions in both families]\label{cor:octprimitive}
Let \(F=\Q(\sqrt{d_1},\ldots,\sqrt{d_m})\) in either construction and let \(k=7,8\). If \(S\) contains every dyadic place, the number of generating tuples on the three curves through logarithmic height \(T\) is \(\gg_F T^{m/2}\) in the cubic case and \(\gg_F T^m\) in the sextic case. If any dyadic place is omitted, the octic contribution is finite.
\end{corollary}
\begin{proof}
We count independent rational points on the twists \(E^d:Y^2=X^3+d^2X+2d^3\). For the cubic, \(P=(dt,d^2)\) has infinite order since \(X(2P)=(3t^2+1)^2/4-2dt\) is nonintegral, by Nagell--Lutz.

For the sextic, translate \(E^d\) by putting \(x=X+d\), \(y=Y\). The equation is \(y^2=x(x^2-3dx+4d^2)\). More generally let \(d=3G/L^2\) with \(L\) a positive integer. Direct substitution gives the points
\[
 P=\left(\frac{dB}{3v^2},\frac{Ld^2}{9v^3}\right),\qquad
 Q=\left(\frac{4dB}{3u^2},\frac{8Ld^2}{9u^3}\right).
\]
We use \(L=4\) here. For any such \(L\) the following test suffices. One prime outside \(42L\) divides \(B\) exactly once and misses \(C\), and another divides \(C\) exactly once and misses \(B\). These conditions hold in our family.

Write \(\alpha,\beta=(3\pm\sqrt{-7})/2\), so \(\alpha\beta=4\), and set \(T=(0,0)\). Over \(J=\Q(\sqrt{-7})\), the Kummer maps \(\delta_r\) for roots \(r=0,\alpha d,\beta d\) send a point to the square class of \(x-r\), with value 1 at the origin and \(\prod_{r'\ne r}(r-r')\) at \((r,0)\). They are homomorphisms killing doubles by the standard full two-descent \cite[Ch.~X]{silver}. In \(J^\times/J^{\times2}\) one has
\[
 \delta_0(P)=\delta_0(Q)=C,\quad \delta_0(T)=1,\qquad
 \delta_{\alpha d}(P+Q)=-C,\quad \delta_{\alpha d}(T)=-\alpha d .
\]
Indeed \(4-3\alpha=-\alpha^2\) and
\((u^2-\alpha^2v^2)(u^2-\beta^2v^2)=C\). The selected primes are unramified in \(J\), and \(\alpha\) is a unit there. At the prime of \(C\) the first character excludes a relation modulo doubles using exactly one of \(P,Q\). At the prime of \(B\) the second excludes both \(T\) and \(P+Q+T\) as doubles. The prime of \(C\) also excludes \(P+Q\) as a double. Thus \(P,Q,T\) are independent modulo doubles over \(\Q\). The rational two-torsion has order two, so the finite torsion contributes exactly one dimension modulo doubles, already accounted for by \(T\). Hence \(P,Q\) are independent modulo torsion.

The twist isomorphisms place these points in the character spaces for the individual square roots in \(E(F)\otimes\Q\). Distinct characters give independent subspaces by the character projectors. Every proper subfield omits at least one generating character and hence has strictly lower rank. Proposition~\ref{prop:octasym} now gives the lower bounds with \(\delta_k=1\). In the cubic case \(d_i/2\equiv1\bmod8\), so all dyadic completions are \(\Q_2(\sqrt2)\). In the sextic case \(d_i\equiv1\bmod8\), so they are \(\Q_2\). The last assertion follows from Lemma~\ref{lem:octlocal}.
\end{proof}

\subsection{The single external height input for the total count}
For nonnegative integers \(m,n\) use the Ackermann function defined by
\[
 \begin{aligned}
 \operatorname{ack}(0,n)&=n+1,\qquad
 \operatorname{ack}(m+1,0)=\operatorname{ack}(m,1),\\
 \operatorname{ack}(m+1,n+1)&=\operatorname{ack}(m,\operatorname{ack}(m+1,n)).
 \end{aligned}
\]
We state separately the input \textup{(SH)} of \cite{octheight}, named \texttt{SevenFullHeightBound} in the independent edition. For a degree \(d_F\) number field and \emph{any} finite set \(S\) of finite places, a nondegenerate four-term zero sum seven-full outside \(S\) is on one of \(C_1,C_2,C_3\), or its projective logarithmic height in the normalization of that statement is at most
\[
 \operatorname{ack}(13,28)\sum_{v\in S}\log N v+
 \operatorname{ack}(13,d_F+28)(1+\log|\operatorname{disc}F|).
\]
Only boundedness for fixed \(F,S\) is needed, so rescaling to absolute height does not affect the argument.

\begin{corollary}[Conditional total count]\label{cor:octtotal}
Assuming \textup{(SH)}, all the preceding formulas and finiteness assertions for octic contributions apply to the total counts. In particular, for \(k=7,8\), infinitude is equivalent to \(r>0\) and \(\delta_k>0\). If \(S\) contains every dyadic place, the two total counts differ by \(O_{F,S}(1)\).
\end{corollary}
\begin{proof}
Every eight-full tuple is seven-full. By \textup{(SH)} and Northcott finiteness, only finitely many normalized tuples lie outside the octics. When all dyadic places are in \(S\), every point on an octic outside the finite exceptional set already has normalized valuations divisible by eight outside \(S\), proving the bounded difference. No use of \textup{(SH)} is made in the lower bounds or in the exact count restricted to the three octics.
\end{proof}

\section{A finite coset criterion for diagonal octic surfaces}\label{sec:octicsurfaces}

The preceding construction yields more than divisibility of valuations. For fixed \(c=(c_0,c_1,c_2,c_3)\in(F^\times)^4\), consider
\[
 X_c:\quad \sum_{i=0}^3 c_i X_i^8=0 \quad\text{in }\mathbb P^3.
\]
Write \(X_c^\circ\) for the locus where every coordinate and every sum of two terms is nonzero. Let \([u]_8\) denote the class of a tuple with nonzero entries modulo simultaneous scaling by \(F^\times\) and independent multiplication of the coordinates by eighth powers in \(F^\times\). The image \([u_i]=[c_i X_i^8]\) has an \(F\)-rational lift precisely when \([u]_8=[c]_8\). In that case there are exactly \(\#\mu_8(F)^3\) projective lifts, by setting \(X_3=1\), where \(\mu_8(F)\) denotes the eighth roots of unity.

\begin{lemma}[Constancy on Mordell--Weil cosets]\label{lem:octcosets}
Where defined, the tuple class \([\phi(Q)]_8\) is constant on each coset of \(4E(F)\) in \(E(F)\). On \(4E(F)\) this class is \([(1,1,-2,-32)]_8\).
\end{lemma}
\begin{proof}
Put \(Q_0=(1,2)\), \(Q_1=(1,-2)\), \(Q_2=(-1,0)\). Doubling gives \(2Q_0=Q_2\), and \(Q_1=-Q_0\), so \([4]\) kills all three. The product identity in Lemma~\ref{lem:octgeom} and the double zero of \(x+1\) at \(Q_2\) give
\[
 \operatorname{div}(u_i/u_3)=8\big((Q_i)-(O)\big),\qquad i=0,1,2 .
\]
For \(P\in E(F)\) let \(\eta_P(R)=P+[4]R\). On \(\operatorname{Pic}^0(E)\simeq E\), translation acts trivially and pullback by \([4]\) acts by multiplication by four \cite[Ch.~III]{silver}. Thus \(\eta_P^*((Q_i)-(O))\) is principal. It has a defining function \(g_i\in F(E)^\times\), since it is \(F\)-rational and the space of functions with this divisor, together with zero, is a one-dimensional Riemann--Roch space over \(F\). Hence
\[
 (u_i/u_3)\circ\eta_P=\gamma_i g_i^8,\qquad\gamma_i\in F^\times .
\]
At every point with all entries nonzero the functions \(g_i\) are units, proving constancy.

When \(P=O\), use \(t=-x/y\) at the origin. The leading terms of \(x,y\) are \(t^{-2},-t^{-3}\), and \(t([4]R)=4t(R)+O(t(R)^2)\) in the formal expansion. The coefficients of \(t^{-8}\) in the three ratios after pullback are \(4^{-8}\) times \((-1/32,-1/32,1/16)\). Comparing leading coefficients shows that these latter three numbers represent the respective classes of \(\gamma_i\). This gives the stated projective class.
\end{proof}

Suppose \(r>0\). For \(j=1,2,3\) let \(m_j(c)\) count cosets of \(4E(F)\) on which \([\tau_j\phi(Q)]_8=[c]_8\), evaluated away from the finitely many forbidden points. Every coset has eligible representatives. Put
\[
 \nu(c)=\frac{\sum_{j=1}^3 m_j(c)}{\#(E(F)/4E(F))}.
\]
This is a finite test once generators of \(E(F)\) are available. The value counts the three images separately and can exceed one.

\begin{proposition}[Lifting the count to a diagonal surface]\label{prop:octsurfaces}
For \(r>0\), count points of \(X_c^\circ(F)\) of absolute logarithmic projective height at most \(T\) whose image \([c_iX_i^8]\) belongs to the union of the three octics. The count is
\[
 \frac{\#\mu_8(F)^3\,w_F\,\pi^{r/2}}{\Gamma(1+r/2)\sqrt{R_F}}\,
 \nu(c) T^{r/2}+O_{F,c}(1+T^{(r-1)/2}).
\]
In particular \(r>0\) and \(\nu(c)>0\) imply infinitude unconditionally. Under \textup{(SH)} the formula holds for the full count on \(X_c^\circ(F)\), and infinitude is equivalent to \(r>0\) and \(\nu(c)>0\). Under that same input, for each \(F\) the number of classes \([c]_8\) with infinitely many such points is at most \(3\#(E(F)/4E(F))\).
\end{proposition}
\begin{proof}
On each of the three copies, the lift condition restricts the parameter to the indicated cosets by Lemma~\ref{lem:octcosets}. The map sending \([X_i]\) to \([c_i X_i^8]\) has height \(8h([X_i])+O_c(1)\), by taking eighth powers and then applying a fixed projective automorphism. Comparison with Lemma~\ref{lem:octgeom} gives \(h([X_i])=\widehat h(Q)+O_{E,c}(1)\). The lattice count of Proposition~\ref{prop:octasym} applies with cutoff \(T+O_{E,c}(1)\), and each image has the stated number of lifts. If no coset qualifies, only finitely many exceptional points can lift. If \(r=0\), each octic has only finitely many \(F\)-points by normalization.

Outside the finite set of places where some \(c_i\) is not a unit, the normalized valuations of \([c_iX_i^8]\) are multiples of eight. Under \textup{(SH)}, Northcott finiteness leaves only finitely many such images outside the octics, each with finite fiber. Finally each coset on each copy supplies at most one class. This proves all assertions.
\end{proof}

\subsection{Equal sums and the field of definition}
The statement \texttt{OcticEqualSumsFinite} in \cite{octequal} assumes some place above two has ramification index one. The following obstruction allows totally ramified dyadic behavior as well.

\begin{corollary}[Equal coefficients]\label{cor:octequal}
Suppose neither \(4\) nor \(-4\) is an eighth power in \(F\). Under \textup{(SH)}, only finitely many points of \(\mathbb P^3(F)\) satisfy
\[
 X_0^8+X_1^8=X_2^8+X_3^8,\qquad
 X_0^8+X_1^8\ne0,\quad X_0^8\ne X_2^8,\quad X_0^8\ne X_3^8 .
\]
The field hypothesis holds whenever some dyadic ramification index is not divisible by four, and for every finite abelian extension of \(\Q\).
In the other direction, every number field containing an eighth root of \(2\) has infinitely many such points, unconditionally.
\end{corollary}
\begin{proof}
For a lift on one of the three copies, undo its permutation and put \(c'=\tau_j(1,1,-1,-1)\). Outside the finite exceptional set of the normalization and the coordinate hyperplanes, one must have
\[
 \frac{(x-1)^8}{1024}=\frac{u_0u_1}{u_3^2}
 \ \in\ \frac{c'_0c'_1}{(c'_3)^2}F^{\times8}
 \ \subseteq\ \{\pm1\} F^{\times8}.
\]
Since \(1024=2^8\cdot4\), this is impossible. The preceding proposition therefore gives finiteness on the open locus under \textup{(SH)}. The displayed conditions exclude every vanishing pair sum. Points with a zero coordinate lie on one of four smooth diagonal plane curves of degree eight, each of genus 21, and contribute only finitely many points by Faltings' theorem \cite{falt-oct}.

If \(z^8=\pm4\), every dyadic valuation satisfies \(8v(z)=2v(2)\). Also, under a fixed complex embedding, \(z\bar z=\sqrt2\). In an abelian extension complex conjugation commutes with every automorphism, so every conjugate of \(z\bar z\) would be positive. This contradicts the conjugate \(-\sqrt2\).

Finally, positive rank over \(F\) gives infinitely many points on
\(X_0^8+X_1^8=2X_2^8+32X_3^8\)
by the identity coset of Lemma~\ref{lem:octcosets}. If \(\theta^8=2\) in \(F\), then \(\theta^4\) is a square root of two, so \(E(F)\) has positive rank by the positive-rank twist \(E^2\) computed above. Rescaling \(X_2,X_3\) by \(\theta,\theta^5\) gives the equal-sums assertion with all exclusions preserved.
\end{proof}
Together with Proposition~\ref{prop:octasym} and Corollary~\ref{cor:octtotal}, this proves Theorem~\ref{mainheight}.

\subsection{One character and the exact number of coefficient classes}\label{octnew}
We now compress the coset test of Lemma~\ref{lem:octcosets} to a single character. This gives the precise multiplicities, a stronger obstruction at two, and examples where an eighth root of two is unnecessary. Write
\[
 A_F=F^\times/F^{\times8},\qquad t=[2],\quad s=[-1]\quad\text{in }A_F,
 \qquad g=x^2+3-2y.
\]
Here brackets on a scalar mean its class in \(A_F\). Equality for ordered coefficient tuples is taken up to common scaling as in Section~\ref{sec:octicsurfaces}. Define
\[
 \chi_F:E(F)\longrightarrow A_F,\qquad Q\longmapsto[g(Q)^2].
\]
At a zero or pole use the leading coefficient of \(g^2\) in an \(F\)-rational local parameter. Put \(I_F=\im\chi_F\).

\begin{lemma}[The coefficient character]\label{lem:octchar}
The map \(\chi_F\) is well defined and is a homomorphism of exponent dividing four, with \(t^2\in I_F\). For \(Q\) away from the four zero coordinates, put \(h=\chi_F(Q)\). The ordered coefficient class represented by \(\phi(Q)\) has a unique representative in \(A_F^4\) with fourth entry \(st^5\), namely
\[
 (h,h^{-1},st h^2,st^5).
\]
\end{lemma}
\begin{proof}
By the proof of Lemma~\ref{lem:octcosets}, \(\operatorname{div} g^2=8((Q_0)-(O))\), with \(Q_0=(1,2)\). A change of parameter thus multiplies the leading coefficient by an eighth power. At \(O\) the leading coefficient is one for the parameter \(-x/y\). For \(R\in E(F)\), the divisor of \(g(X+R)^2/g(X)^2\) is eight times
\[
 (Q_0-R)-(-R)-(Q_0)+(O).
\]
This divisor inside the factor eight is principal over \(F\) by the degree-zero divisor criterion on \(E\) and the Riemann--Roch argument of Lemma~\ref{lem:octcosets}. Thus the function ratio is an eighth power times a constant. Compare leading coefficients at \(X=O\) and \(X=Q\). Translation is an isomorphism of local rings, so the two comparisons give \(\chi_F(R)=\chi_F(Q+R)/\chi_F(Q)\), including the zeros and poles. The values are squares, hence have fourth power one. At \(Q_1=(1,-2)\) the value is \([64]=t^6\), whose inverse is \(t^2\).

The product identity of Lemma~\ref{lem:octgeom} gives the second coordinate. For the third use
\[
 (y-x-1)^2=(x+1)g,
 \qquad [(x+1)^4]=[g^{-4}]=h^2.
\]
Scaling fixes the fourth coordinate uniquely. This proves the formula.
\end{proof}

\begin{proposition}[Admissible coefficient classes]\label{prop:octclasses}
Suppose \(r>0\). Normalize \([c]_8\) by fixing its fourth entry to \(st^5\). Write \(d(c)\) for the number of the following three lists containing the resulting first three coordinates, as \(h\) ranges over \(I_F\):
\[
 (h,h^{-1},st h^2),\qquad (h,st h^2,h^{-1}),\qquad (st h^2,h,h^{-1}).
\]
Then \(\nu(c)=d(c)/\#I_F\). The exact number of ordered coefficient classes with infinitely many nondegenerate lifts on the three octics equals
\[
 3\#I_F-3\,{\bf 1}_{st\in I_F}
       +{\bf 1}_{st\in I_F,\ t^2=1}.
\]
Under \textup{(SH)} this is the number of classes with \(X_c^\circ(F)\) infinite. The same conclusion follows from the alternative inputs in Proposition~\ref{prop:octnd} when they apply to every \(c\).
\end{proposition}
\begin{proof}
The first two lists follow from Lemma~\ref{lem:octchar}. Interchanging coordinates 1 and 3 and multiplying by \(st^5 h\) gives first coordinates \((st^5h^2,t^2h,t^6h^3)\). Replacing \(h\) by \(t^2h\) in the third list gives these entries, with a bijection of \(I_F\). Each list is injective. All fibers of the homomorphism on \(E(F)/4E(F)\) have the same size, and every coset contains infinitely many points since \(r>0\). This proves the multiplicity formula by Proposition~\ref{prop:octsurfaces}.

The last two lists are the cyclic reorderings of the first after allowing \(h\mapsto h^{-1}\), since \(h^2=h^{-2}\). For equality between the first two, the common first entry forces the same parameter and then \(h^{-1}=st h^2\), equivalently \(h=st\). Hence each pair of lists has one common triple if \(st\in I_F\), and none otherwise. The triple common to the first two also lies in the third precisely when its first entry equals its second, or \(t^2=1\). Indeed its last two entries coincide, so the parameter in the third list would equal its inverse. Inclusion--exclusion gives the count.
\end{proof}

\subsection{Equal sums and a sharp dyadic divisibility obstruction}
\begin{proposition}[Infinitude above the octics]\label{prop:octsharp}
For the equation and exclusions of Corollary~\ref{cor:octequal}, there are infinitely many projective points over \(F\) above the three octics if and only if
\[
 t\in I_F\quad\text{and}\quad (t^2=1\ \text{or}\ t^2=s).
\]
In that event every place \(v\mid2\) satisfies \(8\mid v(2)\), and the multiplicity in Proposition~\ref{prop:octsurfaces} is
\[
 \nu(1,1,-1,-1)
 =\frac{{\bf 1}_{t^2=1}+2{\bf 1}_{t^2=s}}{\#I_F}.
\]
Consequently, if some \(v(2)\) is not divisible by eight, the contribution above the three octics is finite. The conclusion for the entire nondegenerate surface follows under \textup{(SH)} or the alternative in Proposition~\ref{prop:octnd}.
\end{proposition}
\begin{proof}
The normalized triple is \((t^5,t^5,st^5)\). Its membership in the first list forces \(h=t^5\) and \(t^{10}=1\), hence \(t^2=1\). Membership in either other list requires \(h=t^5\) and \(t^{10}=s\), hence \(t^2=s\). In each case \(t^4=1\), so \(h=t\) and the remaining coordinate agrees. Conversely these conditions give membership. If \(t\in I_F\), then \(2\) is a square in \(F\) because the image consists of square classes modulo eighth powers. Thus \(r>0\) by the twist \(E^2\) of Section~2. This handles the positive-rank hypothesis in both directions. The finitely many points with zero coordinates were treated in Corollary~\ref{cor:octequal}.

Fix a dyadic place and put \(e=v(2)\). Either of \(4,-4\) being an eighth power implies \(4\mid e\). We shall use the following valuation observation. For integral \(a,b\) and \(\rho\in\mu_4(F_v)\), if
\[
 v(a^2-\rho b^2)<e/2,
\]
this valuation is even. Indeed \(v(1-\rho)\ge e/2\) by \((1\pm i)^2=\pm2i\) for \(i^2=-1\), and \(a^2-b^2=(a-b)^2+2b(a-b)\). The term \(2b(a-b)\) has valuation at least \(e\), so the asserted valuation is \(2v(a-b)\).

First assume \(t^2=1\). The first list occurs. On its open locus choose a point \((x,y)\) giving the desired coefficient class. With \(\delta^2=2\), the ratios to the fourth entry give nonzero \(Z,W,R\in F\) with
\[
 x^2+3-2y=4\delta \sigma Z^4,\quad
 x^2+3+2y=4\delta \sigma' W^4,\quad
 x+1=2\eta R^2
\]
for \(\sigma,\sigma'\in\{1,-1\}\), \(\eta^4=1\). Indeed the first two squares divided by \(32\), and the fourth power of \(x+1\) divided by \(16\), are eighth powers. Put \(a=(x-1)/(2ZW)\). The product identity gives \(a^4=2\sigma\sigma'\). Let \(\epsilon=a^2/(\delta\sigma)\), so \(\epsilon^2=\sigma\sigma'\). The sum of the first two identities and \(x^2+3=(x-1)^2+2(x+1)\) yield the following equations, homogenized with \(S_0=1\):
\[
 \eta R^2-S_0^2=aZW,\qquad
 (Z^2-\epsilon W^2)^2=\sigma\delta\eta R^2S_0^2.
\]
Scale the four variables to be integral at \(v\) with at least one unit. Since \(v(a)=e/4\) and \(v(\delta)=e/2\), reduction of the equations shows that \(Z,W\) are units together, and so are \(R,S_0\). If \(Z,W\) are units then the valuation of \(\eta R^2-S_0^2\) is \(e/4\). If \(R,S_0\) are units then \(v(Z^2-\epsilon W^2)=e/4\). The valuation observation proves \(2\mid e/4\) in both cases.

It remains to handle \(t^2=s\). Choose \(\beta^8=-4\) and write \(i=\beta^4/2\), so \(i^2=-1\). After multiplying \(\beta\) by \(i\) if necessary, \(\beta^2=1+i\). Put \(\zeta=\beta^2/\delta\), where \(\delta^2=2\). Then \(\zeta^2=i\), \(\zeta+\zeta^{-1}=\delta\) and \(v(1-\zeta)=e/4\) by \((1-\zeta)^2=\zeta(\delta-2)\). The element
\[
 u=\frac{i\beta}{1-\zeta}
 \quad\text{satisfies}\quad
 u^2=-\frac{\delta}{\delta-2}=1+\delta .
\]
Since \(u\) is integral, \((u-1)^2=\delta-2(u-1)\) gives \(v(u-1)=e/4\). Thus \(\lambda=(u-1)/\beta\) is a unit, and
\[
 \lambda^2-1=\zeta^{-1}-1-\frac{2(u-1)}{\beta^2}.
\]
The two terms on the right have valuations \(e/4\) and \(3e/4\). Apply the observation with \(\rho=1\) to conclude \(2\mid e/4\).
\end{proof}

\begin{corollary}[An explicit seed]\label{cor:octseed}
Suppose \(\delta=\sqrt2\in F\) and one of \(4,-4\) is an eighth power in \(F\). There is an extension of \(F\) of degree at most two with infinitely many nondegenerate equal sums above the octics. The least possible degree over \(\Q\) of a number field with infinitely many such lifts is eight. It is attained by the real field
\[
 F_*=\Q\big(2^{1/4},\sqrt{4+\sqrt2}\big),
\]
which contains no eighth root of \(2\).
\end{corollary}
\begin{proof}
Choose \(a^8=4\) or \(-4\) as available and put \(\epsilon=a^2/\delta\). Adjoin a root \(z\) of
\[
 \epsilon z^2-a z-1=0.
\]
In the extension set \(x=1+2az\), \(G=4\delta\), \(H=4\delta\epsilon^2 z^4\). Then \(GH=(x-1)^4\), since \(a^4=2\epsilon^2\). Also \(G+H=2(x^2+3)\), by substituting \(\epsilon z^2=1+az\) and \(\delta\epsilon=a^2\). Therefore \(y=(H-G)/4\) satisfies
\[
 y^2=\tfrac14\big((x^2+3)^2-(x-1)^4\big)=x^3+x+2,\qquad g(x,y)=G .
\]
The character value is \([32]=[2]\), since \(16\) is an eighth power. The parameter may correspond to a vanishing pair sum, but the character fiber contains infinitely many points because the rank is positive, and only finitely many are forbidden. Proposition~\ref{prop:octsharp} applies.

For \(a=2^{1/4}>0\) and \(\delta=\sqrt2>0\) one has \(\epsilon=1\), giving the stated field. Let \(K=\Q(a)\), of degree four by Eisenstein at two. In \(\Q(\sqrt2)\) the element \(4+\sqrt2\) has norm \(14\), hence valuation one at a prime over seven. The extension to \(K\) is unramified there since it adjoins the square root of a unit at an odd prime. Thus \(D=4+\sqrt2\) has valuation one above this prime in \(K\) and \([F_*:K]=2\). The element \(a\) has valuation one at the totally ramified dyadic prime of \(K\), and \(a/D\) has odd valuation above seven. Neither is a square in \(K\). Squaring \(u+v\sqrt D\), with \(u,v\in K\), shows that \(a\) cannot be a square in \(F_*\). Under the chosen real embedding any eighth root of \(2\) would square to \(a\). Finally the lower bound eight on the degree follows from Proposition~\ref{prop:octsharp} and the local degree formula above two.
\end{proof}

\subsection{A geometric alternative to the height input}
The following reduction separates two qualitative issues. Let \textup{(LG8)} be the geometric assertion that the Fermat octic over \(\overline{\Q}\) has at most \(384\) irreducible curves of geometric genus at most one other than the paired lines. This is part of the classification and count in \cite{lg8}. Let \textup{(ND)} mean that \(X_c(F)\) is not Zariski dense in the particular surface being considered. This follows from the weak form of Bombieri--Lang applied just to that surface. Indeed the smooth hypersurface is geometrically integral and its canonical bundle is \(\mathcal O(4)\) by adjunction. More explicitly, applying the announced truncated inequality in \cite{octbl} to the empty boundary, degree one and \(\mathcal O(1)\) with error coefficient one bounds \(3h\) off a proper closed set, as the field is fixed. Northcott then gives \textup{(ND)}. We keep both recent inputs explicit and do not claim an independent replay of their formal developments.

\begin{proposition}[Genus-one components and density]\label{prop:octnd}
Over \(\overline{\Q}\), the inverse images on \(X_c\) of the three octics under \([X_i]\mapsto[c_iX_i^8]\) have \(128\) irreducible components each, all of geometric genus one. Assuming \textup{(LG8)}, finiteness of the points of \(X_c^\circ(F)\) outside these inverse images is equivalent to \textup{(ND)}. In particular \textup{(LG8)} and \textup{(ND)} suffice for the full asymptotic and finiteness criteria on \(X_c^\circ\) in this section, without \textup{(SH)}.
\end{proposition}
\begin{proof}
Over \(k=\overline{\Q}\) absorb the coefficients by rescaling. On the dense open subset of the first octic where the normalization is an isomorphism and the four coordinates are nonzero, take the cover \(z^4=g\) of \(E\). The divisor of \(g\) is \(4((Q_0)-(O))\). It is not a square in \(k(E)\) because \(2((Q_0)-(O))\) is not principal, as \(2Q_0\ne O\). Thus the cover has degree four. Indeed the extension obtained by adjoining \(z\) is Galois with group in \(\mu_4(k)\), and degree at most two would make \(z^2\) rational. All orders of \(g\) are divisible by four and every unit in the completed local rings over \(k\) has a fourth root by Hensel's lemma. The normalized cover is unramified everywhere and has genus one by Riemann--Hurwitz.

In the projective chart with fourth coordinate a chosen eighth root of \(-32\), one choice of the three other coordinates is
\[
 z,\quad (x-1)/z,\quad \sqrt[8]{-2}\,(y-x-1)/z^2.
\]
Their eighth powers are the first three entries of \(\phi\), by the identities in Lemmas~\ref{lem:octgeom} and \ref{lem:octchar}. All \(8^3\) generic lifts are obtained by independent eighth roots of unity. Each one generates \(k(E)(z)\) over \(k(E)\) since its first coordinate recovers \(z\) up to a constant. The Galois orbits have size four, giving \(8^3/4=128\) irreducible components. The coordinate-power map is finite, so every curve in the inverse image dominates the octic. Moreover the inverse image is a divisor on a smooth surface and has no isolated components. The other two copies have the same count, and none of these components is a paired line. Their images distinguish the three sets of components. This gives a separate computation of the \(384\) curves counted in \cite{lg8}. Exhaustiveness among low-genus curves uses \textup{(LG8)}.

Given \textup{(ND)}, the points are contained in finitely many geometric curves and points. Enlarge the number field once to define those curves and their normalizations. Faltings' theorem \cite{falt-oct} makes the contribution of each curve of geometric genus at least two finite, including its finite singular locus. By \textup{(LG8)} the remaining curves lie in the displayed inverse images or are paired lines, and the open locus excludes the latter. Conversely, the omitted coordinate hyperplanes and pair cancellations cut out proper curves, as do the three inverse images. Finitely many further points cannot give a dense set. This direction needs no classification.
\end{proof}

The script \texttt{octic\_classes.py} verifies the three lists and the equality multiplicities in \(1{,}200\) finite group models in \((\Z/8\Z)^2\), as well as the quadratic and dyadic identities by polynomial reduction. These checks do not test \textup{(ND)} or \textup{(LG8)}.

\subsection{An explicit nondegenerate point of degree eight}
The preceding argument produces a point outside the forbidden lines by an explicit translation. In \(F_*\) take \(a=2^{1/4}>0\), \(\delta=a^2\), \(z=(a+\sqrt{4+\delta})/2\), and the seed \(U=(x,y)\) of Corollary~\ref{cor:octseed}, so \(x=1+2az,\ y=\delta(z^4-1)\). Put
\[
 R=2(0,\delta)=(1/8,-33\delta/32),\qquad
 m=\frac{64-33\delta}{28},\qquad
 f(X,Y)=\frac{X-m^2+9/8}{Y-2-m(X-1)}.
\]
The denominator is the line through \(Q_0\) and \(-R\), and \(x(Q_0-R)=m^2-9/8\). Thus
\(\operatorname{div} f=(Q_0-R)-(-R)-(Q_0)+(O)\).
Comparison of leading coefficients at \(O\), where \(f\) begins with \(-t_O\) for \(t_O=-X/Y\), gives
\[
 g(U+R)=g(U)g(R)f(U)^4,\qquad
 g(R)=\left(\frac{3+\delta}{2\delta}\right)^4 .
\]
Writing \(U+R=(x',y')\), set
\[
 Z=\frac{3+\delta}{2\delta}f(U),\qquad
 W=\frac{x'-1}{2aZ},\qquad
 T=\frac{y'-x'-1}{2\delta a Z^2}.
\]
The preceding identities give \(g(U+R)=4\delta Z^4\). The product and square identities of Lemma~\ref{lem:octchar} then give \(x'^2+3+2y'=4\delta W^4\) and \(x'+1=2T^2\). Hence
\[
 Z^8+W^8=T^8+1.
\]
For a certificate of nondegeneracy reduce modulo \(71\) with \(a\mapsto15,\ z\mapsto41\). These substitutions give a homomorphism on \(\Z[a,z]\) by \(a^4=2\), \(z^2=az+1\) and the degree-eight calculation. The reductions of \(U,R\) are \((24,17),(9,32)\). The numerator and denominator of \(f(U)\) reduce to \(47,24\), and \(U+R\) reduces to \((39,69)\). All denominators are units, and
\[
 (Z,W,T)\equiv(26,33,37),\qquad
 (Z^8,W^8,T^8,1)\equiv(45,64,37,1)\pmod{71}.
\]
The two sides agree and are nonzero modulo \(71\), and no opposite pair cancels. This proves the stated exclusions over \(F_*\).

The point generates precisely \(F_*\). For a direct calculation one may clear denominators in the above expressions, replace \(z^2\) by \(az+1\) and \(a^4\) by \(2\). This gives
\begin{align*}
439 Z &=243-137\delta+(252-12\delta)az,\\
439 W &=(336-16\delta)a+(-147+7\delta)z,\\
439 T &=(260-96\delta)a+(-443+42\delta)z.
\end{align*}
The same reductions give \(Z^2-W^2=-aT\) and \(T^2-1=aZW\). The latter recovers \(a\) from the point, and the formula for \(T\) then recovers \(z\), since \(-443+42\delta\ne0\). The script \texttt{octic\_classes.py} checks these identities over \(\Q[z]/((z^2-1)^4-2z^4)\), a field by the degree computation and \(a=z-1/z\).

\section{Quadratic extensions and a discriminant bound}\label{pencil}
We prove Theorem~\ref{manyfields} by a sieve on the quartic of a pencil. An estimate on a surface removes repeated fields. Lemma~\ref{smallrep} also records how to impose a simple root of order one if one wants a particular ramified prime.

\begin{lemma}[A pencil of sections]\label{conics}
Let \(K\) be a number field containing \(a\) with \(a^4=2\). Put
\begin{align*}
 A(t)&=(4-3a^2)t^2+(a^3-12a)t+3a^2-4,\\
 D(t)&=(t^2+at-1)A(t).
\end{align*}
For all but finitely many \(t\in K\), the field \(L=K(\sqrt{D(t)})\) has infinitely many nondegenerate equal sums above the first octic.
\end{lemma}
\begin{proof}
Consider the two quadrics
\[
 Z^2-W^2=-aTS,\qquad T^2-S^2=aZW.
\]
Work on \(W-T=1\) with \(S=x,T=y,Z=x+t\). Addition of the two equations in zero form gives
\[
 (2+at)y=(2t-a)x+t^2-1-at=:Y.
\]
Substitution into the second gives
\[
 Y^2-(2+at)^2x^2-a(2+at)(x+t)(Y+2+at)=0.
\]
Its leading coefficient in \(x\) is \(A(t)\), its linear coefficient is \(tA(t)\), and its discriminant is \((2+at)^2D(t)\). We omit the finitely many parameters where these leading or discriminant factors vanish. For the resulting point \(S\ne0\) after finitely many further exclusions, since the constant term \((1-a^2)t^4-4at^3-2t^2+1\) is nonzero as a polynomial. We can also assume \(Z\ne0\), since substitution \(x=-t\) gives that same constant term.

Write \(z=Z/S,w=W/S,\delta=a^2\), and put
\[
 X=1+2azw,\qquad G=4\delta z^4,\qquad H=4\delta w^4.
\]
The quadrics give \((z^2-w^2)^2=\delta(1+azw)\), so \(G+H=2(X^2+3)\) and \(GH=(X-1)^4\). As in Corollary~\ref{cor:octseed}, \((X,(H-G)/4)\) lies on \(E\) and has character \([G^2]=[2]\) in \(L^\times/L^{\times8}\). Here we use \(a^8=4\) and \(a^{16}=16\). Hence the first list of Proposition~\ref{prop:octsharp} applies. Passing to the entire character fiber removes the need to assume the initial point nondegenerate.
\end{proof}

\begin{lemma}[Small representatives]\label{smallrep}
For any fixed number field \(K\) of degree \(b\) and all prime ideals \(\mathfrak q\) of sufficiently large norm \(q\), each residue class has a representative \(u\) and a second representative \(u+v\) with \(v\notin\mathfrak q^2\) and all their absolute values at embeddings into \(\mathbb C\) bounded by \(C_Kq^{1/b}\).
\end{lemma}
\begin{proof}
In the usual real embedding space the lattice \(\mathfrak q\) has covolume \(q\) times that of \(\mathcal O_K\). Minkowski's convex body theorem on the product of intervals and discs gives \(0\ne v\in\mathfrak q\) of size \(O_K(q^{1/b})\) at every embedding. Its nonzero norm is \(O_K(q)<q^2\) for large \(q\). Thus \(v\notin\mathfrak q^2\). Subtract multiples of \(v\) times a fixed integral basis to put any lift in the fundamental parallelepiped of \(v\mathcal O_K\). Both claimed bounds follow.
\end{proof}

\subsection{Square classes of binary forms}\label{surf7}
Write \(H_K=H^{[K:\Q]}\) for the relative multiplicative height.
\begin{lemma}[Equal values off the lines]\label{offlines7}
For a separable binary form \(G\) of degree \(r\ge4\) over a number field \(K\), the surface \(G(u,v)=G(w,z)\) has \(O_{K,G}(Y^{7/4}\log^{12}(2Y))\) points of relative height at most \(Y\ge2\) outside its geometric lines.
\end{lemma}
\begin{proof}
Each binary gradient vanishes only at zero by Euler's identity and separability. The surface is smooth and geometrically integral. Paredes and Sasyk \cite[Theorem 5.2]{ps7}, with empty list of reductions, supply an auxiliary polynomial not divisible by its equation, of degree \(O_{K,G}(Y^{3/(2\sqrt r)}+\log(2Y))=O(Y^{3/4})\), vanishing at these points. By B\'ezout the distinct curve components have degrees \(d_i\) summing to \(O(Y^{3/4})\). On a geometric component not defined over \(K\), every \(K\)-point lies on a second conjugate component, costing \(O((\sum d_i)^2)\) in total. For the others use Binyamini, Cluckers and Kato \cite[Theorem 1]{bck7} with absolute height \(Y^{1/[K:\Q]}\), at cost \(O_K(d_i^2Y^{2/d_i}\log^{12}(2Y))\) per curve. For degrees two through seven use \(7Y\sum d_i\) before logarithms, and for larger degrees \(Y^{1/4}(\sum d_i)^2\).
\end{proof}

\begin{proposition}[A family counted by discriminant]\label{cone7}
Suppose the separable binary form \(G\) over \(K\) has even degree \(r\ge4\), with irreducible factors of degree at most five, or at most six if \(K=\Q\). At finitely many places prescribe, independently, the square class of a nonzero local value. There is a fixed family of quadratic extensions \(K(\sqrt{G(u,v)})/K\) realizing these data with count \(cX^{2/r}+o(X^{2/r})\), \(c>0\), up to absolute discriminant \(X\). One may omit finitely many directions and impose disjointness from any fixed finite extension. Fields are counted over \(K\).
\end{proposition}
\begin{proof}
Clear denominators by a square. Put \(b=[K:\Q]\) and write \(N\) for norm. Let \(S\) contain the specified finite places, those over two and all places of bad reduction of the form and its factorization into fixed integral multiples of irreducible factors, including collisions of zeros and nonunit scalar. Choose primitive local pairs at \(S\) using even homogeneity, and fix one residue class modulo an ideal \(\mathfrak m\) supported on \(S\) preserving primitivity, the valuations \(a_v\) and the local square classes. In \(V=(K\otimes_\Q\R)^2\) choose a relatively open small patch on \(|NG|=1\) with the prescribed signs, compact closure and piecewise smooth boundary. The level is regular by homogeneity. Let \(\mathcal C\) be its cone under scaling by \(0<t\le1\). We may shrink the patch later.
For pairs in \(Y^{1/b}\mathcal C\) in this residue class require primitivity and \(v(G)\le1\) everywhere outside \(S\). Their number is
\[
 \left(\frac{\operatorname{vol}(\mathcal C)}{\operatorname{covol}(\mathcal O_K^2)(N\mathfrak m)^2}
 \prod_{\mathfrak p\notin S}\delta_{\mathfrak p}+o(1)\right)Y^2 ,
\]
where the accepted fraction modulo \(\mathfrak p^2\) is \(\delta_{\mathfrak p}>0\), with \(1-\delta_{\mathfrak p}=O_r((N\mathfrak p)^{-2})\) by counting simple root lines and nonprimitive pairs. A simple root has lifts of order one. For a finite sieve this follows by lattice counting and the Chinese remainder theorem.

For the tail put \(q=N\mathfrak p,\ T=Y^{1/b}\). Pairs both in \(\mathfrak p\) have \(q\ll Y\) by a nonzero coordinate. The minimum separation in the ideal is \(\gg q^{1/b}\) by the norm. Packing gives \(O((1+T/q^{1/b})^{2b})=O(Y^2/q^2)\) pairs. Thus all remaining estimates may use pairs primitive everywhere.
If \(\mathfrak p^2\) divides a value it divides a single factor. For factors of degree \(j\le4\) the nonzero norm is \(O(Y^j)\), so only \(q\ll Y^2\) is possible. First use the range \(L<q\le CY^2\) for every factor with \(C\ge1\) large enough for all factors of degree at most four. For each of at most \(r\) simple projective roots modulo \(\mathfrak p^2\) the pairs belong to a lattice of index \(q^2\). If two are \(K\)-independent, multiplying both by an integral basis gives \(2b\) real independent lattice vectors of size \(O_K(T)\). The covering radius is \(O_K(T)\), so disjoint nearest-point cells give \(O(Y^2/q^2)\) pairs. Otherwise the primitive pairs for this root lie in one \(K\)-direction, hence differ by units. They have the same radial parameter by the norm of the unit. The patch bounds the norms of all embedded pairs above and away from zero, after removing that common radial parameter. Thus only \(O(1)\) units occur. The tail for \(q>L\), divided by \(Y^2\), is
\[
 O\left(\sum_{N\mathfrak p>L}(N\mathfrak p)^{-2}+\pi_K(CY^2)/Y^2\right).
\]
It tends to zero on taking first \(Y\), then \(L\), to infinity by the prime ideal theorem \cite{cheb}. For a quintic factor the remaining primes have \(q>CY^2\). Lemma~\ref{bigprime17} below with \(H\asymp Y\) and \(Z=Y^2\) gives \(O_\epsilon(Y^{1+\epsilon})\) directions. Here use the unit ideal as the content representative in the principal class. As above each such direction costs \(O(1)\) primitive pairs in the cone. The lemma uses only fixed marks and is independent of the present sieve.
If \(K=\Q\) and there is a sextic factor, the entire tail is
\(o(Y^2)\) in the iterated limit by Lemma~\ref{sextictail18}
applied in a box of radius \(O_G(Y)\), first fixing \(L\)
and then letting it grow. That lemma concerns divisibility of
values and uses no estimate for coincidences.

For nonsquares the absolute discriminant is \(c_0|NG|\), where
\[
 c_0=|\operatorname{disc}K|^2\prod_{v\in S}(Nv)^{d_v-a_v}
\]
and \(d_v\) is the local discriminant exponent. Outside \(S\) ramification is exactly order one. Equal classes have equal value ideals. Their ratio is a unit and the radial parameters agree. Shrink the patch so all such ratios lie in a neighborhood of one containing no other unit. We need only handle equal values.

On a line in the equal-value surface both projections to binary blocks have rank two, or both have rank at most one, by separability. In the latter case equality of pure powers on independent coordinates forces both values to vanish. The remaining lines are graphs of linear automorphisms of \(G\), a finite group since it permutes at least three projective zeros and the scalar kernel is finite. Choose the patch around a generic point and shrink it away from its images by every nonidentity automorphism over \(K\). A graph not defined over \(K\) has at most one \(K\)-point by conjugation.

Off the lines a quadruple has relative height \(O(Y)\). Each projective point has \(O(1)\) lifts by primitivity and the same unit argument. Lemma~\ref{offlines7} gives \(o(Y^2)\) ordered unequal collisions. Each fixed square class has a fixed ideal and bounded radius, hence only finitely many representatives in the entire unbounded cone. This handles squares, the subextensions of the avoidance field and omitted directions. Setting \(Y=(X/c_0)^{1/r}\) proves the formula with constant the displayed density times \(c_0^{-2/r}\).
\end{proof}

In contrast with the tower estimates of \cite{spec7}, the discriminant here is controlled on a selected family of parameters. Over the rationals, binary forms modulo powers and counts of represented values have important antecedents \cite{st7,sx7}. Gouv\^ea \cite{gouvea7} already treats a squarefree sieve over number fields, and Le Boudec \cite{boudec7} uses a geometric approach to coincidences for quadratic twists over \(\Q\). The point here is the specific combination of a restricted cone, prescribed local classes, a field discriminant and removal of duplicate fields. We do not claim a new general sieve principle.

\begin{proof}[Proof of Theorem~\ref{manyfields}]
The discriminant of \(D\) is \(256a^4(a-2)^4(a+2)^4(a^2+4)^4\ne0\). Apply Proposition~\ref{cone7} to \(v^4D(u/v)\), omitting the exceptional directions of Lemma~\ref{conics} and infinity. Both factors have degree two. This gives the asserted lower bound and an asymptotic for a selected family over \(K\). Forgetting the embedding costs a factor at most \(2[K:\Q]\), by counting embeddings into an algebraic closure.

For \(K=\Q(2^{1/4})\) take \(B\) containing the splitting field of \(x^8-2\). No root belongs to \(K\) by Eisenstein. Each resulting field has degree eight and contains none of those roots. A proper subfield has degree less than eight, so Proposition~\ref{prop:octsharp} and the sum of local degrees above two forbid infinitely many nondegenerate lifts there. There are finitely many subfields. Hence all but finitely many lifts in each of the constructed fields generate that field.
\end{proof}

\subsection{Eliminating all proper fields of definition}\label{proofcomposita8}

\begin{proof}[Proof of Theorem~\ref{composita8}]
The curve \(C:s^2=D(t)\) of Lemma~\ref{conics}, on its smooth projective model, carries the map \(f:C\to E\) obtained there by using the quadratic formula with discriminant square root \((2+at)s\). The quartic is separable by the calculation above. The map is nonconstant. Indeed its image determines \(z^4,w^4\) from \(G,H\), and after choosing fourth roots the quadrics give only finitely many \(T/S\). These data recover \(t=(Z-S)/(W-T)\). The involution \(\iota(t,s)=(t,-s)\) acts by minus one on regular differentials, as seen on \(dt/s\). Thus \(f-f\circ\iota\) pulls an invariant differential back to twice its nonzero pullback by \(f\). The difference is nonconstant and anti-invariant. It gives a nontorsion point \(P(t)\) for all but finitely many parameters in \(K\), by finite fibres and Northcott's theorem on torsion of degree at most two over \(K\).

To distinguish conjugates let \(H_0\) be the normal closure of \(K/\Q\) and write \(\Sigma=\operatorname{Hom}(K,H_0)\). Choose distinct large rational primes \(\ell_i\), \(1\le i\le m\), split completely in a finite normal extension containing \(H_0\) and the roots of all conjugates of \(D\). This uses Chebotarev. Exclude primes ramified in the normal closure of \(B\) and all bad reductions. At one place of \(K\) over \(\ell_i\) prescribe order one for \(D(t_i)\) by lifting a simple affine root to a nonroot modulo the prime squared. Require order zero for all other combinations of parameter and place over the chosen primes. These are nonempty open conditions. For each \(i\), at a fixed prime of \(H_0\) over \(\ell_i\), the embeddings in \(\Sigma\) induce the distinct places of \(K\) over \(\ell_i\), by complete splitting. Varying the prime of \(H_0\) therefore supplies a separate odd valuation for each of the \(m|\Sigma|\) classes
\[
 [\sigma D(t_i)]\ \in H_0^\times/H_0^{\times2},\qquad i\le m,\quad \sigma\in\Sigma .
\]
Here \(\sigma\) acts on the value. These classes are independent.

We detail the product count. Use the cones and fixed residue classes in the proof of Proposition~\ref{cone7} for the quartic \(G(u,v)=v^4D(u/v)\), clearing denominators by a square. Include in the finite exceptional set \(S\) the places just chosen, all those ramified in \(B\), all dyadic and bad places, and those with too few residue classes for a nonroot direction. Fix nonzero local value classes and valuations at the remaining exceptional places as in that proof. Outside \(S\) require primitive pairs, squarefree values and no prime dividing two values. Write \(z_i\) for the absolute norm of the part of the \(i\)-th value ideal outside \(S\), thus a fixed positive multiple of \(|N_{K/\Q}G(u_i,v_i)|\). Require \(1<z_1<\cdots<z_m\). A prime outside \(S\) dividing the \(i\)-th value detects its generator alone, even after extension to \(B\). The resulting field
\(L=K(\sqrt{D(t_1)},\ldots,\sqrt{D(t_m)})\)
therefore has degree \(2^m\) and is disjoint from \(B\) over \(K\). By tame inertia of order two outside \(S\) at the dividing primes and the fixed local algebras at \(S\),
\[
 |\operatorname{disc}L|=C_0\left(\prod_i z_i\right)^{2^{m-1}}
\]
with \(C_0>0\) constant, including the base discriminant factor.

For fixed \(b_0>1\) take disjoint ordered intervals \(Z_i<z_i\le b_0Z_i\) and put \(Y_i=Z_i^{1/4}\). As \(\min Z_i\to\infty\) the count is
\[
 (\Delta+o(1))\prod_i\big((b_0Z_i)^{1/2}-Z_i^{1/2}\big).
\]
Here \(\Delta\) is the product of the single-block volume and congruence factors of Proposition~\ref{cone7}, with the local densities outside \(S\) replaced by the joint accepted fractions modulo the prime squares. The product is positive since rejection at norm \(q\) costs \(O_m(q^{-2})\) and nonroot directions exist. For a fixed finite sieve this is lattice counting by subtraction of concentric cones. The single-block tails were proved above. For a shared prime with \(Y_i\le Y_j\), the same lattice argument at the first power gives \(O(1+Y_k^2/q)\) primitive choices in block \(k=i,j\), using the bounded number of unit multiples in the one-direction case. For \(q\le Y_i\) the relative cost is \(O(q^{-2})\). Above \(Y_i\) each first value has boundedly many such prime divisors since its norm is \(O(Y_i^4)\), and each costs \(O(Y_j^2/Y_i)\) choices in the second block. This proves the uniform tail estimate. With \(Z_i\ge1\) the unsieved count is \(O_{b_0}(\prod_i Y_i^2)\), also for unordered boxes.

The field determines the unordered basis of inertia lines outside \(S\), hence the dual quadratic characters by annihilating all but one line. Their ramified norm products recover the order. The fixed exceptional valuations and squarefreeness then recover each value ideal. As in Proposition~\ref{cone7}, the unit restriction forces equal values and Lemma~\ref{offlines7} bounds unequal representations after excluding the automorphism graphs. Thus repeated fields cost \(o(Y_i^2)\) in at least one block, multiplied by the trivial bounds for the others. A fixed excluded direction has boundedly many primitive representatives in the cone, so deleting finitely many such directions also has negligible cost.

Set \(W=(X/C_0)^{1/2^{m-1}}\), \(T=\log W\). In variables \(s_i=\log z_i\), the mass over \(0<s_1<\cdots<s_m\), \(\sum s_i\le T\), is
\[
 \frac{\Delta\,2^{-m}}{m!(m-1)!}\int_0^T e^{u/2}u^{m-1}\,du
 \sim \frac{\Delta\,2^{1-m}}{m!(m-1)!} W^{1/2}T^{m-1}.
\]
Indeed the simplex volume through \(u\) is \(u^m/(m!)^2\). To justify summation, use a mesh of width \(\log b_0\) in each coordinate. For \(m\ge2\) boxes with one coordinate bounded or two in the same interval contribute \(O_{b_0}(e^{T/2}(1+T)^{m-2})\) for a fixed bound, since at index sum \(j\) they have \(O_{b_0}((1+j)^{m-2})\) choices. The other boxes satisfy the relative estimate to arbitrary accuracy once the lower bound is large. The final boundary is squeezed by replacing \(T\) by \(T\pm m\log b_0\), then letting \(b_0\downarrow1\). For \(m=1\) the single cone suffices. This yields the stated exponent and a positive constant.

The \(P(t_i)\) lie in distinct nontrivial quadratic character spaces over \(K\), giving the first rank inequality.

If an embedding of \(L\) fixes \(K\) but is not the identity, it negates at least one of these points. If it moves \(K\), its image of each \(P(t_i)\) lies in a different character space over \(H_0\) from the original, in the compositum of all the conjugate quadratic extensions of \(H_0\). The curve is defined over \(\Q\), so the comparison takes place in one rational Mordell--Weil space. In either case some point changes modulo torsion. For every proper subfield \(M\) there is a nonidentity embedding fixing \(M\), proving the strict inequality.

The first octic admits a nonempty coset by Lemma~\ref{conics}. If a lift is defined over \(M\), the corresponding parameter on \(E\) belongs to \(E(M)\), apart from finitely many points by the rational birational inverse of Lemma~\ref{lem:octgeom}. There are finitely many subfields. The lattice bound at logarithmic height \(T\) for their contributions is \(O_L(1+T^{(r-1)/2})\), since the fibres are bounded. This gives the claim for generating points. For the last assertion enlarge \(B\) by the splitting field of \(x^8-2\), whose roots all have degree eight by Eisenstein. Intersection with \(L\) is then exactly \(K\).
\end{proof}

Passing to abstract \(\Q\)-isomorphism classes loses at most a bounded factor since the degree is fixed. In particular all degrees \(4\cdot2^m\) in the last construction have a lower bound of the displayed order. The asymptotic concerns the chosen family with its base embedding. The estimate for generating points is for each fixed field, with no assertion of a uniform error as its discriminant grows.

\section{Controlling one partial sum without a height hypothesis}\label{pairs5}
For a prime power \(q=p^a,\ a\ge1\), and \(b\in F^\times\), put
\[
 T_q(b)=\{\mathfrak p:q\nmid v_{\mathfrak p}(b)\},\qquad
 R_q(b)=\prod_{\mathfrak p\in T_q(b)}N\mathfrak p .
\]
The field \(F\) is fixed. The product ignores every valuation divisible by \(q\). We first bound ranks on twists of a fixed curve and then recover a surface point from two directions.

\begin{lemma}[Twists of prime power degree]\label{pairdescent}
Let \(P\) be a separable binary form over \(F\) of degree \(n\) divisible by \(q\), with \(g=(q-1)(n-2)/2\ge2\). For the smooth projective model \(C_b\) of \(b y^q=P(t,1)\),
\[
 \operatorname{rank}\operatorname{Jac}(C_b)(F)\ll_{P,F,q}1+|T_q(b)|,\qquad
 \#C_b(F)\le C^{1+|T_q(b)|},
\]
where \(C\) depends only on \(P,F,q\).
\end{lemma}
\begin{proof}
A fixed linear substitution moves infinity away from the roots. Changing the affine representative multiplies the value by an \(n\)-th power, which is absorbed into \(y^q\). The cover is geometrically connected by the simple valuations at the roots. It is totally ramified at each of the \(n\) roots and unramified elsewhere. Riemann--Hurwitz gives the stated \(g\).

Put \(J_b=\operatorname{Jac}(C_b)\). Choose a fixed extension \(K/F\) containing \(\mu_q\) and the coordinates of \(J_1[p]\). Take \(S\) to be the places over \(p\), the infinite places, the primes of bad reduction of \(J_1/K\) and all places over \(T_q(b)\). Then \(|S|\ll 1+|T_q(b)|\). The extension \(K(\sqrt[q]b)/K\) is cyclic of \(p\)-power degree and unramified outside \(S\). At an omitted prime remove a local \(q\)-th power. Adjoining a root of the remaining unit is unramified by the invertible derivative. Over this extension \(J_b\) becomes \(J_1\). Thus \(J_b\) has good reduction outside \(S\) by the good reduction criterion on its \(p\)-adic Tate module. The action on \(J_b[p]\) over \(K\) factors through a cyclic \(p\)-group. A generator acts unipotently since \(x^q-1=(x-1)^q\) in characteristic \(p\). Therefore the module admits a flag of length \(2g\) with trivial one-dimensional factors.

Let \(G_{K,S}\) be the Galois group unramified outside \(S\). The Kummer injection of \(J_b(K)/pJ_b(K)\) lands in \(H^1(G_{K,S},J_b[p])\). Indeed at each prime outside \(S\), properness extends any point to an integral section and its inverse image by multiplication by \(p\) is finite \'etale. The cocycle is therefore trivial on inertia and factors through the stated quotient. The exact sequences of the flag bound this dimension by
\[
 2g\dim_{\F_p}H^1(G_{K,S},\F_p)
 \le 2g\bigl([K:\Q]+|S|+1+\dim_{\F_p}\mathrm{Cl}(K)[p]\bigr).
\]
Identify \(\F_p\) with \(\mu_p\). A Kummer representative has valuations outside \(S\) divisible by \(p\). Dividing its outside divisor by \(p\) gives a class killed by \(p\) in the \(S\)-class group, with kernel given by \(S\)-units modulo \(p\)-th powers. Apply the unit theorem and use that the \(S\)-class group is a quotient of the fixed class group. This proves the rank bound over \(K\), hence over \(F\). For a fixed geometric curve one can compare the earlier twist theorem of Silverman \cite{silver5}. We apply Dimitrov--Gao--Habegger \cite[Theorem 1.1]{dgh5} over \(F\) for the point bound. No estimate for the class group of the varying splitting extension is required.
\end{proof}

\begin{introtheorem}[Two binary forms]\label{pairbound}
Let \(P,Q\) be fixed separable binary forms of the same degree \(n\) over \(F\), and \(q=p^a\mid n\) as in Lemma~\ref{pairdescent}. On the open projective surface
\[
 P(X_0,X_1)=Q(X_2,X_3)=b\ne0
\]
view \(b\) as a value on a representative. The number of \(F\)-points with \(T_q(b)\subseteq T\) is at most \(C^{1+|T|}\) for every finite set of finite primes \(T\). The number with \(R_q(b)\le Y\) is at most \(C'Y(1+\log Y)^A\) for \(Y\ge1\). The constants depend only on the forms, \(F\) and \(q\).
\end{introtheorem}
\begin{proof}
Scaling changes \(b\) by an \(n\)-th power, so its class modulo \(q\)-th powers is intrinsic. There are at most \(C_0 q^{|T|}\) such classes with support in \(T\). Indeed specify their valuation residues there. The kernel of the complete valuation map modulo \(q\) is an extension of a subgroup of \(\mathrm{Cl}(F)[q]\) by the units modulo \(q\)-th powers, by dividing a principal divisor by \(q\).

Fix a representative \(\beta\) of one class. The direction \([X_0:X_1]\) lifts to \(C_\beta(F)\) for \(P\), since normalizing one coordinate divides \(b\) by an \(n\)-th power. At infinity use the other chart with transition \(y\mapsto y/t^{n/q}\). The same applies to \(Q\) and the second direction. Both sets are bounded by Lemma~\ref{pairdescent}. For two representatives \(u,v\) of the directions the remaining relative scalar satisfies \(\lambda^n=P(u)/Q(v)\) and has at most \(n\) choices. Multiplication of these bounds and summation over \(\beta\) prove the first assertion.

For the second assertion, sum the first bound over squarefree ideals \(\mathfrak a\) of norm at most \(Y\), with \(T\) their supports. Majorize \(C^{\omega(\mathfrak a)}\), where \(\omega\) counts prime factors, by the number of ordered factorizations into \(k=\lceil\max(1,C)\rceil\) integral ideals. The count of ideals up to norm \(Y\) is \(O_F(Y)\). Inductively choose one factor and use \(\sum_{N\mathfrak b\le Y}1/N\mathfrak b\ll_F1+\log Y\) by partial summation. This gives \(A=k-1\).
\end{proof}

\begin{corollary}[All three pairings]\label{threepairs}
On \(X_c^\circ(F)\) put \(b_j=c_0X_0^8+c_jX_j^8\), \(1\le j\le3\). Then
\[
 \#\{P\in X_c^\circ(F):\min_{1\le j\le3}R_2(b_j)\le Y\}
 \ll_{F,c}Y(1+\log Y)^A .
\]
Along every sequence of distinct points all three products tend to infinity. For any subset of this locus, finiteness is equivalent to boundedness of the minimum on that subset.
\end{corollary}
\begin{proof}
For each pairing move the complementary pair to the other side and take \(q=2\). The two covers have genus three. Sum the three bounds. Every single point has finite product in each pairing, giving the converse.
\end{proof}

For example, if any one partial sum is a square times a unit outside a given finite set, the other two partial sums require no control. The conclusion also applies to the exceptional curves and does not distinguish them by itself. For their complement the missing input is boundedness of the minimum, even with the minimizing pairing depending on the point. We have no such bound in general. The argument uses neither \textup{(SH)} nor \textup{(LG8)} nor any rank conjecture. It also works for degree four with \(q=4\), where using only parity would give genus one. Every \(n\ge4\) admits an allowed \(q\), by taking four at \(n=4\), an odd prime divisor for odd \(n\), and two for even \(n\ge6\).

\begin{corollary}[Uniform diagonal coefficients]\label{pairuniform}
The two-form bound holds for every integer \(q>1\) dividing \(n\) with \((q-1)(n-2)\ge4\). Moreover suppose \(n\ge4\) is a power of a prime \(p\). On \(\sum c_iX_i^n=0\) put
\[
 U=\bigcup_{i=1}^3 T_n(c_i/c_0),\qquad b=X_0^n+(c_1/c_0)X_1^n\ne0 .
\]
For \(q\mid n\) as above the bounds become
\(C^{1+|U|+|T|}\) and \(C^{1+|U|}Y(1+\log Y)^A\), with constants depending only on \(n,q,F\), uniformly in the coefficients. The support tests here use the normalized \(b\).
\end{corollary}
\begin{proof}
If \(q\) has two distinct prime factors then \(n\ge6\). For a prime \(p'\mid q\), degree \(p'\) gives genus at least two and \(T_{p'}(b)\subseteq T_q(b)\). This proves the first assertion.

For the second, choose a fixed field containing \(\mu_{2n}\) and the \(p\)-torsion of the Jacobian of \(y^q=t^n+1\). Each of the two curves for a class \(\beta\) becomes isomorphic to this curve after adjoining \(n\)-th roots of the three ratios and a \(q\)-th root of \(\beta\), by rescaling the coordinates. The minus signs on the complementary pair can be absorbed over the fixed field. This extension has abelian \(p\)-group Galois group and is unramified off a fixed set and the places over \(U\cup T\). Commuting unipotent operators have a common fixed vector by taking successive kernels of their differences from the identity on the preceding invariant space. Induct on the quotient to get a full flag. Thus the point bound in Lemma~\ref{pairdescent} costs \(1+|U|+|T|\) in the exponent. The class count and relative scalar bound are unchanged. The summation costs a factor exponential in \(|U|\) outside the sum.
\end{proof}

There is a complementary unconditional lower bound for the ordering of Corollary~\ref{threepairs}. For each \(j\),
\(\log R_2(b_j)\le [F:\Q](8h(X)+O_c(1))\). Indeed take the chart \(X_0=1\), so \(b_j=c_0+c_j t^8\). A negative valuation outside the coefficient primes is \(8v_{\mathfrak p}(t)\), hence even. For positive valuations use the height of \(1/b_j\) and absorb the finitely many coefficient primes in the constant. If \(r>0\) and \(\nu(c)>0\), Proposition~\ref{prop:octsurfaces} gives \(\gg_{F,c}(\log Y)^{r/2}\) points on the exceptional inverse images with all three products at most \(Y\). Take the height cutoff to be a sufficiently small positive multiple of \(\log Y\). This lower bound does not reverse the height inequality.

\subsection{A bound for fixed marked points}

\begin{lemma}[Fixed marks of prime-power orders]\label{fixedmarks}
Fix distinct points \(a_i\in\mathbb P^1(L)\) over a number field \(L\), with orders \(d_i>1\) that are powers of a common prime \(p\). Suppose
\[
 \sum_i(1-1/d_i)>2.
\]
For a finite place \(w\), define the intersection order of two distinct directions to be the valuation of the determinant of primitive local representatives. For any finite set \(T\) of finite places, the number of \(L\)-directions off the marks whose intersection orders with every \(a_i\) are divisible by \(d_i\) outside \(T\) is at most \(C^{1+|T|}\), with \(C\) depending only on the fixed data.
\end{lemma}
\begin{proof}
Number the marks so that \(d_1\le d_2\le\cdots\) and set \(d=d_1\), \(e=d_2/d\). There are at least three marks and \(e\) divides \(d_3\). Send the first two marks to zero and infinity in a coordinate \(t\), writing the others as \(\lambda_i\). Outside finitely many fixed places this preserves intersection orders since a representing matrix is integral with unit determinant. Enlarge the ground field once to include the roots of unity of the indicated orders and all \(d\) roots \(\alpha_{ij}\) of \(x^d=\lambda_i\). Consider the smooth projective model \(Z\) of
\[
 t=x^d,\qquad z^e=x-\alpha_{31},\qquad
 y_{ij}^{d_i}=\frac{x-\alpha_{ij}}{x-\alpha_{i1}}
 \quad(i\ge3,\ 2\le j\le d).
\]
First adjoin the \(y_{ij}\) to the function field of the \(x\)-line. Each new equation has full degree by the valuation at its numerator zero, where all earlier radicals are units. At infinity these ratios are units, so the cover is geometrically unramified there. Adjoining \(z\) last therefore gives full degree \(e\) by its simple pole on the right. This proves geometric connectedness. Over the algebraic closure the ramification indices over zero and infinity on the \(t\)-line are \(d_1\) and \(de=d_2\). Each point over \(\lambda_i\) has index \(d_i\), since in the completed local field every unit has all the required roots, and the simple poles at the common denominator give the same index as the simple numerator zeros. The extra radical at \(\alpha_{31}\) does not change that index because \(e\mid d_3\). There is no other branching. Riemann--Hurwitz gives
\(2g(Z)-2=\deg(t)(\sum_i(1-1/d_i)-2)>0\).

Enlarge the fixed field further to a field \(K\) over which \(\operatorname{Jac}(Z)[p]\) is rational. Let \(U\) contain all places above \(T\), the archimedean places and a fixed finite set covering the coordinate change, primes above \(p\), bad reduction of the Jacobian, and places where the \(\alpha_{ij}\) fail to be distinct nonzero residues. Thus \(|U|\ll1+|T|\). Every counted direction lifts to \(Z(M)\) for some Galois \(p\)-extension \(M/K\) of bounded degree unramified outside \(U\). Indeed adjoin one \(x\) and then all indicated radicals for every conjugate of \(x\). These are successive Kummer extensions and the resulting field is normal. The first root is unramified away from \(U\) by the orders at zero and infinity. If \(x\) has a pole, all ratios are units and the order of \(x-\alpha_{31}\) is the pole order with negative sign. It is divisible by \(e\) since the pole order of \(t\) is divisible by \(d_2\) and the first step is unramified here. Otherwise at most one difference \(x-\alpha_{ij}\) has positive valuation, which then equals the valuation of \(t-\lambda_i\) and is divisible by \(d_i\). In particular a positive order at \(\alpha_{31}\) is divisible by \(e\). Removing a power of a uniformizer reduces unramifiedness to Hensel lifting of units.

Let \(G\) be the Galois group of the maximal pro-\(p\) extension of \(K\) unramified outside \(U\). The unit and class group argument of Lemma~\ref{pairdescent} gives \(k=\dim_{\F_p}\operatorname{Hom}_{\rm cont}(G,\F_p)\ll1+|U|\). Elements dual to a character basis topologically generate \(G\), since a proper closed subgroup has proper image in a finite \(p\)-group quotient and is therefore killed by a nonzero character. If \([M:K]\le D\), there are at most \((D!)^k\) possibilities for \(M\), by the regular permutation representation of each quotient. The subgroup fixing \(M\) has at most \(2Dk\) generators by Schreier rewriting with coset representatives. Every cyclic degree-\(p\) extension of \(M\) unramified outside the places above \(U\) lies in the same tower, since its normal closure is a compositum of conjugate cyclic extensions over \(M\). The Kummer injection for the Jacobian over \(M\) therefore gives rank at most \(4g(Z)Dk\), using its rational \(p\)-torsion and good reduction as in Lemma~\ref{pairdescent}. Applying \cite[Theorem~1.1]{dgh5} over fields of bounded degree and summing over \(M\) proves the claim.
\end{proof}

\subsection{Selecting Galois orbits of roots}\label{orbsec}
Let \(P,Q\) be fixed separable binary forms of common degree \(n\) over \(F\). Let \(q=p^a>1\) divide \(n\), with \(p\) prime, and assume
\[
 n(1-1/q)>2 .
\]
This is equivalent to \((q-1)(n-2)/2>1\). We count projective points \(X\) with \(P(X_0,X_1)=Q(X_2,X_3)=b\ne0\). The two directions are defined and \(T_q(b)\) is intrinsic.

Choose a finite Galois extension \(L/F\) splitting \(P\). Let \(\Omega\) be the set of Galois orbits on its \(n\) projective roots. Fix a factorization over \(L\) into linear forms times a scalar. Omit a fixed finite set \(S\) of primes of \(F\) containing the ramified primes and those below places where the scalar is not a unit, the factors are not integral and primitive, or distinct roots have the same reduction.

At \(v\notin S\) use a primitive local representative \(u\) of the first direction. The order \(v(P(u))\) is nonnegative and differs from \(v(b)\) by a multiple of \(n\). If it is positive, at each \(w\mid v\) precisely one linear factor vanishes on \(u\) modulo \(w\). Its order is \(v(P(u))\), since the other factors are units and \(w/v\) is unramified. Changing \(w\) conjugates the root, so its orbit \(O_v\in\Omega\) is well defined. In particular \(O_v\) exists for every \(v\in T_q(b)\setminus S\).

Call a subset \(D\subseteq\Omega\) a test if
\[
 (1-1/q)\sum_{O\in D}|O|>2 .
\]
Define its support and cost by
\[
 T_D(X)=\{v\in T_q(b)\setminus S:O_v\in D\},\qquad
 R_D(X)=\prod_{v\in T_D(X)}Nv .
\]
The full set is always a test. These products count primes of \(F\) once each, regardless of the splitting degrees in \(L\).

\begin{introtheorem}[Tests on Galois orbits]\label{orbittest}
For a fixed test \(D\) and any fixed \(Z\ge1\), only finitely many \(X\) have \(R_D(X)\le Z\), without a restriction on the other orbits. Give the tests nonnegative weights \(\lambda_D\) of sum one and put
\[
 \alpha=\max_{O\in\Omega}\sum_{D\ni O}\lambda_D .
\]
For every \(\epsilon>0\) and \(Y\ge1\),
\[
 \#\{X:R_q(b)\le Y\}\ll_{F,P,Q,q,\epsilon}Y^{\alpha+\epsilon}.
\]
One can use the smaller of the exponents obtained from the two forms.
\end{introtheorem}
\begin{proof}
Suppose \(T_D(X)\subseteq T\). Over \(L\), mark the roots in the orbits of \(D\), each with order \(q\). At a place outside those above \(S\cup T\), every marked intersection order is divisible by \(q\). Indeed the only possible positive order is the one computed above, and if this order fails divisibility at a selected root then \(v\in T_D(X)\). By Lemma~\ref{fixedmarks} the number of first directions is at most \(C^{1+|T|}\). The weight inequality is precisely the hypothesis there, the ignored places and collisions are fixed, and at most \([L:F]|T|\) places lie over \(T\). Counting \(L\)-points bounds the number of \(F\)-directions. This step requires no height bound.

For each such direction choose \(u\in F^2\) representing it. Scale the entire point so its first pair is \(u\). With \(\beta=P(u)\) the second direction then lifts to the smooth model of \(\beta y^q=Q(t,1)\) as in Theorem~\ref{pairbound}. In particular \(T_q(\beta)=T_q(b)\) is already fixed by the first direction. Lemma~\ref{pairdescent} gives at most \(C_1^{1+|T_q(\beta)|}\) second directions, with at most \(n\) relative scalars for each. If \(R_D(X)\le Z\), the possible supports \(T_D(X)\) form a finite list. These two successive finite counts prove the first assertion. No bound for the size of \(T_q(\beta)\) in terms of the selected support was used.

For the quantitative assertion, each prime outside \(S\) contributes through a single orbit, whence
\[
 \sum_D\lambda_D\log R_D(X)
 \le \alpha\log R_q(b)\le\alpha\log Y .
\]
Thus some test of positive weight has \(R_D(X)\le Y^\alpha\). For each test sum the first direction bound over squarefree ideals of \(F\) of norm at most \(Y^\alpha\), using their supports as \(T\). The ordered factorization estimate in Theorem~\ref{pairbound} gives \(O(Y^\alpha(1+\log Y)^A)\) first directions. There are only finitely many tests. For every retained direction that contributes a point, \(\prod_{v\in T_q(\beta)}Nv\le Y\). Hence \(C_1^{|T_q(\beta)|}\ll_{\epsilon}Y^{\epsilon/2}\), by absorbing the finitely many primes with \((Nv)^{\epsilon/2}<C_1\) into the constant. Absorb also the logarithmic factor and sum the bounds. Interchanging the two pairs proves the final assertion.
\end{proof}

\begin{corollary}[A split form]\label{orbitsplit}
If one form splits over \(F\), put \(k=\lfloor2q/(q-1)\rfloor+1\). One may take \(\alpha=k/n\). In degree eight the exponents are \(3/8\) for \(q=4\) and \(5/8\) for \(q=2\), before the loss of \(\epsilon\).
\end{corollary}
\begin{proof}
Give equal weights to all \(k\)-subsets of the roots. Each root occurs with probability \(k/n\). This is optimal for this averaging procedure on a split form, since the expected number of selected roots is at least \(k\) and at most \(n\alpha\).
\end{proof}

\begin{corollary}[Two quartic factors]\label{orbitequal}
Over every number field \(F\) the number of projective solutions of
\[
 X_0^8-X_2^8=X_3^8-X_1^8=b\ne0,\qquad R_4(b)\le Y
\]
is \(O_{F,\epsilon}(Y^{1/2+\epsilon})\). A bound on
\(\min\{R_4(X_0^4-X_2^4),R_4(X_0^4+X_2^4)\}\) alone implies finiteness.
\end{corollary}
\begin{proof}
The roots of each quartic factor of \(x^8-z^8\) are a union of orbits of weight \(4(1-1/4)=3\). These two tests partition the roots. Give each weight \(1/2\). Outside \(S\), enlarged to contain the dyadic places, the factors cannot vanish simultaneously at a primitive pair. Scaling changes their orders by multiples of four. Thus the primes of each quartic with order indivisible by four outside \(S\) are precisely its test support. Apply Theorem~\ref{orbittest} and take the union of the two finite sets for the last assertion.
\end{proof}

\begin{lemma}[Squarefree ideals containing a fixed support]\label{idealsfixed}
For a finite set \(W\) of prime ideals put \(u=\prod_{v\in W}Nv\). Let \(\max(1/2,1-1/[F:\Q])<\theta<1\) and \(\eta>0\). Uniformly in \(W\), the number of squarefree integral ideals of norm at most \(Y\) divisible by every prime in \(W\) equals
\[
 \frac{\operatorname{Res}_{s=1}\zeta_F(s)}{\zeta_F(2)}
 Y\prod_{v\in W}(1+Nv)^{-1}
 +O_{F,\theta,\eta}((Y/u)^\theta u^\eta).
\]
\end{lemma}
\begin{proof}
Divide by the prescribed product. The remaining ideals have Dirichlet series
\[
 \zeta_F(s)\,\zeta_F(2s)^{-1}\prod_{v\in W}(1+(Nv)^{-s})^{-1}.
\]
The factors after \(\zeta_F(s)\) have absolute coefficient sum at \(\theta\) at most
\(\zeta_F(2\theta)\prod_{v\in W}(1-(Nv)^{-\theta})^{-1}\ll_{F,\theta,\eta}u^\eta\),
since each sufficiently large local factor is bounded by \((Nv)^\eta\). Convolve with the classical ideal count
\(\#\{\mathfrak a:N\mathfrak a\le x\}=x\operatorname{Res}_{s=1}\zeta_F(s)+O_{F,\theta}(x^\theta)\),
valid also for \(0<x<1\) by the trivial bound. Taking \(x=Y/u\) divided by each convolution index gives the formula.
\end{proof}

\begin{corollary}[Moments for alternative pairings]\label{octmean}
On a fixed set \(\mathcal X\) of projective points suppose there are finitely many presentations as in Theorem~\ref{orbittest}, obtained by fixed invertible coordinate changes, indexed by \(i\). Each common value must be nonzero on \(\mathcal X\). Write \(U_i(X)=T_{q_i}(b_i(X))\), and suppose each presentation admits an exponent \(\alpha_i<1\) there. Set \(\alpha=\max_i\alpha_i\) and
\[
 N(T)=\#\{X\in\mathcal X:U_i(X)\subseteq T\text{ for some }i\}.
\]
For each integer \(j\ge1\) and \(\max(\alpha,1/2,1-1/[F:\Q])<\theta<1\),
\[
 \sum_{\prod_{v\in T}Nv\le Y}N(T)^j
 =\frac{\operatorname{Res}_{z=1}\zeta_F(z)}{\zeta_F(2)}Y
 \sum_{(X_1,\ldots,X_j)\in\mathcal X^j}
 \Pr\big(\forall l\ \exists i:\ U_i(X_l)\subseteq\mathcal T\big)
 +O_{j,\theta}(Y^\theta),
\]
where primes belong to \(\mathcal T\) independently with probabilities \(1/(1+Nv)\). The constant converges. For equal sums over \(\Q\) one can allow either of the two nonzero cross differences with \(q=4\), giving any \(\theta>1/2\) below one. Over a field containing \(\mu_8\) the two differences also allow \(q=2\) with \(\alpha=5/8\).
\end{corollary}
\begin{proof}
For one prescribed presentation per point, count tuples whose union of supports has norm at most \(Y\). After a prefix of union \(W\), ignore \(W\) in the next orbit test. For the cost outside \(W\) in a dyadic range up to \(Z\), the first direction bound becomes
\(C^{1+|W|} Z^\alpha(1+\log Z)^A\). Indeed the extra places above \(W\) can be included in the permitted set, keeping the splitting field and collisions fixed. The second direction costs at most \(C_1^{1+|U_i(X)|}\) times the scalar bound. Both exponents in the exponential factors count primes in sets of norm at most \(Y\), and hence these factors together cost \(O_\delta(Y^\delta)\) for every \(\delta>0\). For successive new costs in dyadic intervals with upper endpoints \(Z_l\), we have \(\prod_l Z_l\le 2^j Y\). Multiplying the bounds and summing over \(O_j((1+\log Y)^j)\) interval choices gives \(O_{j,\epsilon}(Y^{\alpha+\epsilon})\) tuples for any \(\epsilon>0\).

Apply inclusion-exclusion to the choices for each point. Every term requires the union of one or more supports per point, so its tuple count at bounded union norm is at most the bound just proved, by retaining one choice per point. Apply Lemma~\ref{idealsfixed} to each union of norm \(u\). For \(\eta>0\) with \(\alpha+2\eta<\theta\), the tuple bound with loss \(\eta\) gives a convergent sum of \(u^{-\theta+\eta}\) by dyadic summation. Hence the total error is \(O(Y^\theta)\) and the main series converges absolutely. Recombining their coefficients gives precisely the probability stated above. The two applications follow from Corollaries~\ref{orbitequal} and~\ref{orbitsplit}.
\end{proof}

These bounds give no upper bound on either quartic product as \(X\) varies. They do not imply finiteness of unrestricted equal sums. If a single orbit contains every root, the only test on that side is the full set, and the logarithmic estimate in Theorem~\ref{pairbound} is stronger.

\subsection{Where the odd support can concentrate}\label{both8}
For a fixed nonzero cross difference \(b=X_0^8-X_2^8=X_3^8-X_1^8\) put \(D=R_2(b)\). At each nondyadic prime of odd order of \(b\), take primitive local coordinates separately in each pair. Call a side positive if its ratio is a primitive eighth root in the residue field, equivalently its sum of fourth powers vanishes there. Let \(J\) be the product of the norms of primes positive on both sides. These conditions are projectively invariant.

\begin{proposition}[Two simultaneous tests without a height bound]\label{concentration8}
For \(0\le\eta<1\), all points with \(D\le Y\) and \(J\le D^\eta\) number
\[
 O_{F,\epsilon}\big(Y^{(2+\eta)/3+\epsilon}\big).
\]
For this subfamily and this fixed cross difference Corollary~\ref{octmean} holds with odd supports, with \(\alpha\) there replaced for the \(j\)-th moment by \(1-(1-\eta)/(3j)\). Alternatively if just the positive product on one specified side is at most \(D^\eta\), the exponent for points is \((1+2\eta)/3\), up to \(\epsilon\). This last restriction holds if primes of norm \(1\bmod8\) in the odd support have product at most \(D^\eta\).
\end{proposition}
\begin{proof}
A nondyadic prime of odd order meets exactly one of the factors
\[
 x^4+z^4,\quad x-z,\quad x+z,\quad x^2+z^2
\]
on each side. For either side write \(U\) for its positive product. The first factor and any one of the last three together contain at least five roots. They form a test under Theorem~\ref{orbittest}. The cheapest of the three resulting tests costs at most \(U(D/U)^{1/3}\). This proves the one-sided assertion by the direction count in that theorem. The residue condition follows by Lagrange's theorem. The two positive products have product at most \(DJ\), so the cheaper side has \(U\le D^{(1+\eta)/2}\). Taking a union over the two sides proves the point bound.

For tuples of union norm at most \(Y\), put a point of largest \(D\) first, with \(X/2<D\le X\) dyadic. This point costs \(O_\epsilon(X^{(2+\eta)/3+\epsilon})\). For each later point use the full test outside the preceding union, exactly as in Corollary~\ref{octmean}, paying at most the norm of the new support times \(Y^\epsilon\) per dyadic range. Their new products multiply to at most \(\min(2Y/X,X^{j-1})\). Splitting at \(Y^{1/j}\) gives the stated exponent with an arbitrarily small loss, sufficient for the same convergent summation. The argument does not require \(J\le D^\eta\) to persist after deleting primes.
\end{proof}

\begin{corollary}[Partial cyclotomic splitting]\label{partial8}
If \(F\cap\Q(\mu_8)\ne\Q\), the full odd support admits an exponent below one in Theorem~\ref{orbittest} and Corollary~\ref{octmean}, with no restriction on \(J\) or height. One may take \(5/8\) when \(i=\sqrt{-1}\in F\) and \(2/3\) otherwise.
\end{corollary}
\begin{proof}
The split case is Corollary~\ref{orbitsplit}. In the quadratic intersection case the primitive eighth roots give two pairs. If \(i\) belongs to \(F\), the remaining roots are four singletons. Take both pairs and one singleton with probability \(1/4\), and one pair and three singletons otherwise, choosing uniformly within each type. Each root occurs with probability \(5/8\). Otherwise there are three pairs and two singletons. Two pairs and one singleton chosen uniformly suffice, at maximum load \(2/3\).
\end{proof}

For \(\Q\), a test on just one side must include the degree-four primitive orbit. Thus this argument singles out the simultaneous positive contribution as a remaining obstacle. It gives no estimate with a uniform exponent below one for all odd supports there.

\subsection{Four marked roots with one stronger order}\label{mixedtest9}
We can use failed fourth divisibility selectively. This gives a stronger exceptional-set description even when the primitive eighth roots are a single orbit. Continue to use a fixed difference
\(b=X_0^8-X_2^8=X_3^8-X_1^8\ne0\).
At each of the two directions \([x:z]\), use the four factors
\[
 G_+=x^4+z^4,\qquad L_1=x-z,\quad L_2=x+z,\quad L_3=x^2+z^2.
\]
In this subsection omit dyadic places, which affect the products by bounded factors. Write \(D,D_4\) for the products of norms of primes with order of \(b\) odd and not divisible by four, respectively. For a factor \(A\) from the list write \(M_A,E_A\) for the products where its order at primitive local coordinates is odd and is \(2\bmod4\), respectively. Put
\[
 U=M_{G_+},\quad M=\prod_{i=1}^3M_{L_i},\quad E_-=\prod_{i=1}^3 E_{L_i}.
\]
At each side separately \(UM=D,\ E_{G_+}E_-=D_4/D\). Primitivity is essential here because some factors have odd degree.

\begin{proposition}[Three simultaneous costs]\label{mixed9}
On each side form the three numbers
\[
 U M^{1/3},\qquad U E_{G_+},\qquad M\min_i E_{L_i}.
\]
Let \(J_*\) be the minimum of all six numbers. Then uniformly for \(1\le Z\le Y\),
\[
 \#\{X:D\le Y,\ J_*\le Z\}\ll_{F,\epsilon}ZY^\epsilon,\qquad
 J_*^7\le D^3D_4 .
\]
Consequently if \(D_4\le D^{1+\tau}\) with \(0\le\tau<3\), the count through \(D\le Y\) is \(O_{F,\epsilon}(Y^{(4+\tau)/7+\epsilon})\), without a height condition.
\end{proposition}
\begin{proof}
The first cost is obtained by adjoining the cheapest minus orbit collection to the four plus roots at order two as in Proposition~\ref{concentration8}. For the second, require order four on each plus root. This has total weight three. For the third mark all four minus roots at order two, then upgrade the roots of one \(L_i\) to order four. The weight is \(2+\deg L_i/4>2\), and all orders are powers of two. The support of failed tests downstairs has product \(M E_{L_i}\). Selecting a least \(E_{L_i}\) gives the asserted third cost. This also works when the quadratic splits since both of its roots can be upgraded together.

Over a fixed splitting field Lemma~\ref{fixedmarks} bounds directions for every permitted support downstairs by \(C^{1+|T|}\), absorbing the bounded number of places upstairs and fixed exceptions. Summing over the squarefree ideals through \(Z\) gives \(O_\epsilon(Z^{1+\epsilon})\). For each retained first direction the second direction costs \(O_\epsilon(Y^\epsilon)\) by Lemma~\ref{pairdescent} with exponent two and the scalar count. This step deliberately uses the odd support, even when a fourth-order test was used in the first direction. Sum over the finite choices and shrink the intermediate losses. Finally \(\min_i E_{L_i}\le E_-^{1/3}\) and on either side
\[
 (UM^{1/3})^3(UE_{G_+})(M E_-^{1/3})^3
 =D^4 E_{G_+}E_-=D^3 D_4.
\]
This proves the remaining claims.
\end{proof}

\begin{corollary}[All integral moments on a larger subfamily]\label{mom9}
For \(0<\delta<2/5\) restrict to the fixed difference and the points where \(J_*\le D^{1-\delta}\). Corollary~\ref{octmean} holds for odd supports with exponent \(1-\delta/j\) in place of \(\alpha\) for the \(j\)-th moment. Every remaining point satisfies on \emph{both} sides
\[
 M<D^{3\delta/2},\qquad
 E_{L_i}>D^{1-5\delta/2}\ (1\le i\le3),\qquad
 D_4>D^{4-7\delta}.
\]
\end{corollary}
\begin{proof}
A point of largest \(D\) in a tuple costs \(O_\epsilon(X^{1-\delta+\epsilon})\) in \(X/2<D\le X\). As in Proposition~\ref{concentration8} the remaining points cost at most \(Y^\epsilon\min(2Y/X,X^{j-1})\) by counting newly introduced odd primes. No additional support is charged for these points. Optimizing at \(Y^{1/j}\) and applying the squarefree summation proves the first claim. The displayed moment convention omits dyadic places. Including them calls for the corresponding local probability factors and can change the constant, but only finitely many local support patterns occur and the exponent is unchanged. On the complement \(UM^{1/3}=DM^{-2/3}>D^{1-\delta}\). The third cost gives \(E_{L_i}>D^{1-\delta}/M\). The last inequality follows from the product estimate.
\end{proof}

\subsection{Odd valuations at the genus-one boundary}\label{bound7}
The four roots of a quartic at order two have weight exactly two. This boundary is useful when one keeps the height as a second parameter. Write \(H\) for absolute multiplicative height.

\begin{lemma}[Quartic directions]\label{dir7}
Let \(G\) be a fixed separable binary quartic over \(F\), and \(d\in F^\times/F^{\times2}\). Write \(D=R_2(d)\). The number of directions \(u\) of height at most \(B\ge2\) with \([G(u)]=d\) is at most
\[
 C\left(1+C\sqrt{\frac{\log(2B)}{\log(2D)}}\right)^{C(1+|T_2(d)|)}.
\]
\end{lemma}
\begin{proof}
Over a fixed splitting field \(L/F\), choose a branch point for origin on the genus-one double cover \(E_G\) of \(\mathbb P^1\) defined by \(G\). The deck involution is negation. Each direction lifts over \(L(\sqrt d)\) to a point transforming by the quadratic character, with canonical height at most \(C\log(2B)\) by the degree-two map to the line. The rank of this subgroup is \(O(1+|T_2(d)|)\) by the Kummer part of Lemma~\ref{pairdescent}, which applies also in genus one. Torsion has bounded order in aggregate by Northcott, since all these points lie on a fixed curve and have bounded degree.

Every nontorsion point \(P\) of the subgroup has \(\widehat h(P)\gg\log(2D)\). Indeed its direction \(t\) is \(L\)-rational, and the class of \(G(t)\) over \(L\) is that of \(d\), including when \(d\) becomes a square. Outside the fixed ramified primes each odd order downstairs stays odd at all places above it. The sum of their log norms is bounded by \(O(1+h(t))\), using an affine representative, the height bound for a quartic and the product formula for zeros and poles. The direction at infinity is handled in the other chart. Thus \(\log(2D)\ll1+\widehat h(P)\), and Northcott gives a uniform positive minimum for nontorsion. Apply disjoint-ball packing in the canonical height norm on the free quotient, since the lower bound applies to every nontorsion difference. This proves the lemma.
\end{proof}

\begin{proposition}[A height window for odd valuations]\label{win7}
Let \(P,Q\) be fixed separable binary octics over \(F\), with \(P=G_1G_2\) a product of quartics over \(F\). For fixed \(A>0\) and \(\epsilon>0\) the number of projective points on \(P(X_0,X_1)=Q(X_2,X_3)=b\ne0\) with \(R_2(b)\le Y\) and \(H(X)\le(2Y)^A\) is
\[
 O_{F,P,Q,A,\epsilon}(Y^{1/2+\epsilon}).
\]
For equal sums either nonzero cross difference can be used, including over \(\Q\). For a diagonal surface the minimum over the three pairings works if in each pairing one side factors into two quartics over \(F\).
\end{proposition}
\begin{proof}
Outside a fixed bad set at most one factor has positive order in primitive local coordinates. The two products \(D_i=R_2(G_i(u))\) therefore satisfy \(D_1D_2\ll Y\). Use a cheaper factor, with \(D_i\ll\sqrt Y\). The direction has height at most \(H(X)\). For each support there are \(O(2^{|T_2|})\) possible square classes by the fixed unit and class groups. Uniformly for \(D\ll\sqrt Y\) the bound in Lemma~\ref{dir7} is \(Y^{o(1)}\). To see this put \(x=\log(2Y)\), \(z=\log(2D)\). The number of distinct prime factors is \(O_F(1+z/\log(2+z))\), by ordering prime norms and using at most \([F:\Q]\) above a rational prime. The logarithm of the bound is at most
\[
 O_A((1+z/\log(2+z))\log(2+x/z))=o(x)
\]
by splitting at \(z=\sqrt x\) and using boundedness of \(t\log(2+1/t)\) on \(0<t\le2\). Sum over \(O_F(\sqrt Y)\) squarefree ideals. A fixed first direction fixes the common square class, of support product at most \(Y\). Lemma~\ref{pairdescent} for \(Q\) costs \(Y^{o(1)}\) further choices, and the relative scalar has at most eight values. For the cross differences use \(x^8-z^8=(x^4-z^4)(x^4+z^4)\), then take a finite union.
\end{proof}

The argument even allows \(\log(2H(X))\le(\log(2Y))^{1+o(1)}\), with a fixed function tending to zero in the exponent. The extra logarithmic cost is at most \(o(\log x)(1+z/\log(2+z))=o(x)\) uniformly in the same range.

\begin{corollary}[All fixed moments in the height range]\label{winmom7}
On the intrinsic subset \(H(X)\le(2R_2(b))^A\) of Proposition~\ref{win7}, the moment formula of Corollary~\ref{octmean} holds for this one presentation with \(q=2\), every fixed positive integer \(j\), and every \(\theta>\max(1/2,1-1/[F:\Q])\) below one.
\end{corollary}
\begin{proof}
In counting tuples with union of support product at most \(Y\), let \(W\) be the preceding union. If the next point costs at most \(Z\) in primes outside \(W\), the cheaper quartic measured outside \(W\) has product \(O(\sqrt Z)\). For the rest of its support there are at most \(O(2^{|W|})=Y^{o(1)}\) choices, absorbing fixed bad primes. Its full product is \(O(Y)\), by the primitive valuation argument, and the height is at most \((2Y)^A\). Thus Lemma~\ref{dir7} and the second-direction estimate cost \(Y^{o(1)}\) per exact support, uniformly. The number of next points is \(O_\epsilon(Y^\epsilon\sqrt Z)\). Dyadic multiplication for the successive new costs gives \(O_{j,\epsilon}(Y^{1/2+\epsilon})\) tuples after adjusting \(\epsilon\). Now apply the same squarefree ideal summation as in Corollary~\ref{octmean}.
\end{proof}
The estimates leave open the contribution of points above this height range and do not bound the minimum off the exceptional octics.

\subsection{The size of the exceptional directions}\label{heightmix9}
For a direction \(v\) let \(H(v)\) be its absolute multiplicative height. Put \(H_*=\min(H([X_0:X_2]),H([X_3:X_1]))\). The use of a minimum permits the other direction to be arbitrarily large.
\begin{proposition}[Arbitrary fixed powers of logarithmic height]\label{longheight9}
Fix \(A>1\), use \(B\ge2\) for height bounds, and omit all dyadic places in \(D,D_4\). There is a constant \(\delta_A\in(0,2/5)\) depending on \(F,A\) such that the subfamily
\[
 J_*\le D^{1-\delta_A}
 \quad\text{or}\quad
 \log(2H_*)\le(\log(2D))^A
\]
has count \(O_{F,A,\epsilon}(Y^{1-\delta_A+\epsilon})\) through \(D\le Y\) and the moment conclusion of Corollary~\ref{mom9}. On its complement both sides satisfy the three lower or upper bounds there. Furthermore the number of complementary points with \(H_*\le B\), regardless of the value of \(D\), is
\[
 \ll_{F,A}\exp\big(2(\log(2B))^{1/A}\big).
\]
\end{proposition}
\begin{proof}
Write \(x=\log(2Y)\), and treat \(x\) large. Only points failing the first condition and satisfying the second need a new estimate. Use the direction of smaller height. By Corollary~\ref{mom9} the odd cost of \(x_0^4-z_0^4\) in this direction, now including dyadic primes and writing the coordinates as \(x_0,z_0\), is at most \(C_F Y^{3\delta_A/2}\). Denote this cost by \(M'\). Fix its support. By the unit theorem and the class group there are \(O_F(2^{\omega(M')})\) possible square classes, where \(\omega(M')\) here counts the places of the support. Apply Lemma~\ref{dir7} to the minus quartic. With \(w=\log(2M')\), the logarithm of the resulting bound, including the choices of class, is at most
\[
 C_1(1+w/\log(2+w))\log(2+C_1 x^A),
\]
for a constant \(C_1\) independent of \(A,\delta_A\). Here we used the prime-count bound in Proposition~\ref{win7} and discarded the denominator \(\log(2M')\) inside the square root at bounded cost. The function \(w/\log(2+w)\) is increasing. Substituting \(w\le 3\delta_A x/2+O_F(1)\) shows the last display is at most \(C_2 A\delta_A x+o_{F,A,\delta_A}(x)\) for some \(C_2\) independent of \(A,\delta_A\). Sum over \(O_F(Y^{3\delta_A/2})\) supports and use the full octic at exponent two for the other direction. Choose
\(\delta_A=1/(4+2C_2 A)\), increasing \(C_2\) if necessary. The exponent \((3/2+C_2 A)\delta_A\) is below \(1-\delta_A\). The largest-cost tuple proof of Corollary~\ref{mom9} therefore applies to the union as well.

On the complement \(D\le\exp((\log(2B))^{1/A})\) whenever \(H_*\le B\). The fixed-difference count in Theorem~\ref{pairbound} at exponent two gives the claimed bound after absorbing a logarithmic power. This comparison describes exceptional size in height order only. It gives no uniform power saving for the complementary points in odd-support order.
\end{proof}

\subsection{A larger range by averaging the prime count}\label{heightlog10}
We keep a single presentation \(P(X_0,X_1)=Q(X_2,X_3)=b\ne0\) with fixed separable octics and \(P=G_1G_2\) a product of quartics. Write \(D=R_2(b)\), \(u=[X_0:X_1]\) and \(L(y)=\log\log(e^e y)\) for \(y\ge1\). If \(Q\) also factors into quartics one may take \(u\) to be the direction of smaller height. For \(\eta>0\), let \(\mathcal X_\eta\) consist of the points satisfying
\[
 \log\log(e^e H(u))\le 2+\frac{\log(2D)}{L(D)^{1+\eta}}.
\]
The harmless constant allows small directions. Write \(N_\eta(T)\) for the number of these points with \(T_2(b)\subseteq T\).

\begin{proposition}[All moments beyond fixed logarithmic powers]\label{logwindow10}
For fixed \(\eta>0\) and any positive integer \(j\), putting \(c=c(F,P,Q,\eta,j)>0\), the number of ordered \(j\)-tuples in \(\mathcal X_\eta\) whose union of odd supports has product of norms at most \(Y\) is
\[
 \ll Y\exp\big(-c L(Y)^{1+\eta}\log(2L(Y))\big).
\]
Moreover
\[
 \sum_{\prod_{v\in T}Nv\le Y}N_\eta(T)^j
 =\frac{\operatorname{Res}_{z=1}\zeta_F(z)}{\zeta_F(2)}Y
   \sum_{\mathbf X\in\mathcal X_\eta^j}
   \prod_{v\in W(\mathbf X)}(1+Nv)^{-1}
   +O_{\eta,j,A}\big(Y(\log(2Y))^{-A}\big)
\]
for every \(A>0\), with \(W(\mathbf X)\) the union of the \(j\) supports and with convergent series. This includes either fixed cross difference over \(\Q\) without any bound on the product of simultaneous primitive reductions.
\end{proposition}
\begin{proof}
Let \(W\) denote the union and write \(R(W)=\prod_{v\in W}Nv\). Fix a small positive \(\kappa\), to be chosen below, and call a union large if \(|W|>\kappa L(Y)^{1+\eta}\). For fixed \(W\), Theorem~\ref{pairbound} gives at most \(C_j^{1+|W|}\) tuples even without a height restriction. Set \(v_0=L(Y)^{\eta/2}\) and \(\sigma=1+1/\log(2Y)\). Weight each large union by \(v_0^{|W|-\kappa L(Y)^{1+\eta}}\ge1\). The large-union count is at most
\[
 C_jY^\sigma v_0^{-\kappa L(Y)^{1+\eta}}
 \prod_{v}(1+C_j v_0(Nv)^{-\sigma}).
\]
The logarithm of the product is at most \(C_j v_0\log\zeta_F(\sigma)\ll_{F,j}v_0 L(Y)\) by the Euler product. Since \(1+\eta/2<1+\eta\), this proves the desired bound for the large unions for every fixed \(\kappa>0\).

For the remaining unions choose the points successively. If \(W'\) is the previous union and the new support outside \(W'\) has norm product at most \(Z\), at least one of the two quartics has odd support outside \(W'\) of product \(O(\sqrt Z)\). Indeed the two factors have disjoint roots in reduction outside a fixed set \(S_0\). Away from \(S_0\) their odd supports partition the octic support, using local primitive coordinates and their even degrees. Hence for this cheaper quartic there are \(O_F(\sqrt Z)\) possibilities for the support outside \(W'\cup S_0\) and at most \(2^{|W'|+|S_0|}\) for the rest. Only complete quartic supports of size at most \(\kappa L(Y)^{1+\eta}+|S_0|\) need be considered. Each costs at most a fixed constant times two to that power for the choices of square class.

For \(D\le Y\) the defining window gives
\[
 \log\log(e^e H(u))\ll_\eta 1+\log(2Y)/L(Y)^{1+\eta},
\]
by eventual monotonicity of the right-hand side as a function of \(Y\). Consequently, dropping the denominator inside the square root in Lemma~\ref{dir7} at bounded cost, the logarithm of the direction count per class is at most
\[
 C_0(1+\kappa L(Y)^{1+\eta})
       (1+\log(2Y)/L(Y)^{1+\eta})
 \le C_0\kappa\log Y+o(\log Y)
\]
after enlarging \(C_0\) independently of \(0<\kappa\le1\). A retained direction fixes the square class of \(b\) and its entire support. By Lemma~\ref{pairdescent} the second direction and the relative scalar cost only \(\exp(O(1+\kappa L(Y)^{1+\eta}))=Y^{o(1)}\). The choices for the old primes and the square classes also cost \(Y^{o(1)}\). If either side can supply the low direction, sum the two bounds.

Divide each new cost into dyadic ranges with upper endpoints \(Z_i\), including the singleton one. Their product is at most \(2^jY\). The preceding estimates bound all the remaining tuples by \(Y^{1/2+jC_0\kappa+o(1)}\), including the logarithmically many ranges per coordinate. Choose \(\kappa\) so that \(jC_0\kappa<1/4\).

For the moment apply Lemma~\ref{idealsfixed} to the union \(W\), with \(u=R(W)\) and \(\eta\) arbitrarily small. For \(R(W)\le\sqrt Y\), summing the errors dyadically with the tuple bound gives \(O(Y^{(1+\theta+\epsilon)/2})\), a power saving for small \(\epsilon\). For larger products use \(O_F(Y/R(W))\) both for the actual multiplicity and the predicted main term. The proved tuple bound saves every fixed power of \(\log(2Y)\). Summing on the dyadic scales from \(\sqrt Y\) to infinity with saving \(A+2\) proves convergence and the claimed error.
\end{proof}
This estimate allows \(\log H(u)\) up to a quantity that grows faster than every fixed power of \(\log D\). It trades a power saving for a saving of arbitrary logarithmic order. It leaves open an unrestricted bound of this strength when neither direction satisfies the window.

\subsection{A separate radical implication for diagonal forms}\label{radical11}
Let \(n\ge4\), let the prime power \(q>1\) divide \(n\), and assume \((q-1)(n-2)\ge4\). Take \(P(x,z)=a x^n+c z^n\) with \(a,c\in F^\times\), and \(Q\) any fixed separable binary form of degree \(n\). Write \(h_F=[F:\Q]h\) for relative logarithmic height. For \(\lambda>1\) let \(\mathrm{ABC}_F(\lambda)\) mean that for all \(s\in F\setminus\{0,1\}\)
\[
 h_F(s)\le\lambda
 \sum_{v\,:\,v(s)\ne0\ {\rm or}\ v(1-s)\ne0}\log Nv+O_{F,\lambda}(1),
\]
where \(v\) runs through the finite places. This is the fixed-field inequality in \cite{abc10}. We isolate it as a separate input.

\begin{proposition}[The required radical coefficient]\label{abcwindow10}
Assume \(\mathrm{ABC}_F(\lambda)\) with \(1<\lambda<n/(2+n/q)\). Put
\[
 \beta_\lambda=\frac{\lambda(1-1/q)}{n-\lambda(2+n/q)}.
\]
For every projective solution \(P(x,z)=Q(w,y)=b\ne0\),
\[
 h_F([x:z])\le\beta_\lambda\log R_q(b)+O_{F,P,\lambda}(1).
\]
The point count through \(R_q(b)\le Y\) is \(O_{\epsilon,\lambda}(Y^{2\beta_\lambda+\epsilon})\). In particular for \(n=8,\ q=2\), if \(P\) factors over \(F\) into two quartics, any one \(\lambda<4/3\) in the indicated range implies the unrestricted moment formula of Corollary~\ref{winmom7}, with its power-saving error, for every fixed positive integral moment of this presentation.
\end{proposition}
\begin{proof}
Directions with zero coordinate have bounded height. Otherwise set \(t=x/z,\ s=-a t^n/c\). Then \(h_F(s)=n h_F(t)+O_{F,P}(1)\). Away from the fixed coefficient primes the radical in the hypothesis is supported on zeros and poles of \(t\) and positive orders of \(1-s\). The zeros and poles contribute at most \(2h_F(t)\) by the product formula. At a positive order \(k=v(1-s)\) one has \(k\equiv v(b)\bmod q\), because \(b=c z^n(1-s)\). The inequality
\[
 1\le k/q+(1-1/q)\mathbf 1_{q\nmid k}
\]
bounds the remaining contribution by \(h_F(1-s)/q+(1-1/q)\log R_q(b)\). Now \(h_F(1-s)\le n h_F(t)+O_{F,P}(1)\), proving the first assertion by rearrangement.

There are \(O_F(\exp(2B))\) directions of relative logarithmic height at most \(B\ge0\). Indeed scale the coordinates so their ideal is one of finitely many integral class representatives. Balance their archimedean maxima by a common unit, using the unit lattice, to bound each conjugate by \(O_F(\exp(B/[F:\Q]))\). Counting the two coordinates in the integer lattice proves the estimate. For a fixed direction Lemma~\ref{pairdescent} on \(Q\) costs \(O_\epsilon(Y^\epsilon)\) second directions and there are at most \(n\) scalars. Finally for the quartic factorization use the successive-support proof of Corollary~\ref{winmom7}. Only the first direction needs a height bound there, and it now has polynomial height in its own support. This gives exponent \(1/2+\epsilon\) for tuples even if \(2\beta_\lambda\) exceeds one.
\end{proof}
For either fixed cross difference over \(\Q\), this last implication uses only the rational inequality. If the input holds for every \(\lambda>1\), the limiting count exponents from \(2\beta_\lambda\) at \(n=8,\ q=2,4,8\) are \(1/2,3/8,7/20\), respectively, up to arbitrarily small losses. Bounds in support order alone do not imply finiteness of all nondegenerate solutions.

\subsection{Arbitrary separable forms and support unions}
Extend \(T_q,R_q\) to any integer \(q>1\) by the same valuation test. Take separable forms \(P,Q\) over \(F\) of degree \(n\ge5\), \(q\mid n\). On
\(P(X_0,X_1)=Q(X_2,X_3)=b\ne0\) in projective space put \(u=[X_0:X_1]\), \(U(X)=T_q(b)\). Scaling preserves this set. Let \(D(U)=\prod_{v\in U}Nv\). For a set \(\mathcal X\) of these points let \(N_{\mathcal X}(T)\) count its members with \(U(X)\subseteq T\).

\begin{introtheorem}[Separable forms without a factorization requirement]\label{arbitrary11}
Suppose \(B\ge1\), \(0\le\beta<1/2\) and \(H_F(u)\le B D(U(X))^\beta\) on \(\mathcal X\). Put \(\alpha=2\beta\). For every fixed positive integer \(j\) and \(\epsilon>0\),
\[
 \#\{(X_i)_{i=1}^j\in\mathcal X^j:
 D(\textstyle\bigcup_i U(X_i))\le Y\}
 \ll_{j,\epsilon} Y^{\alpha+\epsilon}.
\]
For \(\max\{\alpha,1/2,1-1/[F:\Q]\}<\theta<1\) one has
\[
 \sum_{D(T)\le Y}N_{\mathcal X}(T)^j
 =\frac{\operatorname{Res}_{z=1}\zeta_F(z)}{\zeta_F(2)}Y
 \sum_{(X_i)\in\mathcal X^j}\prod_{v\in\bigcup_i U(X_i)}(1+Nv)^{-1}
 +O_{j,\theta}(Y^\theta).
\]
Under the fixed-field radical inequality \(\mathrm{ABC}_F(\lambda)\) of Section~\ref{radical11} for all \(\lambda>1\), if \((n-4)(q-1)>2\) both conclusions hold on the whole open surface over \(F\), with
\[
 \alpha=\frac{2(q-1)}{n(q-1)-2q}.
\]
\abcproof{unionproof11}
\end{introtheorem}

For octics and \(q=2\) the last exponent is \(1/2\), even for irreducible octics. The first part is independent of the radical inequality. It uses a smaller height range than the specialized quartic argument. The power saving in the union bound is independent of the moment order. The constants need not be uniform in \(j\).

\subsection{From a height bound to a bound on unions}\label{unionproof11}
The difficulty in tuples is that the previously used primes can support another point for free. A congruence count in the first direction removes their contribution.

\begin{lemma}[Directions in one residue class]\label{lattice11}
Let \(H\ge1\). Prescribe one point of the residual projective line at each prime dividing a squarefree ideal \(\mathfrak m\) of norm \(M\). The number of \(F\)-rational directions realizing these reductions with \(H_F\le H\) is \(O_F(1+H^2/M)\).
\end{lemma}
\begin{proof}
Write \(d=[F:\Q]\). Choose integral coordinates whose ideal belongs to a fixed finite set of representatives. By the unit theorem all conjugates of both entries can be bounded by \(C_F H^{1/d}\), by balancing the logarithms of the local maxima. The pairs lie in a lattice of index \(M\) in \(\mathcal O_F^2\), since the residual line imposes one linear equation over each residue field. This inclusion remains true when both integral coordinates reduce to zero. If all pairs in the box lie on one \(F\)-line the conclusion follows directly. Otherwise multiply two \(F\)-independent pairs in the box by a fixed integral basis of \(F\), obtaining \(2d\) real-linearly independent lattice vectors of length \(O_F(H^{1/d})\) in the Minkowski embedding. Their parallelepiped bounds the covering radius of the full lattice by \(O_F(H^{1/d})\). The nearest-point cells of the full lattice at points in the box are disjoint up to boundaries, have volume comparable to \(M\) and fit into an enlarged box of volume \(O_F(H^2)\). This proves the estimate.
\end{proof}

\begin{proof}[Proof of the height-restricted part of Theorem~\ref{arbitrary11}]
Fix a prefix of a tuple and let \(W\) denote its union. Keep only prefixes of cost at most \(Y\). For the next point write \(M=D(U(X)\cap W)\), and bound \(D(U(X)\setminus W)\) by \(Z\) with \(1\le Z\le2Y\). Fix the old subset \(U(X)\cap W\), with at most \(2^{|W|}\) choices. Outside a fixed set, each prime in this subset forces \(u\) to reduce to a root of \(P\). Indeed in primitive local coordinates a nonzero residue of \(P\) would give valuation zero, and rescaling changes the order by a multiple of \(q\). There are at most \(n\) choices of root at each prime. Removing the fixed primes changes \(M\) by a bounded factor. For each specification Lemma~\ref{lattice11} gives
\[
 O\big(1+B^2(MZ)^{2\beta}/M\big)=O(Z^{2\beta})
\]
directions. Here \(2\beta<1\) is used to discard the old cost.

Choose a prime \(p\mid q\). Then \((p-1)(n-2)\ge4\), since if \(p=2\) then \(n\ge6\). Fix a representative of the first direction, scaling the entire point accordingly. Now \(b\) is fixed and \(T_p(b)\subseteq U(X)\). By Lemma~\ref{pairdescent} applied with exponent \(p\) to \(Q\), the number of second directions is at most \(C^{1+|U(X)|}\), with at most \(n\) relative scalars per direction. Every factor exponential in \(|W|\) or \(|U(X)|\) costs \(O_\eta(Y^\eta)\) for any \(\eta>0\), by separating primes of bounded norm. Thus each stage costs \(O_\eta(Y^\eta Z^{2\beta})\), after reducing the auxiliary loss if necessary. Rounding each new product up dyadically gives \(\prod_i Z_i\le 2^jY\). Sum over the \(O_j((1+\log Y)^j)\) choices with \(\eta\) sufficiently small. This proves the tuple bound.

For a tuple of union product \(u_0\), the multiplicity among permitted supports is the number of squarefree ideals coprime to its union of norm at most \(Y/u_0\). Lemma~\ref{idealsfixed} gives the asserted main term with error \(O((Y/u_0)^{\theta}u_0^\eta)\) per tuple, including \(u_0>Y\). Choose \(\eta,\epsilon>0\) with \(2\beta+\epsilon+\eta<\theta\). The tuple bound gives convergence of the sum of \(u_0^{-\theta+\eta}\) by dyadic summation, proving both the convergence of the constant and the error estimate.
\end{proof}

\subsection{The radical estimate for a general reduced divisor}
The one-point height calculation is the Belyi--Elkies method. Granville's bound for rational points on quadratic twists over \(\Q\) already gives the corresponding exponent in that case \cite[Theorem~1 and Proposition~1]{granville11}. We give the reduction over the specified field to identify exactly the normalization used for the subsequent union estimate.

\begin{lemma}[Reduced binary divisor]\label{belyi11}
Suppose \(\mathrm{ABC}_F(\lambda)\) holds for all \(\lambda>1\). For the separable form \(P\) in Theorem~\ref{arbitrary11}, and \(u=[x:z]\) off its zero divisor, one has
\[
 \left(n-2-\frac nq-\eta\right)h_F(u)
 \le (1-1/q)\log R_q(P(x,z))+O_{F,P,q,\eta}(1)
 \qquad(\eta>0).
\]
\end{lemma}
\begin{proof}
There exists a polynomial \(\phi\in\Q[t]\) of some degree \(m\ge1\) taking every projective root of \(P\) to \(0,1,\infty\), with all critical values in that set. Here is the construction. Start with a finite Galois-stable set of algebraic numbers containing the finite roots. Whenever it contains \(r>0\) nonrational members, apply the monic rational polynomial of degree \(r\) vanishing at those members. Replace the set by its image together with the finite critical values of this polynomial. The resulting set has at most \(r-1\) nonrational members. The extra values ensure that all finite branch values of the composite are carried along. After finitely many steps the set is rational. Include two distinct rational numbers if necessary and normalize its extreme elements to zero and one by a rational affine map. For an interior rational member \(a/(a+b)\), with \(a,b\) positive integers, apply
\[
 t\longmapsto \frac{(a+b)^{a+b}}{a^a b^b}\,t^a(1-t)^b .
\]
This maps the interval into itself, sends both endpoints to zero and the chosen point to one. All finite critical values belong to \(\{0,1\}\) by differentiation. Thus the cardinality falls, proving the claim including the possible root at infinity.

The reduced inverse image of the three values has degree \(3m-(2m-2)=m+2\) by Riemann--Hurwitz. Its complement to the roots of \(P\) is cut out by a separable form \(G\) of degree \(m+2-n\) over \(F\), possibly constant. Omit the finitely many directions above the three values, absorbing them by changing the constant. Choose integral coordinates of \(u\) in the fixed ideal classes and balance them as in Lemma~\ref{lattice11}. Away from a fixed finite set they are locally primitive and the map has good reduction. If \(\phi(u)\) or \(1-\phi(u)\) is a nonunit there, then \(P(x,z)G(x,z)\) vanishes in reduction. This follows by factoring the numerator, denominator and their difference over a splitting field and removing the primes of their fixed scalar factors.

The sum of the positive orders of \(G(x,z)\), weighted by log norms, is at most \((m+2-n)h_F(u)+O(1)\). Indeed clear fixed denominators and use the product of the archimedean bounds on this nonzero integral value. The corresponding estimate for \(P\) is \(nh_F(u)+O(1)\). Each positive order \(l\) of \(P\) contributes at most \(l/q+(1-1/q)\mathbf1_{q\nmid l}\) times its log norm to the radical. Since \(h_F(\phi(u))=m h_F(u)+O(1)\) by the height formula for morphisms of the line, the radical inequality yields
\[
 \left(\frac m\lambda-m-2+n-\frac nq\right)h_F(u)
 \le (1-1/q)\log R_q(P(x,z))+O_{F,P,q,\lambda}(1).
\]
Choose \(\lambda>1\) so close to one that \(m(1-1/\lambda)\le\eta\). This proves the lemma.
\end{proof}

\begin{proof}[Proof of the unrestricted implication in Theorem~\ref{arbitrary11}]
By the lemma, any
\[
 \frac{q-1}{n(q-1)-2q}<\beta<\tfrac12
\]
is admissible on the whole open surface, with a suitable constant \(B\). The strict inequality on \(n,q\) in the theorem is equivalent to nonemptiness of this interval. In the height-restricted result choose \(2\beta\) sufficiently close to the left endpoint doubled to meet the given \(\epsilon\) and \(\theta\), reducing the auxiliary loss first. The claimed exponents follow. For \(n=8\), \(q=2,4,8\), they are \(1/2,3/8,7/20\). The tuple argument keeps these exponents at every fixed order.
\end{proof}

\begin{proposition}[Specialization of the external radical declaration]\label{abcsource11}
The fixed-degree clause of \texttt{AbcInequalityFields} in \cite{bridgeabc11} gives the input of Lemma~\ref{belyi11} for every \(\lambda>1\). For the diagonal octic conclusion of Proposition~\ref{abcwindow10} the single parameter \(j_0=3\) in that clause suffices.
\end{proposition}
\begin{proof}
Let \(d=[F:\Q]\), \(\Delta_F\) be the field discriminant and \(s\ne0,1\). In the cited declaration the multiplicative valuation equals one precisely when the additive order is zero. The finite sum defining the radical uses \(s-1\), with the same orders as \(1-s\). Its numerator is therefore exactly
\(\mathcal R=\sum_{v:\,v(s)\ne0\ {\rm or}\ v(1-s)\ne0}\log Nv\).
The bridge identifies the absolute logarithmic height with \texttt{logHeight} of the affine coordinate in the relative normalization divided by \(d\). Equivalently the relative height is the sum of the positive local logarithms with complex places counted twice, so equals \(h_F(s)\) here. The radical has the same denominator \(d\). Multiplying the fixed-degree clause by \(d\) gives
\[
 h_F(s)\le \left(1+\frac1{j_0+1}\right)(\mathcal R+\log|\Delta_F|)
      +d\,2^{\,2^{((d+3)!)^{160}(j_0+2)^2}} .
\]
The discriminant term is constant for this field. For any prescribed \(\lambda>1\) choose \(j_0\ge0\) with \(1+1/(j_0+1)\le\lambda\), using \(\mathcal R\ge0\). For the diagonal octic \(5/4<4/3\). The formal source \cite{abc10} also states the fixed-field form directly with the finite set of nonunit primes. The specialization above checks the second presentation including its explicit constant. We have used the published declarations as external inputs, without replaying their verification.
\end{proof}

\subsection{The constant in the ordering by odd valuations}
Let \(C_c\) be the coefficient of \(T^{r/2}\) in Proposition~\ref{prop:octsurfaces}. Suppose \(r>0,\ \nu(c)>0\). Let \(N_-(Y)\) and \(N_+(Y)\) count points on the exceptional inverse images in \(X_c^\circ(F)\) with respectively the minimum and maximum of the three \(R_2(b_j)\) at most \(Y\). Write \(f_j=u_0+u_j\) on \(E\). For the upper estimate we isolate the following truncated counting input, as suggested by \cite{octbl}. For each \(j\), every \(\epsilon>0\) and all \(Q\in E(F)\) outside a finite set, assume
\[
 \frac1{[F:\Q]}\sum_{\mathfrak p:\ v_{\mathfrak p}(f_j(Q))>0}
 \log N\mathfrak p\ \ge\ (8-\epsilon)\widehat h(Q)-O_\epsilon(1).
 \tag{TV}\label{eqtv}
\]
This is the curve inequality with reduced boundary the zero divisor of \(f_j\), canonical class zero and ample height associated to \(O\). Changing finitely many places changes the truncated count by a bounded amount.

\begin{proposition}[Comparison of orderings]\label{octconstant}
For either sign one has unconditionally
\[
 \liminf_{Y\to\infty}\frac{N_\pm(Y)}{(\log Y)^{r/2}}
 \ge\frac{C_c}{(8[F:\Q])^{r/2}} .
\]
Under \textup{(TV)} the limit exists with equality. The same equality for the whole open surface follows if in addition the complement of the exceptional inverse images has finitely many \(F\)-points, for example under \textup{(SH)}.
\end{proposition}
\begin{proof}
The unconditional height inequality after Corollary~\ref{pairuniform}, used with cutoff \((\log Y)/(8[F:\Q])-O(1)\), gives the lower bound for the more restrictive maximum. To check the boundary in \textup{(TV)}, every \(f_j\) has pole divisor \(8O\). For \(f_1=2((x+1)^4+16)\) the quartic is separable with resultant \(256\) against \(x^3+x+2\). Hence it gives eight distinct zeros. For \(f_3=(x^2+3-2y)^2-32\), put \(x^2+3-2y=e\,4\sqrt2\), \(e=\pm1\). Substitution gives
\[
 (x^2+3-e\,4\sqrt2)^2-4(x^3+x+2)=0,
\]
of discriminant \(47448064-e\,33554432\sqrt2\). Each root specifies one point. The two sets are disjoint, and \(f_2(x,y)=-f_3(x,-y)\). Thus each reduced zero divisor is linearly equivalent to \(8O\).

Let \(N\) denote the sum in \eqref{eqtv} with valuation multiplicities, normalized by the degree, and \(N_1\) the displayed truncated sum including the degree normalization. Functoriality gives \(N\le h(f_j(Q))=8\widehat h(Q)+O(1)\). Dropping primes of even positive valuation from \(N_1\) costs at most \(N-N_1\), since each dropped prime has multiplicity at least two. The remaining sum is at least \(2N_1-N\). On a lift the projective scalar relating the entries to the permuted \(u_i\) is a fixed constant times an eighth power, by the coordinate with value \(-32\). Thus, up to fixed primes and permutation, every odd positive valuation just counted contributes to the corresponding \(R_2(b_i)\). Consequently \textup{(TV)} gives simultaneously
\[
 \log R_2(b_i)\ge [F:\Q](8-2\epsilon)\widehat h(Q)-O_{\epsilon,F,c}(1).
\]
Apply Proposition~\ref{prop:octsurfaces} with \(h(X)=\widehat h(Q)+O(1)\) to the less restrictive minimum, then let \(\epsilon\) tend to zero. Finite exceptional sets are negligible since \(r>0\).
\end{proof}

\begin{lemma}[The elliptic radical from a fixed-field inequality]\label{octelliptic24}
Assume \(\mathrm{ABC}_F(\lambda)\) for every \(\lambda>1\).
Let \(D\) be a reduced effective divisor on \(E\), defined over
\(F\), of degree \(d>0\) and linearly equivalent to \(dO\).
Off \(D\), let \(N_D^{(1)}(Q)\) be the sum of \(\log Nv\)
over finite places of good reduction where \(Q\) reduces onto
\(D\), divided by \([F:\Q]\). For every \(\epsilon>0\),
\[
 N_D^{(1)}(Q)\ge (d-\epsilon)\widehat h(Q)-O_{F,D,\epsilon}(1)
 \qquad (Q\in E(F)\setminus D).
\]
\end{lemma}
\begin{proof}
Take the degree-two map \(x:E\to\mathbb P^1\). In the polynomial
construction of Lemma~\ref{belyi11} include the branch values of
\(x\), the images of \(D\) and all their conjugates. If the resulting
polynomial is \(\phi\), the composite \(b=\phi\circ x\) has all
branch values in \(\{0,1,\infty\}\), and carries \(D\) into that
set. Put \(m=\deg b\). Its polar divisor is \(mO\). Write \(B\)
for the reduced inverse image of the three values. The ramification
divisor is \(b^*([0]+[1]+[\infty])-B\), since every ramified point
is above one of them. Riemann--Hurwitz and \(K_E\sim0\) give
\(B\sim mO\). Thus \(B-D\) is effective and linearly equivalent
to \((m-d)O\).

Outside fixed bad places the three reduced fibers, their distinct
geometric points and the map extend with the same incidences.
A place in the radical of \(b(Q),1-b(Q)\) therefore meets \(D\)
or \(B-D\). The latter contribution, with the same normalization,
is at most \((m-d)\widehat h(Q)+O(1)\). Indeed its untruncated
local height dominates the first hit at good places, the remaining
local heights are bounded below by effectivity, and the global
height of \(O\) is \(\widehat h+O(1)\) by the degree-two map.
Applying the fixed-field inequality and dividing by \([F:\Q]\)
gives
\[
 m\widehat h(Q)\le
 \lambda\big(N_D^{(1)}(Q)+(m-d)\widehat h(Q)\big)+O_\lambda(1).
\]
Choose \(m(1-1/\lambda)<\epsilon\). The finitely many omitted
points of \(B\setminus D\) are absorbed in the constant.
\end{proof}

\begin{corollary}[Joint support constants on the three octics]\label{octjoint24}
Under the assumption of Lemma~\ref{octelliptic24}, the limit
in Proposition~\ref{octconstant} holds without a separate
assumption \textup{(TV)}. More generally take a nonempty subset
\(J\subseteq\{1,2,3\}\) and choose \(q_i\in\{2,4,8\}\) for
\(i\in J\). On the same exceptional inverse images define
\[
 D_J(X)=\prod_{v\in\bigcup_{i\in J}T_{q_i}(b_i)}Nv .
\]
Then, with \(r>0,\ \nu(c)>0\),
\[
 \#\{X:D_J(X)\le Y\}
 \sim C_c\left(\frac{\log Y}{8|J|[F:\Q]}\right)^{r/2}.
\]
The same formula holds on \(X_c^\circ(F)\) under the additional
input \textup{(SH)}.
\end{corollary}
\begin{proof}
The zero divisors of the \(f_j\) have the required properties by
the calculation in Proposition~\ref{octconstant}. Meeting such a
divisor is equivalent to positive valuation of \(f_j\) outside
fixed places, since the pole is at \(O\) and is disjoint from the
zeros in good reduction outside finitely many places. Thus the
lemma gives \textup{(TV)}. The lower bound there for
\(\log R_2(b_i)\) applies also to \(R_{q_i}(b_i)\) since \(2\mid q_i\).
For the reverse bound use the chart \(X_0=1\) as after
Corollary~\ref{pairuniform}. Negative valuations outside the
coefficient primes are divisible by eight and the height of
\(c_0+c_i(X_i/X_0)^8\) is at most \(8h(X)+O_c(1)\).

We check the overlap. A common zero of \(f_1\) and either other
function would have \((x+1)^4=-16\) and
\((x-1)^8=u_0u_1=-1024\). A common zero of \(f_2,f_3\)
would have \((x+1)^4=16\) and \((x^2+3)y=0\).
The two respective resultants in \(x\), with the second
condition in the latter pair written as
\((x^2+3)(x^3+x+2)=0\), are \(2^{50}\) and \(-12386304\).
Hence the divisors are pairwise disjoint outside fixed primes.
There are no further contributions from poles: at reduction
to \(O\) each pole has order eight, and on passage to the lift
the common scalar is a fixed constant times an eighth power.
The permutations simply relabel the three divisors. It follows
that \(\log D_J(X)=\sum_{i\in J}\log R_{q_i}(b_i)+O_{F,c}(1)\).
The two bounds sandwich this between
\((8-2\epsilon)|J|[F:\Q]h(X)-O_\epsilon(1)\) and
\(8|J|[F:\Q]h(X)+O(1)\). Apply Proposition~\ref{prop:octsurfaces}
and let \(\epsilon\) decrease to zero. The final assertion follows
by the finite complement under \textup{(SH)}.
\end{proof}

\subsection{Joint budgets with and without a height bound}\label{doubleproof12}
The two supports in Theorem~\ref{double12} are nested. The new cost when an extra point is appended depends on which of the two supports has already been recorded. We give both arguments to make the treatment of overlaps explicit.

\begin{proof}[Proof of Theorem~\ref{double12}]
Suppose a finite set \(W\) of old nondyadic places is available for free and write \(d,e\) for the respective products over \(U_2(X)\setminus W\) and \(U_4(X)\setminus W\). In particular \(d\mid e\). At every place outside \(W\), the primitive factorization in Proposition~\ref{mixed9} still charges just one of the four factors on each side. If \(d\le D_0,\ e\le E_0\), the number of choices for the next point is
\[
 \ll_\eta C^{1+|W|}(2D_0E_0)^\eta
       \min\{D_0,(D_0^3 E_0)^{1/7},E_0^{1/2}\}.
\]
Indeed include all places above \(W\) in the permitted set of the first direction. Use the full odd test for the first bound. For the second, the same product of seven costs from Proposition~\ref{mixed9}, computed away from \(W\), is \(d^3 e\). For the third, one of the two quartics has fourth-divisibility support outside \(W\) of product at most \(\sqrt{E_0}\), and its four roots at order four have weight three. In each case sum the direction bound over the squarefree ideals through the chosen cost. The fixed splitting field has only boundedly many places over each old prime. The second direction is bounded by Lemma~\ref{pairdescent} at exponent two, using only \(W\) and the odd primes of product \(d\). Exponential weights in the number of these latter primes and the logarithms in the ideal estimate are absorbed by the displayed arbitrarily small loss. The relative scalar has at most eight choices.

For the two-union count take \(W\) to be the preceding fourth-divisibility union. Then \(\prod d_i\le Y\), since each newly charged odd place occurs at most once, even if an old fourth-divisibility failure now becomes odd. Also \(\prod e_i\le Z\). Round each new cost up to a power of two, keeping one as an option. Products of rounded costs increase by at most \(2^j\). Multiply the same one of the three bounds at all steps, then take the minimum. There are only \(O_j((1+\log(2Z))^{2j})\) boxes. All old costs satisfy \(C^{j|W|}\ll_{j,\eta}Z^\eta\). This proves the first assertion.

For the individual restriction put a point of largest \(D_2\) first and work in a dyadic range \(X_*/2<D_2(X_1)\le X_*\), with \(X_*\ge1\). The extra support \(U_4\setminus U_2\) of each point has product at most \(B X_*^\tau\). Hence \(D_4(\mathbf X)\le B^jY X_*^{j\tau}\). The first assertion gives the exponent \((1+j\tau)/2\) up to small losses since \(X_*\le2Y\).

For the other exponent take \(W\) to be the preceding \emph{odd} union only. Then \(\prod d_i\le Y\), \(d_1>X_*/2\), and \(e_i\le B d_i X_*^\tau\). Applying the middle estimate throughout, or at the first step only and the odd estimate thereafter, gives respectively
\[
 \ll Y^\eta (Y^4 X_*^{j\tau})^{1/7},\qquad
 \ll Y^\eta Y X_*^{-(3-\tau)/7}.
\]
We used the same dyadic convention and adjusted all auxiliary losses. The increasing and decreasing bounds meet at \(X_*=Y^{3/(3+(j-1)\tau)}\), with the resulting exponent exactly the second one in \(\alpha_j\). This argument includes \(\tau=0\) when the first bound is constant in \(X_*\). The number of possible first positions and the logarithmic sum are absorbed by decreasing \(\eta\). For the last assertion choose \(\tau>0\) sufficiently small after fixing \(j,\epsilon\). This proves Theorem~\ref{double12}.
\end{proof}

\begin{corollary}[Moment constant for the two-budget family]\label{budget12}
For \(\mathcal X=\mathcal X(\tau,B)\) put \(N(T)=\#\{X\in\mathcal X: U_2(X)\subseteq T\}\), with \(T\) ranging over all finite sets of finite places. For \(\max\{\alpha_j(\tau),1/2,1-1/[F:\Q]\}<\theta<1\),
\[
 \sum_{\prod_{v\in T}Nv\le Y} N(T)^j
 =\frac{\operatorname{Res}_{z=1}\zeta_F(z)}{\zeta_F(2)}Y
 \sum_{\mathbf X\in\mathcal X^j}\prod_{v\in\cup_i U_2(X_i)}(1+Nv)^{-1}
 +O_{j,\theta}(Y^\theta).
\]
The same holds with \(\alpha_j=1/2\) under the final hypothesis of Theorem~\ref{double12}.
\end{corollary}
\begin{proof}
The ideal count in the proof of Theorem~\ref{arbitrary11} applies to any finite union of places. Group the error by dyadic union norm \(R\). It is \(O(Y^\theta R^{\alpha_j+2\eta-\theta})\) per range by Theorem~\ref{double12}. Choose \(2\eta<\theta-\alpha_j\) and sum, including the omitted tail of the main term. The resulting convergent sum treats dyadic primes as unrestricted.
\end{proof}
For example at \(j=2,\tau=1\) the exponent is \(11/14\), compared with \(6/7\) from a saving on a single largest point. At \(\tau\uparrow3\) the exponent tends to one. The proof supplies no saving there or for unrestricted odd support alone.

\begin{proposition}[An arbitrary diverging height denominator]\label{slow12}
Keep the quartic factorization and notation of Proposition~\ref{logwindow10}. On a fixed set of points suppose
\[
 \log\log(e^e H(u))=o\!\left(\frac{\log(2D)}{L(D)}\right)
 \quad(D\longrightarrow\infty)
\]
uniformly on that set. Its conclusions on moments with error \(O_{j,A}(Y(\log(2Y))^{-A})\) hold for every fixed \(j,A>0\) with \(j\) integral. The tuple count is \(O_{j,A}(Y(\log(2Y))^{-A})\) as well.
\end{proposition}
\begin{proof}
Theorem~\ref{pairbound} makes the points of bounded \(D\) a finite set. Since \(\log(2D)/L(D)\) is eventually increasing and tends to infinity, the maximum of the left side for \(D\le Y\) is \(o(\log(2Y)/L(Y))\), by first discarding a bounded initial range. In the proof of Proposition~\ref{logwindow10} use the threshold \(K L(Y)\) for the union size. For larger unions use the constant weight \(v_0=2\). The logarithm of the Euler product is at most \(C_j' L(Y)\), whereas the penalty is \(-K(\log 2)L(Y)\). Choose \(K\) after \(A\) so their sum is at most \(-(A+3)L(Y)\). For the smaller unions the logarithm of the direction count per class is
\[
 O_j(1+K L(Y))\left(1+o\left(\frac{\log(2Y)}{L(Y)}\right)\right)
 =o(\log(2Y)).
\]
The cheaper quartic calculation there gives \(Y^{1/2+o(1)}\) tuples. This proves the tuple estimate for every desired logarithmic power. For moments, use the power-saving ideal estimate on unions of norm at most \(\sqrt Y\), absorbing \(R^\eta\) with \(\eta<(1-\theta)/2\) there. On larger unions bound both the true multiplicity and the main density by \(O(Y/R)\), and sum the tuple bound over dyadic ranges with power \(A+3\). This proves the result.
\end{proof}

\subsection{Trading the number of primes against rank}\label{rankcostproof13}
Remove a fixed finite set \(S_0\) containing the dyadic places,
primes of bad reduction for the forms and factors, and all root
collisions. The primitivity argument of Theorem~\ref{orbittest}
shows that the odd supports of the \(k\) quartics are disjoint
subsets of \(U(X)\) outside \(S_0\). Each quartic has even degree.

\begin{lemma}[Two units of rank per prime]\label{tworank13}
In Lemma~\ref{dir7} the packing exponent \(C(1+|T_2(d)|)\)
can be replaced by \(2|T_2(d)|+O_{F,G}(1)\).
\end{lemma}
\begin{proof}
When a direction exists use one \(F\)-point \(P_0\) of the
quartic double cover twisted by \(d\) to map its rational points
into its Jacobian \(J_d(F)\) by subtraction. The involution
induces negation on the Jacobian, so \(J_d\) is the quadratic
twist of the fixed Jacobian and \(M=J_d[2]\) is a fixed
two-dimensional binary Galois module.
Outside a fixed set \(S_1\) containing the places over two,
the infinite places and all places of bad reduction of the fixed
Jacobian, Kummer classes are unramified except possibly at
\(T_2(d)\), as in Lemma~\ref{pairdescent}. Restrict them
to inertia at the additional primes. The kernel is contained
in the fixed finite group \(H^1(G_{F,S_1},M)\). Indeed inertia
acts trivially on \(M\) there, so restriction zero says that a
cocycle vanishes on those groups and on their closed normal
closure. Finiteness follows by restriction to a fixed splitting
field and the square-class count. At each new prime the possible
restrictions have dimension at most two. Wild inertia maps trivially
and tame inertia has a cyclic quotient modulo squares.
In fact the image lies in \(M^{\operatorname{Frob}_v}\) at such
a prime \(v\). The restriction is equivariant for Frobenius, which
acts by the odd power \(Nv\) on the tame quotient, hence trivially
modulo squares.
Kummer injection gives \(\rk J_d(F)\le 2|T_2(d)|+O(1)\).

Choose \(P_0\) among the points in the height range. Over the fixed
splitting field with a branch point as origin, the difference
of two such points has canonical height \(O(\log(2B))\) by
the parallelogram identity. Every nontorsion difference
satisfies the lower bound of Lemma~\ref{dir7}, since its character
on adjoining \(\sqrt d\) is the same. The torsion bound there also
applies. The disjoint-ball argument can therefore be run inside
the span of \(J_d(F)\), giving the asserted exponent.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rankcost13}]
Include all fixed exceptions to the multiplicity condition in
\(S_0\). Count primes outside \(S_0\) throughout the proof.
Reinstating the omitted places in a support gives boundedly many
possibilities and changes its product by a bounded factor.
Write \(L=\log\log Y\) for large \(Y\). A support through product
\(O(Y)\) has \(O(\log Y/L)\) primes, since at most \([F:\Q]\)
places have a given norm and the product of the smallest \(r\)
possible norms is at least \(\exp(r\log r-O_F(r))\).
For \(1\le Z\le 2Y\), the number of supports of exactly \(b'\)
new primes with product at most \(Z\) is bounded by
\[
 Z\frac{(C(1+L))^{b'}}{b'!}\le Z\exp(-b'L+o(\log Y)).
\]
Each such support contributes at least \(b'!/Z\) in the
\(b'\)-th power of the sum of reciprocal prime norms up to
\(2Y\), bounded before exponentiation by the rational Mertens
estimate with the degree factor. In the last
inequality the excess in the logarithm is at most
\(b'\log(C'(1+L)\log Y/b')=o(\log Y)\) uniformly, with zero
for \(b'=0\). Indeed this expression is increasing through the
range \(b'\ll\log Y/L\), where its maximum is
\(O((\log Y)\log(2L)/L)\).

Fix a prefix of the tuple. For the next point let \(Z\) be a dyadic
upper endpoint for the product over new odd primes, using one for
the empty set. Write \(Z_l\) for the analogous new bound for quartic
\(G_l\), \(b_l\) for its new prime count, \(r_l\) for its entire
count and \(D_l\) for its whole odd product outside \(S_0\).
Among the \(b'\) new primes, \(b_0=b'-\sum_l b_l\) are unassigned.

For each \(l\) the support estimate gives at most
\(Z_l\exp(-b_l L+o(\log Y))\) square classes for \(G_l(u)\).
The subset of old primes costs \(Y^{o(1)}\), and the kernel of
valuation parities is fixed finite. By Lemma~\ref{tworank13}
the count per class is at most \(\exp((A-1)r_lL+o(\log Y))\).
Indeed when \(\log(2D_l)\ge\log Y/L^2\) the logarithm of the packing
base is at most \((A-1)L/2+O(\log(2L))\). Otherwise
\(r_l=O(\log Y/L^2)\) and even a logarithm \(O_A(L)\) costs
\(o(\log Y)\). This bound is uniform in \(D_l\). Having fixed
this direction we know the complete odd support from the first
form. We need only consider directions giving support product at
most \(Y\). The other direction and the relative scalars then cost
\(Y^{o(1)}\) by Lemma~\ref{pairdescent}.

The remaining \(b_0\) primes have product at least
\(\exp(b_0 L-o(\log Y))\) by the factorial bound, so
\(\sum_l\log Z_l\le\log Z-b_0L+o(\log Y)\).
Taking the geometric mean of the \(k\) separate counts bounds the
number of choices for this point by
\[
 \exp\left(\frac{\log Z-b'L+(A-1)L\sum_l r_l}{k}
                  +o(\log Y)\right).
\]
The specifications of \(Z,Z_l,b',b_l,r_l\) together cost only
a fixed power of \(\log(2Y)\).
If the cheaper side varies, record it at each step.

Write \(r\) for the final union size off \(S_0\) and
\(x=rL/\log Y\). The new counts sum to \(r\), the logarithms of
their dyadic bounds sum to at most \(\log Y+O_j(1)\), and the
sum of the \(r_l\) across the tuple is at most \(mr\).
Impose these numerical conditions before multiplying. We obtain
the exponent \((1+(m(A-1)-1)x)/k+o(1)\). Independently counting
the whole support and then applying Theorem~\ref{pairbound}
at fixed support gives \(1-x+o(1)\). If \(m(A-1)\le1\) the former
is at most \(1/k+o(1)\). Otherwise maximize the minimum at
\(x=(k-1)/(k-1+m(A-1))\).
The squarefree ideal summation of Theorem~\ref{arbitrary11}
only uses this exponent being strictly below one.
\end{proof}

\begin{corollary}[Many support primes at arbitrary height]\label{free13}
Fix \(0<\delta<1\) and an integer \(j\ge1\).
Under the hypotheses of Theorem~\ref{pairbound} with \(q=2\),
ordered \(j\)-tuples of arbitrary height with union
product \(D\le Y\) and at least \(\delta\log D/\log\log D\)
support primes for \(D\ge e^e\) number
\(O_\epsilon(Y^{1-\delta+\epsilon})\).
The same bound holds imposing the lower count on each member
instead if their supports are disjoint outside a fixed finite set.
\end{corollary}
\begin{proof}
Apply the fixed-support estimate above in dyadic ranges of \(D\)
with the current upper endpoint replacing \(Y\). In the individual
version add the lower counts replacing the denominators by
\(\log\log D\) for the union, losing only a bounded term for small
supports and repeated exceptional primes. Sum the geometric ranges.
\end{proof}

\begin{proposition}[Individual supports with repeated primes]\label{repeated13}
Let \(P,Q\) be separable binary forms of degree \(n\) over \(F\),
let \(q>1\) divide \(n\) and suppose \((q-1)(n-2)\ge4\).
Fix \(0<\delta<1\) and integers \(1\le m\le j\).
Consider ordered \(j\)-tuples of points on the open surface of
Theorem~\ref{pairbound}, with no height restriction.
For each member write \(U_i=T_q(b_i)\), \(D_i=R_q(b_i)\), using
its common value \(b_i\). Require
\[
 |U_i|\ge\delta\frac{\log D_i}{\log\log D_i}
 \qquad\text{whenever }D_i\ge e^e .
\]
Outside a fixed finite set of primes suppose each prime belongs to
at most \(m\) of the \(U_i\). For every \(\epsilon>0\) the number
with union product \(D=\prod_{v\in\cup_i U_i}Nv\le Y\) is
\[
 \ll_{\epsilon,j,\delta} Y^{1-\delta_m+\epsilon},
 \qquad \delta_m=\frac{\delta}{m-(m-1)\delta}.
\]
For \(m=j\) there is no restriction on overlaps, and the moment
formula of Theorem~\ref{arbitrary11} holds on this individual
support family with \(\alpha=1-\delta_j\), including for the
allowed case \(n=4\).
\end{proposition}
\begin{proof}
Write \(r=|\bigcup_i U_i|\), \(s=\sum_i|U_i|\). The finitely
many exceptional primes give \(s\le mr+O(1)\). For large \(D\)
put \(N=\log D\) and \(L=\log N\). As in the proof of
Theorem~\ref{rankcost13}, \(r=O(N/L)\), so also \(s=O_j(N/L)\).
The individual lower bounds and \(\log\log D_i\le L\) for the
indices to which they apply give
\[
 sL\ge\delta\sum_i\log D_i-O_j(1).
\]
Write down the prime occurrences remaining after deleting one
copy of every prime of the union. This list has \(s-r\) entries
with at most \(j[F:\Q]\) entries of each norm. All but
\(O_{F,j}(N/L^2)\) of them have norm at least \(N/L^2\),
hence logarithm at least \(L-2\log L\). The sum of logarithms
over the entire list is the excess over \(\log D\). Thus
\[
 \sum_i\log D_i\ge N+(s-r)L-o(N).
\]
Combining the inequalities yields
\[
 \delta N-o(N)\le ((1-\delta)s+\delta r)L
 \le \big(m-(m-1)\delta\big)rL+O(L).
\]
In particular \(rL\ge\delta_m N-o(N)\).

On \(Y_0/2<D\le Y_0\) this implies
\(r\log\log Y_0\ge\delta_m\log Y_0-o(\log Y_0)\) uniformly.
The factorial estimate in the proof of
Theorem~\ref{rankcost13} gives at most
\(Y_0^{1-\delta_m+o(1)}\) possible unions, including the sum
over \(r\). For a fixed union, Theorem~\ref{pairbound} and its
extension in Corollary~\ref{pairuniform} bound the tuple count
by \(C^{j(1+r)}=Y_0^{o(1)}\). Bounded products contribute only
boundedly many tuples by the same fixed-support estimate.
Sum the dyadic intervals, using \(\delta_m<1\).
When \(m=j\) the set is given by individual conditions alone.
The squarefree ideal summation in Theorem~\ref{arbitrary11}
uses only the tuple bound and applies in the stated degrees.
\end{proof}

We next allow a prime to be counted by several tests on the same
form. The tests with four roots require a height bound, whereas
five or more roots suffice for the fixed-support estimate of
Section~\ref{orbsec}.

\begin{proposition}[Overlapping sets of roots]\label{weighted13}
Let \(P,Q\) be separable binary forms of the same even degree
\(n\ge6\) over \(F\). Use \(q=2\), and define \(\mathcal Y_A\)
as for Theorem~\ref{rankcost13}, with the first direction \(u\)
and without the factorization requirement. Let \(\Omega\) be the
set of Galois orbits of the projective roots of \(P\). For each
subset \(I\subseteq\Omega\) write \(d_I=\sum_{O\in I}|O|\).
Give nonnegative weights \(w_I\) to the subsets with \(d_I\ge4\),
taking the other weights to be zero. Assume
\[
 W=\sum_I w_I>1,\qquad
 \sum_{I\ni O}w_I\le1\quad(O\in\Omega),\qquad
 \rho=\max_{O\in\Omega}\sum_{\substack{I\ni O\\d_I=4}}w_I .
\]
For fixed integers \(1\le m\le j\) and \(\epsilon>0\), the number
of ordered tuples in \(\mathcal Y_A^j\) with odd union product
at most \(Y\) and prime multiplicities at most \(m\) off a fixed
finite set is \(O_\epsilon(Y^{\gamma+\epsilon})\), with
\[
 \gamma=\max\left\{\frac1W,\
        \frac{\rho m(A-1)}{W-1+\rho m(A-1)}\right\}.
\]
The constants may depend on all fixed data. If \(Q\) also admits
weights with this same total \(W\) and quartic weight per orbit
at most \(\rho\), one may take the smaller direction height.
For \(m=j\) the moment formula of Theorem~\ref{arbitrary11}
holds with \(\alpha=\gamma\).
\end{proposition}
\begin{proof}
Enlarge the omitted set \(S_0\) as in Section~\ref{orbsec},
including the exceptions to the multiplicity condition. At an
odd valuation prime \(v\) outside \(S_0\) write \(O_v\) for the
unique orbit detected in primitive coordinates. For a set \(I\)
of positive weight use the support
\[
 U_I(X)=\{v\in U(X)\setminus S_0:O_v\in I\}.
\]
If \(d_I=4\), the union of these orbits defines a binary quartic
factor over \(F\), unique up to scalar. Indeed the product of
its linear factors is Galois invariant up to scalar and can be
normalized by a nonzero coefficient. Fix such a factor for each
of these \(I\). After omitting its finitely many bad primes its
odd support is exactly \(U_I(X)\), by primitivity and the even
degree. If \(d_I\ge5\), the inequality \(d_I/2>2\) makes \(I\)
a test of Theorem~\ref{orbittest}. Its proof bounds the number
of first directions with \(U_I(X)\) contained in a prescribed
support of size \(r_I\) by \(C^{1+r_I}\), irrespective of the
height.

Use \(L=\log\log Y\) and fix a prefix of the tuple. Record the
number \(b'\) and the dyadic product bound \(Z\) for the new
primes of the next point. For \(U_I(X)\) record the new count
\(b_I\), the total count \(r_I\) and the dyadic bound \(Z_I\)
for the new product. All counts are off \(S_0\). Record the
side used if it can vary. For any realizable specification,
the logarithm of the number of choices for this point is at most
\[
 \log Z_I-b_I L+
 \mathbf1_{\{d_I=4\}}(A-1)r_I L+o(\log Y)
\]
for each \(I\) of positive weight. In both cases the new
support count comes from the factorial estimate, and all choices
of an old subset cost \(Y^{o(1)}\). For four roots use the
square-class count and packing estimate in the proof of
Theorem~\ref{rankcost13}. For larger sets the fixed-support
direction estimate just recalled costs \(Y^{o(1)}\) since
\(r_I=O(\log Y/L)\). Each retained direction determines the
common square class and incurs the same \(Y^{o(1)}\) cost for the
second direction and the relative scalar as before.

For each new prime put \(w_v=\sum_{I\ni O_v}w_I\le1\).
Rounding products up dyadically changes the weighted logarithms
by at most \(W\log 2\). Hence
\[
 \sum_I w_I\log Z_I
 \le \log Z-\sum_{v\ {\rm new}}(1-w_v)\log Nv+O(1).
\]
The sum subtracted here is at least
\[
 \left(b'-\sum_I w_I b_I\right)L-o(\log Y).
\]
Indeed at most \(O_F((\log Y)/L^2)\) primes have norm less
than \((\log Y)/L^2\), and all other logarithms are at least
\(L-2\log L\). The total number of new primes is
\(O_F(\log Y/L)\) and \(0\le1-w_v\le1\).
Thus taking the weighted mean with weights \(w_I/W\) of the
upper bounds for the same logarithmic count gives at most
\[
 \frac{\log Z-b'L+(A-1)L\sum_{I:\,d_I=4}w_I r_I}{W}
       +o(\log Y).
\]

Let \(r\) be the final union size off \(S_0\).
Across the tuple the sum of the weighted quartic counts is
at most \(\rho mr\). Each prime occurs in at most \(m\)
members and at each occurrence its total quartic weight is at
most \(\rho\). The new prime counts sum to \(r\), and the
logarithms of the \(Z\) sum to at most \(\log Y+O_j(1)\).
As there are only finitely many tests, recording all counts
and dyadic ranges costs a fixed power of \(\log(2Y)\). For each
admissible list multiply the bounds for successive continuations.
With \(x=rL/\log Y\) the resulting exponent is at most
\[
 \frac{1+(\rho m(A-1)-1)x}{W}+o(1).
\]
At this same \(r\), counting full supports first gives
\(1-x+o(1)\) as in Theorem~\ref{rankcost13}. If
\(\rho m(A-1)\le1\) the first bound suffices. Otherwise the
two affine functions cross at
\(x=(W-1)/(W-1+\rho m(A-1))\), giving the stated maximum
of their minimum. Summing over \(r\) preserves the exponent
up to \(o(1)\). For \(m=j\) apply the same moment summation,
since \(W>1\) gives \(\gamma<1\).
\end{proof}

\begin{corollary}[Split forms in the logarithmic height range]\label{splitweight13}
Suppose \(P\) splits over \(F\) in Proposition~\ref{weighted13}.
Put \(a=m(A-1)\). The exponent in its tuple bound can be taken to be
\[
 \gamma_{\mathrm{split}}=
 \begin{cases}
 4/n,&0\le a\le1,\\[2pt]
 20/\big(n(4+1/a)\big),&a>1 .
 \end{cases}
\]
This is the smallest exponent supplied by the weight formula in
that proposition. If both forms split, the smaller height is
allowed. For \(m=j\) the moment formula holds with this exponent.
\end{corollary}
\begin{proof}
For \(0\le\rho\le1\) give each four-element subset of roots weight
\(\rho/\binom{n-1}{3}\) and each five-element subset weight
\((1-\rho)/\binom{n-1}{4}\). Each root receives weight one,
of which \(\rho\) comes from quartics. The total is
\[
 W=\frac{n\rho}{4}+\frac{n(1-\rho)}5
   =\frac{n(4+\rho)}{20}>1 .
\]
For arbitrary allowed weights with the same maximum quartic
weight \(\rho\), write \(W_4\) for their total on quartics.
Summing the constraints at the roots gives \(4W_4\le n\rho\)
and \(4W_4+5(W-W_4)\le n\). Hence the displayed value of \(W\)
is maximal, and increasing \(W\) cannot increase either term
of the exponent. At this maximal \(W\), \(1/W\) decreases with
\(\rho\) and the other term is
\[
 \frac{a\rho}{n/5-1+(n/20+a)\rho},
\]
which is nondecreasing since \(n\ge6\). The first term dominates
for \(a\rho\le1\), with equality precisely at \(a\rho=1\).
Thus choose \(\rho=1\) for \(a\le1\), and \(\rho=1/a\)
otherwise. Substitution proves all assertions.
\end{proof}

\subsection{Adaptive tests at arbitrary height}\label{adaptproof14}
\begin{proof}[Proof of Theorem~\ref{adapt14}]
Normalize each factor by a fixed nonzero coefficient. Up to
scaling there are only finitely many choices, since the forms
are separable. Outside \(S_0\), if the factor has degree four
then the support of the square class of its value is precisely
\(U_G(X)\) by the proof of Proposition~\ref{weighted13}.
A different representative of the direction gives the same class.

Suppose a prefix of the tuple has been fixed. Write \(W\) for
the union of its known supports. Consider a test whose new prime
product is at most \(Z_1\) and whose coordinate cost is at most
\(Z_2\), with both bounds at least one and at most \(2Y\).
The new subset can be chosen in \(O_F(Z_1)\) ways by counting
squarefree ideals. For each such choice \(T'\), its whole test
support is contained in \(W\cup T'\). For a finite set of primes
of product \(O(Y^2)\), its size is \(O_F(\log Y/\log\log Y)\)
as \(Y\to\infty\). Indeed each integer norm occurs at most
\([F:\Q]\) times and the product of the smallest possible norms
has at least factorial growth with this bounded multiplicity.
We can assume \(Y\) large, absorbing bounded ranges by the
fixed-support count.

For degree at least five the proof of Theorem~\ref{orbittest}
gives \(Y^{o(1)}\) first directions for this choice, by marking
the factors over a splitting field. For degree four, the square
class count for \(W\cup T'\cup S_0\) gives \(Y^{o(1)}\) possible
classes. In each class the rank \(r'\) is
\(O(1+|W|+|T'|)\) by Lemma~\ref{tworank13}. For \(\eta>0\),
the number of integral coordinate lists of length \(r'\)
and cost at most \(Z_2\) is bounded by
\[
 Z_2^{1+\eta}\left(\sum_{b\in\Z}(1+|b|)^{-1-\eta}\right)^{r'}
 \ll_\eta Z_2^{1+\eta}Y^{o(1)}.
\]
Indeed each accepted list contributes at least one after multiplying
the inverse cost to power \(1+\eta\) by \(Z_2^{1+\eta}\).
Each list lifts to boundedly many classes in the Jacobian,
since on a fixed elliptic curve all torsion of degree at most
two over \(F\) is finite by Northcott and comparison with
canonical height, and the twists split over such fields.
For each class there are at most four possible points over
the algebraic closure. With one point as origin on the genus-one
curve, the map \(P'\mapsto[2P'-H_0]\) is multiplication by two
followed by translation. This proves the direction estimate.

The direction fixes the entire odd support of the common value,
since \(n\) is even. Keep only directions with union product at
most \(Y\) after adding this support. The opposite direction
and the relative scalar then cost \(Y^{o(1)}\) by
Lemma~\ref{pairdescent} and the bounded degree of the scalar
equation. Thus the prefix can be extended in at most
\(O_\eta(Z_1 Z_2^{1+\eta}Y^{o(1)})\) ways.
There are boundedly many orderings and test lists. Round the two
costs separately up to powers of two at each step. Their upper
bounds multiply to at most \(4^j Z\), and there are at most
\(O_j((1+\log Y)^{2j})\) lists of bounds. Multiply the extension
estimates, take \(0<\eta<\epsilon/2\), and absorb the remaining
subpower factors. This proves the first assertion.

For the second, put \(X_*\) first with \(D(X_*)=D_*\) maximal.
Individual choices give total cost at most \(B^j D_*^{j\theta}\).
Alternatively use only the individual choice at the first step
and the full form thereafter. Each subsequent prime is then paid
for at most once, giving cost at most \(B Y D_*^{\theta-1}\).
The minimum of the two bounds is at most \(B^j Y^\alpha\) by
splitting at \(D_*=Y^{1/(1+(j-1)\theta)}\).
The full forms also give cost at most \(Y\). Apply the first
assertion and the convergent support summation of
Theorem~\ref{arbitrary11}, with any error exponent strictly between
\(\max(\alpha,1/2,1-1/[F:\Q])\) and one.
\end{proof}

\begin{corollary}[A half exponent from quartic coordinates]\label{basis14}
Suppose one form has \(k\ge2\) disjoint quartic factors. For each
of these factors impose \(C_G(X)\ll_\eta D(X)^\eta\)
for every \(\eta>0\) on an individual family. Then at every fixed
order the union estimate and moment asymptotic of
Theorem~\ref{arbitrary11} hold with exponent \(1/k\).
It suffices that every coordinate in the fixed bases be bounded
by a common constant. In particular \(k=2\) applies to the
quartics \(x^4-z^4,x^4+z^4\).
\end{corollary}
\begin{proof}
At each step the \(k\) test supports are disjoint off \(S_0\).
Choose the one of least new product, at most the \(k\)-th root
of the full new product. Multiplying over the steps gives
\(\mathcal C(\mathbf X)\ll_{\eta,j}Y^{1/k+j\eta}\).
Take \(\eta<\epsilon/(2j)\) in Theorem~\ref{adapt14} with
error \(\epsilon/2\) and apply the same support summation.
Bounded entries suffice because \(r'=O(\log D/\log\log D)\)
for large \(D=D(X)\), and bounded \(D\) costs a constant.
\end{proof}

A second application dispenses with the coordinate test. Under
\(J\le D^\eta\) in Proposition~\ref{concentration8}, the individual
test on at least five roots has exponent \((2+\eta)/3\).
Thus Theorem~\ref{adapt14} improves the union exponent there to
\(j(2+\eta)/(1-\eta+j(2+\eta))\). The improvement is strict
for \(j>1\) and \(0\le\eta<1\) since the saving
\((1-\eta)/(1-\eta+j(2+\eta))\) exceeds \((1-\eta)/(3j)\).
For the one-sided condition the same substitution with
\((1+2\eta)/3\) gives \(j(1+2\eta)/(2-2\eta+j(1+2\eta))\).
These consequences use only the factor supports. No uniform
bound on free coordinates for the unrestricted surface is claimed.

\subsection{Counting translated neighborhoods}\label{geomproof15}
The lattice estimate is a form of the classical relation between
point counts and successive minima \cite{bhw15}. We give an
argument with a constant exponential in the rank.

\begin{lemma}[A ball with an arbitrary center]\label{minima15}
For \(R\ge0\) and any \(\xi\in L\otimes\R\),
\[
 \#\{u\in L:\|u-\xi\|\le R\}\le 4^{r'}V_L(R).
\]
\end{lemma}
\begin{proof}
Separate the points by residues modulo \(2^mL\), starting at
\(m=0\). Within a nonempty class subtract a representative in
the ball and divide by \(2^m\). The resulting lattice vectors
have norm at most \(2R/2^m\), so their real span has dimension
at most \(k_m=\#\{i:\lambda_i\le2R/2^m\}\). The subgroup they
generate is free of rank at most \(k_m\). Its image modulo
\(2L\) thus has size at most \(2^{k_m}\). This bounds the
number of children at the next step. When \(k_m=0\) the class
has only one point. Multiplying the branching bounds charges
index \(i\) a factor one if \(2R<\lambda_i\), and otherwise
at most \(2^{1+\lfloor\log_2(2R/\lambda_i)\rfloor}
\le4R/\lambda_i\). This proves the estimate, including rank zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{geom15}]
Fix the prefix, the factor, the new primes and then the twist
as in Theorem~\ref{adapt14}. Only now evaluate the prescribed
centers. For \(r'>0\) and a cost limit \(Z_2\ge1\), the allowed
radii have a largest member \(R_*\), since \(V_L\) is continuous,
nondecreasing and tends to infinity. Then \(V_L(R_*)=Z_2\).
Apply Lemma~\ref{minima15} to each center and its negative.
This contributes at most \(2M_0 4^{r'}Z_2\) vectors. In rank
zero there is just one. The sign choice accounts for either
lift. Torsion and the fibers of multiplication by two cost
bounded factors by Theorem~\ref{adapt14}. Its rank bound gives
\(4^{r'}=Y^{o(1)}\). Adding the coordinate count when allowed
preserves the bound \(O_\eta(Z_1 Z_2^{1+\eta}Y^{o(1)})\) for
extensions with prime budget \(Z_1\). Dyadic summation as there
gives the tuple assertion. When the prefix retains the original
centers, every individual test is still available at its former
cost or less. The two orderings in the last paragraph of that
proof therefore give the same individual-family implication.

For the weighted assertion use a rule ignoring the prefix in
choosing centers. For a fixed prefix with support union \(W\),
take the weighted geometric mean of the step costs, including
the new prime products. The weight condition bounds it by
\[
 O_\eta\left(D(X)^\eta
  \left(\prod_{v\in U(X)\setminus W}Nv\right)^\rho\right).
\]
Indeed each prime enters with the sum of weights of its tests
and the omitted bad primes have cost zero in the logarithm.
Some test costs at most this mean. Multiply over the tuple.
The new products telescope, giving \(O_{\eta,j}(Y^{\rho+j\eta})\).
The full form always bounds the minimum by \(Y\). Applying
the tuple estimate with \(\eta<\epsilon/(2j)\) and error
exponent \(\epsilon/2\) gives \(O_{\epsilon,j}(Y^{\rho+\epsilon})\).
The squarefree ideal summation of Theorem~\ref{arbitrary11}
applies for every error exponent strictly between
\(\max(\rho,1/2,1-1/[F:\Q])\) and one.
\end{proof}

For example, in a fixed tuple one may use the earlier vectors
on the same twist as additional centers. A displacement of
norm at most \(B\lambda_1\) for fixed \(B\ge1\) costs at most
\(B^{r'}\), hence only a subpower of the support budget.
The first vector must still be paid for. Allowing a center
selected from the next point itself would defeat the count.

\subsection{Counting the large squares}\label{smallproof16}
\begin{lemma}[Simultaneous projective restrictions]\label{cells16}
Prescribe a primitive projective class modulo each prime power exactly dividing an ideal of norm \(M\). At each infinite place \(w\) prescribe a ball of chordal radius \(r_w\le1\) on the projective line, allowing the whole line when \(r_w=1\). Write \(n_w=1,2\) at real and complex places respectively and \(R=\prod_w r_w^{n_w}\). For \(H\ge1\) the number of directions of relative height at most \(H\) meeting the restrictions is
\(O_F(1+H^2R/M)\).
\end{lemma}
\begin{proof}
For distinct directions with coordinates \(x,z\) and \(x',z'\), divide the absolute value of \(xz'-zx'\) locally by both local maximum norms. The product of these ratios with the product-formula weights is the reciprocal of the product of the relative heights. At the finite places the ratios contribute at most \(1/M\), by using locally primitive coordinates. At infinity the ratios are comparable to chordal distance. A ball at \(w\) can be covered by \(O_F(k)\) sets of diameter \(O_F(r_w k^{-1/n_w})\) for any integer \(k\ge1\), by a grid in the two bounded affine charts. Subdivide at one infinite place only. Within a resulting product cell the product of the ratios is at most \(C_F R/(kM)\). Take \(k=\lfloor C_F H^2 R/M\rfloor+1\). Two distinct directions in one cell would contradict the lower bound \(H^{-2}\).
\end{proof}

For the rest of this section choose a fixed integral representative \(\mathfrak c\) in each ideal class. For each direction \(u\) take integral coordinates \(v=(x,z)\) of content \((x,z)=\mathfrak c\) in the appropriate class, unique up to multiplication by a unit. We may balance them so that both coordinates have all archimedean absolute values \(\ll_F H^{1/b}\) for \(H_F(u)\le H\), where \(b=[F:\Q]\). For integral \(P\) and \(P(v)\ne0\) factor
\begin{equation}\label{content17}
 (P(v))=\mathfrak c^n\mathfrak a(u)\mathfrak m(u)^2,
 \qquad \mathfrak a(u)\ \text{squarefree}.
\end{equation}
The last two ideals are integral and intrinsic to the direction. In particular \(N\mathfrak a(u)=R_2(P(v))\). In applications to a nonintegral form we first multiply by a fixed square.

\begin{lemma}[Three prime squares on distinct linear factors]\label{split16}
Suppose \(P\) splits over \(F\). Among directions of relative height at most \(H\ge2\), those with three distinct primes \(\mathfrak p_i\mid\mathfrak m(u)\) of individual norms \(>H^{2/7}\) and product of norms \(>H^{8/7}\) number
\[
                  O_{F,P,\epsilon}(H^{23/21+\epsilon}).
\]
\end{lemma}
\begin{proof}
Write \(P\) as a fixed scalar times a product of integral linear forms. For large \(H\) these primes avoid all contents, denominators, nonunit scalars and pairwise resultants. Each prime square divides a single linear value, whose absolute norm is \(O_P(H)\). No such value can be divisible by the fourth power of one of the primes or by two of their squares, since \(H^{8/7}\) exceeds this bound for large \(H\). Relabel the corresponding three forms \(L_i\), and choose a relation \(\sum c_i L_i=0\) with fixed nonzero integral \(c_i\).

Group the norms in dyadic intervals \([P_i,2P_i)\) with \(P_1\ge P_2\ge P_3\) and put \(Q=P_1P_2P_3\gg H^{8/7}\). Take \(\pi_i\) generating \(\mathfrak p_i\) times a fixed integral ideal in its inverse class, balanced so that \(|\pi_i|_w\asymp_F P_i^{1/b}\) at every embedding, using ordinary absolute values. For a fixed positive integer \(h\) clearing the squares of all the auxiliary ideals, write
\[
 A_i= h c_i L_i(v)/\pi_i^2\in\mathcal O_F\setminus\{0\},
 \qquad \sum_{i=1}^3 A_i\pi_i^2=0 .
\]
We have \(|A_i|_w\ll(H/P_i^2)^{1/b}\), so there are \(O(H^3/Q^2)\) triples by lattice counting. Here \(P_i^2\ll H\). The smallest generator \(\pi_3\) has \(O(P_3)\) choices.

For each surviving choice, there are \(O_\epsilon(H^\epsilon)\) possibilities for \(\pi_1,\pi_2\). In the field \(F(\theta)\), \(\theta^2=-A_1A_2\), use
\[
 (A_1\pi_1+\theta\pi_2)(A_1\pi_1-\theta\pi_2)
                 =-A_1 A_3\pi_3^2 .
\]
Both factors are integral, nonzero and of absolute multiplicative height \(H^{O(1)}\). The right hand side has absolute norm \(H^{O(1)}\) in a field of degree at most \(2b\). Its ideal has \(O_\epsilon(H^\epsilon)\) divisors uniformly, by the integer divisor bound and the bounded number of primes over each rational prime. Among generators of any one divisor within this height bound the logarithms of the ratios belong to a unit lattice in a box of side \(O(\log H)\). The nonzero vectors have a uniform positive minimum by Northcott's theorem in bounded degree, and the torsion is uniformly bounded for the same reason. Packing thus costs only a fixed power of \(\log H\), absorbed by reducing the preliminary loss. Either factor determines the other and together they recover \(\pi_1,\pi_2\), also when \(\theta\in F\). Two independent linear values recover \(v\). Consequently the bound per box is
\[
 \ll_\epsilon H^{3+\epsilon} Q^{-2}P_3
       \le H^{3+\epsilon} Q^{-5/3}
       \ll H^{23/21+\epsilon}.
\]
Absorb the logarithmic number of boxes by reducing the loss once more.
\end{proof}

\begin{lemma}[One large prime square and fixed marks]\label{bigprime17}
Let \(G\) be any fixed separable integral binary form of degree \(j\ge5\) over \(F\). For \(H\ge2\) and \(Z\ge1\), the number of directions of relative height at most \(H\) with \(G(v)\ne0\) and \(\mathfrak p^2\mid(G(v))\) for some \(N\mathfrak p>Z\) is
\[
                \ll_{F,G,\epsilon} H^{j+\epsilon}/Z^2 .
\]
Here \(v\) has one of the fixed contents as in \eqref{content17}. The constant can depend on this finite list.
\end{lemma}
\begin{proof}
The ideal \((G(v))\) is unchanged by unit rescaling even for odd \(j\). Write it as \(\mathfrak b\mathfrak d^2\) with \(\mathfrak b\) integral and squarefree. Balance \(v\) as above. Then
\[
 N\mathfrak b\le |N_{F/\Q}G(v)|/(N\mathfrak p)^2
                         \ll H^j/Z^2 ,
\]
since \(\mathfrak p\mid\mathfrak d\). There are \(O(H^j/Z^2)\) such ideals by the ideal count, with none when the upper bound is less than one.

Over a fixed splitting field \(L/F\) mark all \(j\) projective roots with order two. Outside a fixed finite set of places, the linear factors can be chosen primitive locally with unit total scalar and distinct reductions. Include in the exceptional set all primes dividing the chosen contents. At any remaining place not over \(\mathfrak b\), the valuation of \(G(v)\) is even. At most one factor can have positive valuation, and that valuation is exactly the intersection order with its root. This proves all required divisibilities, including for a root at infinity. Since \(j/2>2\), Lemma~\ref{fixedmarks} bounds the directions for a fixed \(\mathfrak b\) by \(C^{1+[L:F]\omega_F(\mathfrak b)}\), where \(\omega_F\) counts distinct prime ideal divisors. For every \(\eta>0\) this is \(O_\eta((N\mathfrak b)^\eta)\), by absorbing the finitely many small primes into the constant. Choose \(\eta<\epsilon/j\) and sum. No count over the possible large primes is necessary.
\end{proof}

\begin{lemma}[A uniform tail for square divisors]\label{sqtail16}
Assume the factor hypothesis of Theorem~\ref{smallfactor16} with the same \(\sigma\). For \(H\ge2\) take the archimedean restrictions of Lemma~\ref{cells16} with product \(R\). The number of directions of relative height at most \(H\), off the zero divisor, satisfying these restrictions and \(N\mathfrak m(u)\ge L\ge1\) is
\[
      \ll_{F,P,\epsilon} H^\epsilon\big(H^\sigma+H^2 R/L\big).
\]
\end{lemma}
\begin{proof}
For an integral divisor \(\mathfrak e\mid\mathfrak m(u)\), with \(E=N\mathfrak e\), the direction lies in one of \(O_\epsilon(E^\epsilon)\) projective classes modulo \(\mathfrak e^2\). Indeed divide the two coordinates locally by a generator of their content. Good roots lift uniquely. At each of the finitely many other primes use the two primitive charts. On either chart the dehomogenized polynomial and its derivative generate an ideal containing a fixed nonzero constant, by separability and clearing denominators. Thus at sufficiently high polynomial order the derivative order is bounded by a fixed \(a_0\). For polynomial order at least \(k>2a_0\), Hensel lifting puts the argument within order \(k-a_0\) of an actual local root. Restoring the lost digits has bounded cost. Finitely many smaller exponents also cost a fixed factor. The Chinese remainder theorem now gives the assertion.

Put \(L_0=\min(L,H^{2-\sigma})\). If there is a divisor with \(L_0\le E\le H^\sigma\), sum Lemma~\ref{cells16} with modulus of norm \(E^2\) over these ideals. Linear growth of the ideal count and partial summation give
\[
  \ll_\epsilon H^\epsilon(H^\sigma+H^2 R/L_0)
  \ll_\epsilon H^\epsilon(H^\sigma+H^2 R/L).
\]
For \(\sigma\in\{4/3,5/3\}\), in the absence of such a divisor there must be a prime factor of norm \(>H^\sigma\). Indeed a prime of norm in \([L_0,H^\sigma]\) suffices alone, and if all are smaller the first partial product reaching \(L_0\) has norm at most \(L_0^2\le H^\sigma\). At large \(H\) the exceptional prime avoids all contents, resultants and fixed scalars. Its square divides the value of one irreducible factor. For a quintic use Lemma~\ref{bigprime17} with \(Z=H^{5/3}\), giving \(O_\epsilon(H^{5/3+\epsilon})\) directions. For a factor of degree at most four complete it to a fixed separable integral quartic \(G\) by adjoining distinct linear factors, discarding finitely many zero directions. The norm bound \(O(H^4)\) gives \(R_2(G(v))\ll H^{4-2\sigma}\le H^\sigma\). There are \(O_\epsilon(H^{\sigma+\epsilon})\) possible square classes by ideal counting and the fixed unit and class groups. Each costs \(H^{o(1)}\) directions by Lemma~\ref{dir7} and the logarithmic estimate of Proposition~\ref{win7}. Take a smaller initial loss to absorb this factor.

Now take \(\sigma=8/7\) in the split case. Every prime factor has norm \(O(H^{1/2})\) by the bound for a linear value. Call factors of norm \(>H^{2/7}\) large, counting multiplicities. If at most two are large, their product has norm \(O(H)\le H^{8/7}\) for large \(H\). Starting with that product, multiply smaller factors until reaching \(L_0\) if necessary. The last step gives norm at most \(L_0H^{2/7}\le H^{8/7}\). If at least three are large they are distinct by the fourth-power observation in Lemma~\ref{split16}. The product of any three has norm \(>H^{6/7}\ge L_0\). Either it is an admissible divisor or that lemma applies, with \(23/21<8/7\). Bounded \(H\) only changes the constant.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{smallfactor16}]
It suffices first to count directions with \(N\mathfrak a(u)\le Y\), since each costs \(O_\epsilon(Y^\epsilon)\) surface points by the second-direction argument of Theorem~\ref{arbitrary11}. On a shell \(H/2<H_F(u)\le H\), \(H\ll Y^\beta\), set
\[
 R(u)=\prod_{w\mid\infty}\min(1,\operatorname{dist}_w(u,Z(P)))^{n_w}.
\]
Here we use all projective roots in the complex line. At each place at most one root can be close. Factoring into linear forms and using compactness on the remaining part of the projective line gives
\begin{equation}\label{normshell17}
 N\mathfrak a(u)\,(N\mathfrak m(u))^2\asymp H^n R(u).
\end{equation}
The content cancels against the finite part of the height. Shells with \(H^2\ll Y^\tau\) cost \(O(Y^\tau)\) each by Lemma~\ref{cells16}. Otherwise put \(L=H^2/Y^\tau\). Directions with \(R(u)\le L^{-1}\) cost \(O_\epsilon(Y^{\tau+\epsilon})\) by the same lemma. Indeed round each local weighted distance up dyadically, first raising values below \(L^{-1}\) to \(L^{-1}\). The product remains \(O_F(L^{-1})\). This gives logarithmically many choices per place and a bounded choice of roots. At a real place a nonempty intersection of a complex ball with the real locus fits into a real ball of twice the radius.

For the remaining directions,
\[
 N\mathfrak m(u)\gg(H^{n-2}Y^{\tau-1})^{1/2}\gg L,
\]
since \(H^{n-6}Y^{3\tau-1}\gg1\) by \(H\gg Y^{\tau/2}\) and \(n\tau\ge2\). Apply Lemma~\ref{sqtail16} without angular restrictions, at a sufficiently small constant times \(L\). Both \(H^\sigma\) and \(H^2/L\) are \(O(Y^\tau)\). Summing the shells with smaller preliminary losses proves the one-point bound.

For a prefix of a tuple let \(M\) be the product of the old primes used at the next step and \(Z\) a dyadic upper bound on the product of new primes. The one-point estimate and the congruence estimate in Theorem~\ref{arbitrary11} give a joint upper bound
\[
 \ll_\epsilon Y^\epsilon
 \min\{(MZ)^\tau,1+M^{2\beta-1}Z^{2\beta}\}
 \ll_\epsilon Y^\epsilon Z^\rho .
\]
The number of old subsets and local root choices is absorbed as there. To verify the last inequality split at \(M=Z^{(2\beta-\tau)/(1+\tau-2\beta)}\), using the increasing bound below and the decreasing one above.

Order a tuple with its largest individual product first, of dyadic size \(X_*\). One bound is \(Y^\epsilon X_*^{j\tau}\) by counting individually. A second is \(Y^\epsilon X_*^\tau(Y/X_*)^\rho\), by counting the first point singly and the remaining points by new products, whose product is \(O_j(Y/X_*)\). Here and below logarithmic factors are absorbed by first reducing the auxiliary losses. Since \(\rho\ge\tau\), splitting at \(X_*=Y^{\rho/(\rho+(j-1)\tau)}\) proves the result. Finally the height calculation of Theorem~\ref{arbitrary11} under the stated input gives every exponent strictly above \(1/(n-4)\) sufficiently close to it. Continuity in \(\beta\) absorbs this change in the prescribed loss.
\end{proof}
The gain concerns the unweighted tuple count. The squarefree ideal error in the support moment formula still has its own lower threshold.

\section{The natural scale of a quadratic twist}\label{granproof16}
We prove Theorem~\ref{gran16} over the fixed number field \(F\), with the content convention \eqref{content17}. Write \(b=[F:\Q]\), \(T=Y^{1/n}\) and take \(\sigma\) as in Theorem~\ref{smallfactor16}. The ranges in the statement have the common description \(1<a<2/\sigma\).

\subsection{Large abscissae}
\begin{lemma}[A power saving beyond the natural height]\label{tight16}
Fix \(0<\delta<a-1\) and \(C\ge1\). There exists \(\xi>0\) such that
\[
 \#\{u:T^{1+\delta}<H_F(u)\le C T^a,\quad
              P(u)\ne0,\quad N\mathfrak a(u)\le Y\}
          \ll_{F,P,C,a,\delta} T^{2-\xi}.
\]
\end{lemma}
\begin{proof}
On a dyadic height shell as in \eqref{normshell17} put \(U=H/T\ge T^\delta\). The part with \(R(u)\le U^{-3}\) costs
\(O_F((1+T^2/U)(\log T)^{O_F(1)})\) by Lemma~\ref{cells16}, rounding the local weighted distances as in the proof of Theorem~\ref{smallfactor16}. For the rest round those distances up dyadically and denote their product by \(R\asymp_F R(u)\). For each choice there are boundedly many products of local balls to consider. By \eqref{normshell17},
\[
             N\mathfrak m(u)\gg U^{n/2}R^{1/2}.
\]
This tends to infinity uniformly since \(R>U^{-3}\) and \(n\ge6\). Lemma~\ref{sqtail16} bounds the count per choice by
\[
 \ll_\epsilon H^\epsilon
      \left(H^\sigma+ T^2 U^{2-n/2}R^{1/2}\right)
 \ll_\epsilon T^{a\epsilon}\big(T^{a\sigma}+T^{2-\delta}\big).
\]
Since \(a\sigma<2\), a sufficiently small \(\epsilon\) leaves a power saving after all logarithmic summations.
\end{proof}

\subsection{The constant and the action of units}
Write \(F_\infty=F\otimes_\Q\R\) and use Lebesgue measure on \(F_\infty^2\) with ordinary planar measure in each complex coordinate. Put \(D_F=\operatorname{covol}(\mathcal O_F^2)\) for this measure, \(h_{\rm cl}(F)\) for the class number and \(w_\mu(F)\) for the number of roots of unity in \(F\). For a tuple \(v=(v_w)_{w\mid\infty}\) of nonzero local pairs put
\[
 M_w=\|v_w\|_\infty,\qquad
 J(v)=\prod_w M_w^{n_w},\qquad
 \mathcal P(v)=\prod_w |P_w(v_w)|^{n_w},
\]
where \(P_w\) denotes the form at the given embedding. For a global pair of content \(\mathfrak c\), \(H_F([v])=J(v)/N\mathfrak c\).

Fix an order of the infinite places. Take \(\mathcal B\) to be the cone on which
\((\max_w M_w,(M_w)_w)\) is lexicographically minimal among the unit translates. This selects exactly \(w_\mu(F)\) representatives per global direction once the content is fixed. Indeed the unit theorem gives a translate with \(\max_w M_w\le C_F J(v)^{1/b}\). Only finitely many translates have maximum this small, and two tied translates differ by a unit with all absolute values one, hence by a root of unity. On the cone every \(M_w\asymp_F J(v)^{1/b}\) by the product identity. The cone is semialgebraic. Impose first the bound on the maximum. Among pairs obeying it, a competing unit with no larger maximum has all absolute values bounded by a fixed constant, so only finitely many comparisons are needed.

Define \(V_{P,\Sigma}\) to be the volume in \(\mathcal B\) with \(0<\mathcal P(v)\le1\) and the prescribed real signs. At a finite place \(\mathfrak p\), take a Haar random pair in \(\mathcal O_{F_{\mathfrak p}}^2\) of total measure one. For a nonzero integral ideal \(\mathfrak m\), let \(\delta_{P,\Sigma}(\mathfrak m)\) be the product of the probabilities of the following simultaneous local conditions.
\begin{itemize}
\item The pair is primitive and the valuation of its value under \(P\) is \(2v_{\mathfrak p}(\mathfrak m)\) or \(2v_{\mathfrak p}(\mathfrak m)+1\).
\item The value has the prescribed square class if one is specified there.
\end{itemize}
Then the direction constant in Theorem~\ref{gran16} is
\begin{equation}\label{const17}
 c_{P,\Sigma}=
 \frac{h_{\rm cl}(F) V_{P,\Sigma}}{w_\mu(F)D_F}
 \sum_{\mathfrak m\ne0}
       (N\mathfrak m)^{4/n}\delta_{P,\Sigma}(\mathfrak m).
\end{equation}
The sum runs over integral ideals. In particular for \(F=\Q\) the cone imposes no restriction, \(D_F=h_{\rm cl}(F)=1\) and \(w_\mu(F)=2\).

We record two convergence estimates. With \(V_{P,\Sigma}(J>B)\) denoting the part of this volume above \(B\), one has
\begin{equation}\label{conv17}
 V_{P,\Sigma}(J>B)\ll B^{-1/2}\quad(B>0),
 \qquad
 \delta_{P,\Sigma}(\mathfrak m)
       \ll_\epsilon (N\mathfrak m)^{-2+\epsilon}.
\end{equation}
For the first estimate the integral of \(J^{1/2}\) over the region is finite. In real polar coordinates \(v=r\omega\) in dimension \(2b\), the cone bounds all local norms of the unit vector \(\omega\) away from zero. Radial integration up to \(\mathcal P(\omega)^{-1/(bn)}\) costs at most a constant times \(\mathcal P(\omega)^{-5/(2n)}\). At each place the angular singularities are along simple root directions, of real codimension \(n_w\) and order \(5n_w/(2n)<n_w\). To see integrability simultaneously, use local polar coordinates in each block \(F_w^2\) on the sphere. The block radii stay in a compact set away from zero, and the angular integrations are independent after dropping the cone constraint on this compact range. At a complex root the local transverse parameter has two real coordinates. This proves the estimate, and bounded \(J\) gives a bounded region. For the second estimate, primitivity and divisibility by \(\mathfrak m^2\) alone cost \(O_\epsilon((N\mathfrak m)^{-2+\epsilon})\) in measure by the projective class count of Lemma~\ref{sqtail16}. The local factors away from fixed primes and \(\mathfrak m\) differ from one by \(O_P((N\mathfrak p)^{-2})\). Both the product and series therefore converge, even with \(4/n\) in the sum replaced by \(5/n\).

The series in \eqref{const17} also has a local product expression. At each prime of norm \(q\), sum the local probability at square-part exponent \(k\) with weight \(q^{4k/n}\) over all \(k\ge0\), then multiply over the primes. This follows by first summing over ideals supported on a finite set and letting the set grow, since the omitted factors at exponent zero have product tending to one. At a good prime with no prescription and \(s\) projective roots in the residue field the factor is
\[
 1-q^{-2}+s(1-q^{-1})^2(1+q^{-1})
   \left(\frac{q^{-2+4/n}}{1-q^{-2+4/n}}-\frac{q^{-2}}{1-q^{-2}}\right).
\]
Indeed primitivity has probability \(1-q^{-2}\), and primitive pairs of exact value order \(j\ge1\) have measure \(s(1-q^{-1})^2 q^{-j}\) by simple lifting. Group the correction terms of orders \(2k\) and \(2k+1\) for \(k\ge1\).

Each admitted sign pattern gives positive volume. Indeed local nonzero values persist on open sets, and the countably many unit translates of the cone cover the ambient set of nonzero local pairs. Both the real signs and \(\mathcal P\) are invariant under units
since \(n\) is even and the absolute norm of a unit is one.
One may first shrink a product of open local neighborhoods by
a common positive scalar to put it inside \(0<\mathcal P<1\).
If the cone portion had measure zero, all its unit translates
would have measure zero, contradicting the presence of this
open set. By weak approximation choose one global direction realizing the finite local classes and avoiding the roots. Use its \(\mathfrak m(u)\) in the series. At each prime, division by a local generator of the content preserves the square class since \(n\) is even. A neighborhood of this primitive pair passes the tests, so every factor is positive. Summability of the excluded probabilities makes the product positive as well.

\subsection{A quantitative sieve for primitive directions}
\begin{proposition}\label{directions17}
Count directions in Theorem~\ref{gran16} before identifying equal classes. Their number is \(c_{P,\Sigma}T^2+O(T^{2-\kappa})\) for some \(\kappa>0\).
\end{proposition}
\begin{proof}
Fix
\[
 0<\delta<\min\{a-1,1/(100b)\},\qquad
 X=T^{1+\delta},\quad M=T^{3\delta},\quad C=T^{12\delta}.
\]
All power savings below may depend on \(\delta\). Lemma~\ref{tight16} permits the restriction \(H_F(u)\le X\). Discarding \(N\mathfrak m(u)>M\) costs
\(O_\epsilon(X^\epsilon(X^\sigma+X^2/M))\) by Lemma~\ref{sqtail16}, also a power saving for small \(\epsilon\).

Fix \(\mathfrak c\) and write \(c=N\mathfrak c\). In the lattice \(\mathfrak c\times\mathfrak c\) count vectors of content exactly \(\mathfrak c\) in \(\mathcal B\). For a candidate \(\mathfrak m\) of norm \(m\le M\), impose at infinity the signs and
\begin{equation}\label{arch17}
              J(v)\le c X,\qquad
       0<\mathcal P(v)\le c^n m^2 T^n .
\end{equation}
When \(\mathfrak m=\mathfrak m(u)\), these tests impose exactly the desired height and norm restrictions. At finite primes divide coordinates locally by a generator of \(\mathfrak c\), and let \(\mathfrak b(v)=(P(v))\mathfrak c^{-n}\). Impose \(\mathfrak m^2\mid\mathfrak b(v)\) and the exact local tests of \(\delta_{P,\Sigma}(\mathfrak m)\) at the prescribed finite places. To require \(\mathfrak b(v)/\mathfrak m^2\) squarefree, insert
\[
          \sum_{(\mathfrak m\mathfrak k)^2\mid\mathfrak b(v)}
           \mu_F(\mathfrak k),
\]
where \(\mu_F\) is the ideal M\"obius function. Truncate at \(N\mathfrak k\le M\). On primitive vectors any omitted term requires \(N\mathfrak m(u)>M\). Even summed over all candidate \(\mathfrak m\), its total multiplicity per vector is \(O_\epsilon(T^\epsilon)\) by the ideal divisor bound since \(N\mathfrak b(v)\ll X^n\). The previous tail estimate thus absorbs this truncation.

In the remaining finite sums impose exact content by M\"obius inversion over \(\mathfrak l\) with both coordinates in \(\mathfrak c\mathfrak l\). Truncate at \(N\mathfrak l\le C\). In the box of side \(O(X^{1/b})\) given by the cone a nonzero vector requires \(N\mathfrak l\ll X\). Distinct elements of this ideal are separated by \(\gg (N\mathfrak l)^{1/b}\) by the norm bound, so there are \(O(X^2/(N\mathfrak l)^2)\) pairs. Even charging all \(O(M^2)\) choices for \(\mathfrak m,\mathfrak k\), the error is \(O(X^2 M^2/C)\).

For fixed \(\mathfrak m,\mathfrak k,\mathfrak l\) the resulting conditions are residue conditions in \(\mathfrak c\times\mathfrak c\) modulo
\[
   \mathfrak q=\mathfrak q_0 (\mathfrak m\mathfrak k)^2\mathfrak l,
       \qquad N\mathfrak q\ll M^4 C ,
\]
where \(\mathfrak q_0\) is fixed and the coordinate modulus is \(\mathfrak c\mathfrak q\). Indeed at a prescribed prime the value order is fixed up to one after removing \(\mathfrak m^2\), and unit square classes use only finitely many additional digits by Hensel's lemma. Changing a local generator multiplies the value by an \(n\)-th power of a unit. In particular these conditions are constant on a coset even
when the three ideals overlap, since the product modulus is
contained in each of the required local moduli. Each residue class contributes the volume in \eqref{arch17}, including cone and signs, divided by \(D_F c^2(N\mathfrak q)^2\), with error
\(O(X^{2-1/b})\).
For this apply Barroero--Widmer \cite[Theorem~1.3]{bw17} to the translated regions. They form a fixed semialgebraic family with bounded fibers in dimension \(2b\). Every projection of dimension \(j\) has volume \(O(X^{j/b})\) and all lattice minima are bounded below by a fixed positive constant. Summing even over all \((N\mathfrak q)^2\) classes and all three ideals gives error
\[
      \ll M^2 C (M^4 C)^2 X^{2-1/b}
      \le T^{2-1/b+68\delta},
\]
a power saving by the choice of \(\delta\).

The residue fractions equal Haar measures by the Chinese remainder theorem. Restore first the full content inversion on the measure side. The omitted probabilities are bounded in absolute sum by \(\sum_{N\mathfrak l>C}(N\mathfrak l)^{-2}\ll1/C\), hence the cost is again \(O(X^2 M^2/C)\). With primitivity imposed, the measure for \((\mathfrak m\mathfrak k)^2\) divisibility is \(O_\epsilon((m N\mathfrak k)^{-2+\epsilon})\) by the argument of \eqref{conv17}. Restoring the \(\mathfrak k\) sum therefore costs \(O_\epsilon(X^2 M^{-1+\epsilon})\). These absolute bounds justify the inversions and leave exactly \(\delta_{P,\Sigma}(\mathfrak m)\).

Finally scale the archimedean coordinates by \((c T m^{2/n})^{1/b}\). The resulting volume factor is \(c^2T^2m^{4/n}\) and the residual volume is \(V_{P,\Sigma}\) cut at \(J\le T^\delta/m^{2/n}\). Removing the cut costs \(O(T^{2-\delta/2})\) after summation by \eqref{conv17} and convergence with weight \(m^{5/n}\). Extending the \(\mathfrak m\) sum to infinity costs \(O_\epsilon(T^2 M^{-1+4/n+\epsilon})\). The factor \(c^2\) cancels the lattice index. Sum over the ideal classes and divide by \(w_\mu(F)\). This gives \eqref{const17} with the asserted error.
\end{proof}

The cutoff \(s\le5\) reflects the large-prime estimate. For a sextic the two terms from splitting the prime norm at \(H^\sigma\) would have exponents \(\sigma\) and \(6-2\sigma\). Their maximum is at least two, which gives no power saving by this method.

\subsection{Coincidences and discriminants}
\begin{proof}[Proof of Theorem~\ref{gran16}]
The class and its local restrictions are constant on \(A_P\)-orbits. Nonidentity elements have at most two fixed directions each. A fixed matrix changes the height by at most a constant factor, so an orbit meeting the cutoff but not contained in it contributes only directions of height \(\gg_P T^a\). Their count has a power saving by Lemma~\ref{tight16}. It remains to bound the number of classes represented by more than one orbit.

Use \(X,M,\delta\) from Proposition~\ref{directions17}. The number of discarded directions there has a power saving. Each orbit containing such a direction has bounded size. We may therefore first consider collisions among the retained directions. For two representatives \(v,v'\) in the cone with the same twist we have
\[
  P(v)=\lambda P(v'),\qquad \lambda\in F^{\times2},\qquad
  (\lambda)=(\mathfrak c/\mathfrak c')^n
                     (\mathfrak m/\mathfrak m')^2.
\]
Indeed the two squarefree ideals in \eqref{content17} agree. There are \(O_F(M^2)\) possible fractional ideals on the right. All absolute values of \(P(v),P(v')\) at embeddings are \(O(X^{n/b})\) and each is bounded below by a fixed negative power of \(X\) by integrality and the norm. Thus each ideal costs at most \((\log T)^{O_F(1)}\) values of \(\lambda\) by the unit lattice. More precisely, fix one occurring scalar for each fractional ideal.
Every other scalar for that ideal is its product with a unit whose
logarithmic coordinates are \(O_{F,P}(\log X)\). The unit lattice
and its finite kernel give the stated bound, without requiring
comparable sizes of the two values at individual embeddings.

The surface \(P(v)=\lambda P(v')\) is smooth by the binary gradient criterion in the proof of Lemma~\ref{offlines7}. The projective height of a quadruple is \(O(X)\) in relative normalization by the balanced box. Uniformly in the indicated scalars, the off-line count in that lemma is \(O_\epsilon(X^{7/4+\epsilon})\). For clarity about uniformity, the defining polynomial can be made integral with affine coefficient height \(X^{O(1)}\), by clearing the denominator ideal of \(\lambda\) with its absolute norm. In \cite[Theorem~5.2 and Lemma~3.23]{ps7} the bad-prime factor is then \(O_{F,n}(1+\log X)\) and the projective coefficient height in the denominator is at least one. The auxiliary degree is \(O_{F,n}(X^{3/(2\sqrt n)}\log(2X))\). The remaining B\'ezout and curve estimates in Lemma~\ref{offlines7} are uniform and all logarithms are absorbed by \(X^\epsilon\).

Each geometric line on this surface has two binary linear projections. If one has rank two, so does the other, since a separable form cannot equal a power of one linear form up to scalar. If both have rank at most one, both values vanish identically. Otherwise the projections would depend on proportional linear functionals, contradicting injectivity of the combined parametrization. The lines with nonzero values are therefore graphs. Those defined over \(F\) give elements of \(A_P\) because \(\lambda\) is a square. The others have at most one \(F\)-point each by intersection with a distinct conjugate. Their number is bounded in terms of \(n\), since a graph permutes the roots and each projective transformation has at most \(n\) allowed matrix scalings.

Each projective quadruple determines its two directions. Thus pairs in distinct orbits among the retained directions cost
\[
          \ll_\epsilon M^2 X^{7/4+\epsilon}(\log T)^{O_F(1)},
\]
with a power saving by the choice of \(\delta\). In any class with several retained orbits, their number is at most twice the number of unordered pairs of such orbits. If a class has just one retained orbit but another was discarded, charge it to the discarded orbit. Together with the bounds on incomplete orbits and stabilizers, this shows that the exceptional classes and all their counted directions have a power saving. Dividing the direction count in Proposition~\ref{directions17} by \(|A_P|\) proves the formula and the assertion about multiplicities.

We verify the claimed choice of \(\kappa\). Use the value of \(\delta\) in the statement. In Lemma~\ref{tight16} the margins in the exponent of \(T\) before logarithms and arbitrary losses are \(\delta\) and \(2-a\sigma\). In the sieve, cutting the square part gives margins \(2-(1+\delta)\sigma>2-a\sigma\) and \(\delta\). The content cutoff saves \(4\delta\), and the lattice estimate saves at least \(1/b-68\delta\). Restoring the measures and the volume and extending the series save respectively \(\delta\) up to arbitrary losses, \(\delta/2\), and \(3\delta(1-4/n)\ge\delta\) up to arbitrary losses. The collision estimate saves \(1/4-31\delta/4\) before losses. All margins exceed \(\kappa\), so the finitely many losses and logarithms can be absorbed.

Finally Lemma~\ref{belyi11} with \(q=2\) gives
\[
             H_F(u)\ll_{F,P,\epsilon}Y^{1/(n-4)+\epsilon}
\]
under the stated radical input. Choose \(n/(n-4)<a<2/\sigma\) and then a sufficiently small \(\epsilon\). For \(s=5\), \(2\le s\le4\), and \(s=1\) respectively take \(a=119/100\), \(29/20\), and \(17/10\). At the stated degree thresholds these choices satisfy both strict inequalities and give \(\kappa=1/(800b)\). Thus every direction is included for large \(Y\), proving the assertion for the odd-support ordering.
\end{proof}

\begin{corollary}[Quadratic extensions ordered by discriminant]\label{disctwist17}
Count the nontrivial classes of Theorem~\ref{gran16} by \(N\mathfrak d_{F(\sqrt d)/F}\le Y\), retaining the same height cutoff when applicable. Extend \(\Sigma\) in all locally attainable ways to prescriptions \(\Sigma'\) at every dyadic place. Write
\[
   L(\Sigma')=\prod_{v\mid2}(Nv)^{f_v-e_v},
\]
where \(f_v\) is the local discriminant exponent of the quadratic algebra and \(e_v\in\{0,1\}\) is the parity of the local valuation of a representative. The leading coefficient of \(Y^{2/n}\) becomes
\[
    \frac{1}{|A_P|}\sum_{\Sigma'} L(\Sigma')^{-2/n}c_{P,\Sigma'} .
\]
The power saving and the assertion about exceptional classes persist. In the unrestricted cases the count includes every quadratic extension with the stated local data for which the twist has a nonbranch point.
\end{corollary}
\begin{proof}
Away from two the discriminant exponent is the valuation parity. Within a fixed refinement, the discriminant norm therefore equals \(L(\Sigma')R_2(d)\). Replace \(Y\) by \(Y/L(\Sigma')\) and omit the trivial class. The resulting constant multiple in the height cutoff has no effect on the main term or on the power saving by Lemma~\ref{tight16}. There are only finitely many refinements. The same argument works for absolute field discriminants upon including \(|\operatorname{disc}F|^2\) in \(L(\Sigma')\).
\end{proof}

\begin{corollary}[Congruences on the squarefree integer]\label{progression17}
In the rational formula following Theorem~\ref{gran16} one may require \(d\bmod q\in B\) for any \(B\subseteq\Z/q\Z\). Replace \(\delta_P(m)\) by the joint probability of its local conditions and \(P(v)/m^2\bmod q\in B\) in the product of the local spaces. There is a power saving in absolute error uniform for \(q\le T^{1/100}\) and all \(B\). The coefficient can vanish.
\end{corollary}
\begin{proof}
On primitive pairs with square part \(m\), the indicated quotient is the signed squarefree integer. In the sieve the congruence uses the modulus \(qm^2\), since the numerator is already divisible by \(m^2\). Including \(q\) in the residue modulus thus multiplies the lattice error by at most \(q^2\), acceptable since \(b=1\) and \(68\delta+2/100<1\). The other errors all use absolute bounds without this test. The condition is invariant on symmetry orbits because it depends only on the class. This proves the result, including the unrestricted implication in its stated range.
\end{proof}

\subsection{A mean bound for the minima of projective lattices}\label{heightproof18}
We will use the following estimate to keep the error independent
of the chosen subset of a large finite space. Let \(b=[F:\Q]\).
The ambient lattice is
\(\mathfrak c\times\mathfrak c\), with
\(\mathfrak c\) one of the fixed contents. Use the Euclidean norm
on its real vector space.

\begin{lemma}[Projective residues with an auxiliary modulus]\label{proj18}
Let \(\mathfrak a,\mathfrak r\) be nonzero integral ideals of
norms \(Q_0,R_0\). Impose primitivity at the primes of \(\mathfrak a\)
after removing the content locally. Partition the vectors by their
projective line modulo \(\mathfrak a\) and by their ordinary residue
pair modulo \(\mathfrak c\mathfrak r\). In each part count in any
one member of a fixed semialgebraic family of sets contained in a
box of side \(O(X^{1/b})\), with \(X\ge2\). Empty sets are allowed.
The sum of the absolute errors from volume times residue density
divided by \(\operatorname{covol}(\mathfrak c\times\mathfrak c)\)
is
\[
 \ll_\epsilon R_0^2 Q_0^\epsilon
       \sum_{j=0}^{2b-1} X^{j/b} Q_0^{1-j/(2b)} .
\]
Over \(\Q\) one can keep the projective condition and partition
also by an ordinary residue pair modulo \(r\ge1\). For
\(\Delta_*=Q_0r^2/\gcd(Q_0,r)\), the bound becomes
\[
        \ll_\epsilon R_0^2 Q_0^\epsilon (\Delta_*+X\sqrt{\Delta_*}).
\]
No coprimality of the moduli is needed.
\end{lemma}
\begin{proof}
For each projective line \(\ell\), let \(\Lambda_\ell\) be
the lattice imposing membership in that line, with no primitivity
condition. Locally this means membership in the rank-one direct
summand generated by a primitive representative. Write
\(\lambda_\ell\) for its first minimum. For \(L\ge1\) we have
\[
 \#\{\ell:\lambda_\ell\le L\}
       \ll_\epsilon Q_0^\epsilon\min(Q_0,L^{2b}).
\]
The total number of lines is
\(Q_0\prod_{\mathfrak p\mid\mathfrak a}(1+(N\mathfrak p)^{-1})\)
by counting primitive pairs and dividing by the number of units.
For the other bound consider a nonzero vector of length at most
\(L\). Let \(\mathfrak d\) be the greatest common divisor of
\(\mathfrak a\) and its coordinate ideal divided by \(\mathfrak c\).
It belongs to \(O_\epsilon(Q_0^\epsilon N\mathfrak d)\) lines.
Indeed at \(\mathfrak p^k\Vert\mathfrak a\), if the common order
is \(h<k\), division by the common power determines a line
modulo \(\mathfrak p^{k-h}\), with \((N\mathfrak p)^h\) lifts by
a primitive chart. If \(h\ge k\), use the total line count there.
For fixed \(\mathfrak d\) there are
\(O(L^{2b}/(N\mathfrak d)^2)\) possible nonzero vectors by
norm separation in \(\mathfrak c\mathfrak d\). Indeed the
minimum spacing is \(\gg_F(N\mathfrak d)^{1/b}\), and if a
nonzero vector occurs the radius is at least this spacing.
Sum over the divisors of \(\mathfrak a\), using the divisor
bound with a smaller preliminary exponent. This proves the claim.

For \(0\le j<2b\) it follows that
\[
       \sum_\ell\lambda_\ell^{-j}
             \ll_\epsilon Q_0^{1-j/(2b)+\epsilon}.
\]
Use the total line count for \(j=0\). For positive \(j\) sum
dyadically below \(Q_0^{1/(2b)}\), using the fixed positive lower
bound on all minima. Above that threshold use the total count.
By inclusion and exclusion over the distinct primes of
\(\mathfrak a\), impose primitivity at a cost
\(O_\epsilon(Q_0^\epsilon)\) per line. Each resulting intersection
with one ordinary residue pair is empty or a translate of a
sublattice of \(\Lambda_\ell\). Its first minimum is at least
\(\lambda_\ell\). The formula of Barroero and Widmer
\cite[Theorem~1.3]{bw17} gives an error bounded by a constant
times \(\sum_{j=0}^{2b-1}X^{j/b}\lambda_\ell^{-j}\). Translations
are included as parameters of the family. All projections have
the indicated size bound. The main terms combine to give precisely
the residue density by finite additivity, including when the
moduli overlap. Summing and charging all \(R_0^2\) possible
ordinary pairs proves the claim.

For the rational variant we use the unit ideal as content.
Write \(d=\gcd(Q_0,r)\), \(Q_1=Q_0/d\). Modulo \(r\), the
condition that a vector lies in a particular line modulo \(d\)
leaves at most \(r^2/d\) ordinary residue pairs. For any such
pair the differences in the same part lie in
\(r\Lambda_{\ell'}\), with \(\ell'\) the reduction of the given line
\(\ell\) modulo \(Q_1\). Indeed the determinant of the difference
with a primitive generator of the line is divisible by \(Q_0\),
and after dividing by \(r\) it is divisible by \(Q_1\).
The minima are thus at least \(r\lambda_{\ell'}\).
The fibers of the projection from lines modulo \(Q_0\) to lines
modulo \(Q_1\) have size \(O_\epsilon(d Q_0^\epsilon)\), by the
same local chart count as above, including primes absent from
\(Q_1\). After charging \(R_0^2\) auxiliary residues and using the
preceding sum over minima at \(Q_1\), the two errors, apart from
\(O_\epsilon(R_0^2 Q_0^\epsilon)\) factors, are
\[
        (r^2/d)Q_0=\Delta_*,\qquad
        (r^2/d)d(X/r)\sqrt{Q_1}=X\sqrt{\Delta_*} .
\]
This proves the variant, including \(Q_1=1\).
\end{proof}

\subsection{The height coefficient}
Write \(A\) for the fixed integral representative of an element
of \(A_P\). Let \(z=(z_{\mathfrak p})\) be a family of local
integral pairs with product Haar probability \(d\mu(z)\).
Use \(v\) for the archimedean pair in the cone \(\mathcal B\).
For an ideal \(\mathfrak m\) put \(m=N\mathfrak m\) and let
\(\mathcal E_{\mathfrak m}\) specify the finite tests in the
definition of \(\delta_{P,\Sigma}(\mathfrak m)\), including
primitivity. For such \(z\) put
\[
 e_A(z)=\prod_{\mathfrak p}(N\mathfrak p)^{
   \min_i v_{\mathfrak p}((A z_{\mathfrak p})_i)} .
\]
This divides \(|N_{F/\Q}\det A|\) by applying the adjugate, so
it depends only on a fixed finite modulus. A matrix is allowed
if the following data belong jointly to \(\Omega\),
\[
 \left([Az]\bmod\mathfrak q,\,
        ([P(z_{\mathfrak p})])_{\mathfrak p\mid\mathfrak q},\,
        P(z)/m^2\bmod q_*\right).
\]
The last coordinate is included only in the rational signed
test. There we choose the unit ideal as fixed content and compute
the quotient by its local components at \(p\mid q_*\), using
the Chinese remainder theorem. This coordinate is common to
all matrices, since the signed squarefree representative
is intrinsic to the twist class.

Let \(V(Z,m,z;\Omega)\) be the volume in \(\mathcal B\) with
the required real signs, \(0<\mathcal P(v)\le1\), and
\[
             J(Av)\le e_A(z)\, Z m^{-2/n}
              \quad\text{for at least one allowed } A .
\]
Use zero for the empty union and drop the inequality at infinity
while retaining the requirement of an allowed matrix. Define
\begin{equation}\label{heightconstant18}
 c(Z;\Omega)=\frac{h_{\rm cl}(F)}{w_\mu(F)D_F}
 \sum_{\mathfrak m\ne0}m^{4/n}
     \int_{\mathcal E_{\mathfrak m}} V(Z,m,z;\Omega)\,d\mu(z).
\end{equation}
This converges absolutely by \eqref{conv17}. The difference
\(c(\infty;\Omega)-c(Z;\Omega)\) is \(O(Z^{-1/2})\) uniformly.
Indeed \(J(Av)\ll_P J(v)\) for all these matrices and
\(e_A(z)\ge1\). The discarded volume therefore satisfies the
bound in \eqref{conv17} with \(B\) a fixed multiple of
\(Zm^{-2/n}\). The resulting weight \(m^{5/n}\) is summable.
Without extra tests \(c(\infty;\Omega)=c_{P,\Sigma}\).

For a global direction of content \(\mathfrak c\), use the
locally normalized pairs for \(z\). Changing the generators
of the content does not affect the projective test or any
of the \(e_A(z)\). For the rational signed test always use
the actual integral pair. Before archimedean rescaling the height
of the transformed direction is exactly \(J(Av)/(c e_A(z))\)
with \(c=N\mathfrak c\). Rescaling as in
Proposition~\ref{directions17} gives the displayed minimum test.
Thus we count the union of all translates of the qualifying
directions under \(A_P\). This union is a disjoint union of
complete orbits. The volume of an intersection of the tests is
never counted twice. Every direction in the union has height
\(\ll_P ZT\).

\subsection{Proof of the uniform estimates}
We first give the details of the moving finite tests.
When using a projective modulus, let \(\mathfrak t\) be the
squarefree product of its primes at which the form has odd order
on the locally primitive pair. With a height bound \(X\) and
\(D\ge1\) we can omit \(N\mathfrak t>D\) at a cost
\[
          \ll_\epsilon T^\epsilon(1+X^2/D)
\]
in directions. Indeed each divisor \(\mathfrak t\) of the
radical of \(\mathfrak q\) specifies at most
\(O_\epsilon(T^\epsilon)\) projective root classes modulo
\(\mathfrak t\) by good reduction. Apply Lemma~\ref{cells16}
and the ideal divisor bound, reducing the preliminary losses.
In the coefficient \eqref{heightconstant18} the omitted cost is
\(O_\epsilon(T^\epsilon/D)\). At an odd-order prime the required
divisibility increases from \(2v_{\mathfrak p}(\mathfrak m)\)
to \(2v_{\mathfrak p}(\mathfrak m)+1\). Thus the measure for
fixed \(\mathfrak m,\mathfrak t\) is
\[
 \ll_\epsilon (mN\mathfrak t)^\epsilon/(m^2 N\mathfrak t)
\]
by the local root count in Lemma~\ref{sqtail16}, and summation
with the volume weight proves the assertion.

For fixed \(\mathfrak m,\mathfrak t\), let \(\mathfrak m_0\)
be the part of \(\mathfrak m\) supported on primes of
\(\mathfrak q\). A sufficient projective modulus for the
moving tests is
\[
                 \mathfrak a=\mathfrak q\mathfrak t\mathfrak m_0^2.
\]
Impose the exact order \(2v_{\mathfrak p}(\mathfrak m)+
\mathbf1_{\mathfrak p\mid\mathfrak t}\) at each prime of
\(\mathfrak q\) before any inversion. One extra digit gives the
leading unit modulo the prime and hence the unit square class
at these odd primes. A unit change of coordinates by a common
scalar changes the value by a square. The reduction of every
\(A\) is invertible there. The residue data thus decide the
whole set of allowed matrices. For the signed integer test,
after imposing \(m^2\mid P\), the ordinary residue pair modulo
\(q_* m^2\) suffices, also in combination with the projective data.

\begin{proof}[Proof of Theorem~\ref{height18}, factors of degree at most five]
Use the full orbits just described and the choices
\(\delta=\delta'\), \(X,M,C\) of Proposition~\ref{directions17}.
By Lemma~\ref{tight16} the upper height bound can be replaced
by \(X\) in counting these directions, with the error given there
since \(ZT\le T^a\). Keep the minimum test itself. Use
\(D=T^{4\delta}\) for the preceding restriction on
\(\mathfrak t\), at a cost \(O_\epsilon(T^{2-2\delta+\epsilon})\).
There are \(O_\epsilon(T^\epsilon)\) remaining choices for
\(\mathfrak t\). The discarded square parts, both inversions
and the restoration of the measures in
Proposition~\ref{directions17} have the same absolute bounds.
To see this, impose the extra tests for each candidate
\(\mathfrak m\) before either inversion. They are exact for the
true square part and all terms with a different square part
cancel before truncation. At the fixed primes of the determinants
impose local primitivity and the tests for \(e_A\) immediately,
using a larger fixed modulus. For the signed test, the required
residue is computed using the candidate \(m\) at this step.

In the lattice estimate take the auxiliary modulus
\(\mathfrak r=\mathfrak q_0(\mathfrak m\mathfrak k)^2\mathfrak l\)
as in that proposition. In the projective case
\[
 Q_0=N\mathfrak a\le T^{2-\eta+10\delta},\qquad
 R_0=N\mathfrak r\ll T^{24\delta}.
\]
In each part of the partition in Lemma~\ref{proj18}, the extra
archimedean condition is a union of a bounded number of
semialgebraic tests. The family is fixed as \(Z\) varies, because
all matrices come from a fixed finite set. Since \(Q_0\le X^2\),
the last summand in that lemma dominates the others and equals
\(X^2(Q_0/X^2)^{1/(2b)}\). Summing over the \(O(M^2 C)\)
auxiliary ideals and over \(\mathfrak t\), the error is
\[
 \ll_\epsilon T^{2+68\delta+\epsilon-(\eta-8\delta)/(2b)} .
\]
For the joint rational test apply the last part of
Lemma~\ref{proj18} with \(r=q_*m^2\). Since \(Q\mid Q_0\)
and \(q_*\mid r\), the quantity \(\Delta_*\) in that lemma is at most
\[
        (Qq_*^2/\gcd(Q,q_*))\,T^{10\delta}M^4
                    \le T^{2-\eta+22\delta}.
\]
This is at most \(X^2\). The error after summation is
\(O_\epsilon(T^{2+68\delta+\epsilon-(\eta-20\delta)/2})\).
In both cases the saving exceeds \(\kappa'\) for sufficiently
small auxiliary losses.

The finite densities combine with the scaled archimedean
volumes exactly as in \eqref{heightconstant18}. In restoring
the volume and extending the series use the absolute estimates
of Proposition~\ref{directions17}, since the extra conditions
only decrease each discarded measure. Finally the unconditional
collision estimate in the proof of Theorem~\ref{gran16} bounds
all directions in classes with multiple orbits within a fixed
multiple of \(T^a\), independently of the tests. More explicitly,
the estimate on retained pairs there is unchanged, and any
class with just one retained orbit and at least one further
discarded orbit is charged to the latter. The finitely many
directions fixed by a nonidentity element contribute only
boundedly many exceptional classes. The other orbits in our
union have size \(|A_P|\), so division by this order gives
the formula. This also proves the asserted exception bound.
\end{proof}

\begin{lemma}[A rational large-square estimate]\label{sextictail18}
Suppose \(F=\Q\) and the largest factor degree is six.
For \(X\) sufficiently large and
\(2\le L\le(\log X)^3\), the number of primitive integral
pairs in the box of radius \(X\) with \(P(v)\ne0\) and some
prime \(p>L\) satisfying \(p^2\mid P(v)\) is
\[
                 \ll_P X^2\big(L^{-1}+(\log X)^{-0.7043}\big).
\]
\end{lemma}
\begin{proof}
For \(p>X^2/(\log X)^{12}\) this is the estimate of Helfgott
\cite[proof of Theorem~5.2]{helf18} in the form recorded by Stewart and Xiao
\cite[Section~6, definition of \(B^*_{F,k}\) and (6.5)]{sx7},
where their \(F\) is our binary form and \(k=2\).
For a later Galois-group-dependent estimate for squarefree
sextic values see also \cite[Proposition~7.7]{helfpower18}.
We use the stated large-prime estimate directly, since the
count of squarefree values alone is a different sieve statistic. One may
also apply it separately to each irreducible sextic, using
(6.4) there for the smaller factors of degree at least three.
Indeed outside fixed primes at most one factor vanishes on a
primitive pair modulo \(p\), and linear and quadratic values
cannot have such a large square divisor for large \(X\).
For the remaining primes the bound per prime is
\(O_P(1+X^2/p^2)\) by simple lifting and
Lemma~\ref{cells16}, with at most two primitive representatives
per direction. Fixed bad primes are absorbed by enlarging the
constant for bounded \(L\). Sum over this interval to finish.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{height18}, rational sextic factors]
Put \(U=\log T\), \(L=U^{3/4}\), \(M=U^2\) and
\(X=C_P T U^\rho\), where the constant is large enough to
contain every orbit under consideration. Take \(T\) sufficiently
large. In the primitive pairs remove the exceptional set of
Lemma~\ref{sextictail18} and keep only square parts \(m\le M\).
If all prime factors of \(m\) are at most \(L\) and \(m>M\),
there is an \(e\mid m\) in \((M,ML]\), by multiplying one
prime at a time. By the projective root count and
Lemma~\ref{cells16}, the latter exception costs
\[
 \ll_{P,\epsilon}
   \sum_{M<e\le ML}e^\epsilon(1+X^2/e^2)
 \ll_{P,\epsilon}(ML)^{1+\epsilon}+X^2M^{-1+\epsilon}.
\]
Together the two costs are \(O_P(T^2 U^{2\rho-0.7043})\).
For the projective test also restrict the squarefree product
\(t\) at the moving primes to \(t\le T^{\eta/4}\), as above.
This costs a power saving in \(T\).

Here use a finite sieve instead of the two truncated inversions.
For each \(m\le M\) supported on primes at most \(L\), impose
primitivity and the exact two possible orders at every \(p\le L\).
At projective test primes also impose primitivity and the
specified order for \(t\), even for \(p>L\). Outside these
places temporarily ignore primitivity and square divisibility.
Impose the archimedean tests and the allowed-matrix rule as
before. Since \(m\) is determined by the orders at \(p\le L\),
and \(t\) by those at the projective test primes, a pair cannot
be counted twice in the finite sieve. In the signed variant
this uniqueness holds even if the computed residue is wrong
because of an omitted square. A nonprimitive pair counted by
mistake has a common prime divisor exceeding \(L\). Both coordinates
have absolute value \(O(X)\), and at least one is nonzero. Summing
\(O(X^2/p^2)\) over such primes costs \(O(X^2/L)\). The remaining
spurious primitive pairs cost at most the bound of
Lemma~\ref{sextictail18}. These bounds also account for pairs
removed from the true count. We do not multiply this error by
the number of candidate square parts.

An ordinary auxiliary modulus dividing a fixed multiple of
\[
                    m^2\prod_{p\le L}p^2
\]
suffices for the small-prime sieve, including all fixed tests.
This is \(T^{o(1)}\) since \(L\log L=o(\log T)\). The moving
projective modulus has size at most \(T^{2-3\eta/4} M^2\).
For the joint test with \(r=q_*m^2\), the combined quantity
\(\Delta_*\) of Lemma~\ref{proj18} is at most
\(T^{2-3\eta/4}M^6\) by \eqref{joint19}.
There are \(T^{o(1)}\) choices of \(m\) and \(t\). Thus
Lemma~\ref{proj18} gives a power saving in \(T\) after summation. The box cutoff at \(X\) is redundant
by the minimum test and our choice of \(C_P\).

On the measure side, the conditions omitted at \(p>L\)
exclude measure \(O_P(1/L)\) in total by simple lifting and
the estimate for nonprimitive pairs. This bound can be used
before summing the different \(m\), since their events at
the small primes are disjoint and their unscaled archimedean
areas are \(O(X^2)\). To restore the sum over all true \(m\),
the cases with a prime divisor exceeding \(L\) cost the same
by this argument. For \(m>M\) supported on small primes use
the divisor \(e\in(M,ML]\) again, now with measure
\(O_\epsilon(e^{-2+\epsilon})\) among primitive pairs.
Restoring larger \(t\) costs a power saving by the measure
estimate above. Division by two for the two signs of the
primitive pair yields the direction main term with the
stated error.

Finally among the retained pairs the same-twist scalar has
the form \((m/m')^2\) with \(m,m'\le M\). The off-line
and nonrational-line estimates in the proof of
Theorem~\ref{gran16} cost \(O_\epsilon(M^2 X^{7/4+\epsilon})\)
for distinct orbits, a power saving in \(T\). Charge an orbit
containing a discarded direction to that direction at bounded
cost and apply the same multiple-orbit argument as before.
This proves the result.
\end{proof}

For fixed extra tests, \(c(Z;\Omega)\) is continuous for \(Z>0\).
In each volume the equality for a single height test has measure
zero by homogeneity along rays, and there are only finitely many
matrices. Apply dominated convergence using \eqref{conv17}, also
to see that the coefficient tends to zero as \(Z\) decreases to
zero. Consequently, if \(c(\infty;\Omega)>0\), division by
this coefficient gives the limiting distribution function of
the least admissible height divided by \(T\), among classes
represented within the respective growing cutoffs. A single
direction count with a height test in place of the orbit union
would in general give a different function.

\subsection{The exact tail of the least height}
We now make the dependence on factorization explicit. The calculation
is for the coefficient \eqref{heightconstant18} itself. In particular,
it does not use the large-square estimate.

\begin{proposition}[Factor count and the moment threshold]\label{tail18}
Fix the tests of Theorem~\ref{height18}, possibly trivial,
including their moduli, and suppose \(c(\infty;\Omega)>0\).
Here we allow the joint test over \(\Q\).
Let \(\ell\) be the number of irreducible factors of \(P\)
over \(F\), counting a root at infinity, if present, as one
linear factor. Put \(\lambda=g-1=n/2-2\).
For some \(\xi>0\) and a polynomial \(\mathcal L_\Omega\) of
degree \(\ell-1\) with positive leading coefficient \(K_\Omega\),
\[
 c(\infty;\Omega)-c(Z;\Omega)
   =Z^{-\lambda}\mathcal L_\Omega(\log Z)
        +O_\Omega(Z^{-\lambda-\xi})\qquad(Z\ge2).
\]
The probability law with distribution function
\(c(Z;\Omega)/c(\infty;\Omega)\) has a finite moment of
positive order \(h\) exactly when \(h<\lambda\).
The upper bound \(O_{F,P,\Sigma}(Z^{-\lambda}(1+\log Z)^{\ell-1})\)
for the unnormalized tail at \(Z\ge2\) holds even when the moduli and tests vary,
with fixed matrix representatives.
These claims about the coefficient hold for every separable
\(P\) of even degree \(n\ge6\). The interpretation as a limit of
twist counts uses the hypotheses of Theorem~\ref{height18}.
\end{proposition}
\begin{proof}
Let \(q_*\) be the signed modulus in the rational case and
put \(q_*=1\) when that test is absent. Choose a finite set
\(S_0\) of finite primes of \(F\) containing the finite
prescriptions, all dyadic primes, the primes of the moduli, the primes dividing the
determinants of the matrices and all bad primes of the branch divisor.
For each irreducible factor, let \(K_i\) be the residue field
over \(F\) of its closed point on the projective line.
Enlarge \(S_0\) so that the reduction of this divisor outside
\(S_0\) is the disjoint union of the reductions of the rings
of integers of the \(K_i\). This is possible by clearing the
denominators of the splitting into components and inverting
their discriminants and the finite indices in the maximal orders,
using the reciprocal chart at infinity. Also include all primes
of norm at most \(n+1\).

\smallskip\noindent\emph{A product over the unprescribed primes.}
For \(\mathfrak p\notin S_0\) put \(q_{\mathfrak p}=N\mathfrak p\) and
let \(s_{\mathfrak p}\) denote the number of projective roots
modulo \(\mathfrak p\). Denote by \(d_{\mathfrak p,j}\) the
probability of a primitive pair with value of order \(2j\) or
\(2j+1\). The computation after \eqref{conv17} gives
\[
 d_{\mathfrak p,0}=1+O_P(q_{\mathfrak p}^{-2})>0,\qquad
 q_{\mathfrak p}^{2j}d_{\mathfrak p,j}
  =s_{\mathfrak p}(1-q_{\mathfrak p}^{-1})^2(1+q_{\mathfrak p}^{-1})
  \quad(j\ge1).
\]
For a positive integer \(l\), define \(b_l\) by summing
\(l^2\prod_{\mathfrak p\notin S_0}d_{\mathfrak p,v_{\mathfrak p}(\mathfrak a)}\)
over ideals \(\mathfrak a\) of norm \(l\) prime to \(S_0\).
Denote the Dedekind zeta function of \(K_i\) with primes over \(S_0\)
omitted by \(\zeta_i^\circ\). For \(\Re s>1\), define \(G\) by
\[
 \sum_{l\ge1}b_l l^{-s}
   =\prod_{\mathfrak p\notin S_0}
       \left(\sum_{j\ge0} q_{\mathfrak p}^{2j}d_{\mathfrak p,j}
                                      q_{\mathfrak p}^{-js}\right)
   =G(s)\prod_{i=1}^{\ell}\zeta_i^\circ(s).
\]
Writing \(G(s)=\sum_{l\ge1}g_l l^{-s}\), we have
\(\sum_l|g_l|l^{-\sigma}<\infty\) for every \(\sigma>1/2\).
Indeed the reciprocal zeta factors over \(\mathfrak p\) form a
polynomial in \(q_{\mathfrak p}^{-s}\) of degree at most \(n\),
with bounded coefficients and linear coefficient \(-s_{\mathfrak p}\),
since the primes of relative degree one correspond to roots in
the residue field. In the local product the constant differs from
one by \(O_P(q_{\mathfrak p}^{-2})\), the linear coefficient is
\(O_P(q_{\mathfrak p}^{-1})\), and the remaining terms contribute
\(O_{P,\sigma}(q_{\mathfrak p}^{-2\sigma})\) in absolute sum.
These estimates also show that \(G(1)>0\), since every factor at
one is positive.

\smallskip\noindent\emph{The residue of the square part.}
The signed test can depend on prime factors of \(l\) outside
its modulus through division by \(l^2\). To preserve this information,
let \(H_i\) be the subgroup of \((\Z/q_*\Z)^\times\) consisting
of absolute norms modulo \(q_*\) of integral ideals of \(K_i\)
prime to \(S_0\). This set is a group since it is a finite monoid
of units. Set \(\mathcal H=\prod_i H_i\) inside the unit group,
using a trivial group for \(q_*=1\). If \(b_l\ne0\), then
\(l\bmod q_*\in\mathcal H\). In fact every prime contributing
a positive exponent has a root and thus a prime above it of
relative degree one in some \(K_i\). The same support property
holds for \(g_l\), by the description of the reciprocal factors.

Write \(r_i=\operatorname{Res}_{s=1}\zeta_i^\circ(s)\).
For each \(\alpha\in H_i\), the number of these ideals in \(K_i\)
with norm at most \(x\) and norm residue \(\alpha\) is
\[
               r_i x/|H_i|+O(x^{1-\epsilon_0})\quad(x\ge1)
\]
for some \(\epsilon_0>0\) depending on the fixed fields.
Indeed take the narrow ray modulus at all real places and
finite part \(q_*\mathcal O_{K_i}\) times the product of primes
above \(S_0\). The norm modulo \(q_*\) factors through this ray
group. For a totally positive principal generator congruent to one
at the finite modulus, its norm is positive and congruent to one
modulo \(q_*\), by taking the determinant of multiplication locally
over the rational primes dividing \(q_*\). Every ray class has an
integral representative coprime to the modulus, by clearing
denominators with a totally positive element congruent to one
there, using the Chinese remainder theorem. Thus fibers of the
norm map have equal cardinality. Apply the ray-class ideal count
of Gun, Ramar\'e and Sivaraman \cite[Theorem~1]{grs19} to these
fibers, with the excluded Euler factors included in \(r_i\).
For \(K_i=\Q\) the same estimate follows by counting arithmetic
progressions. No uniformity in this ray modulus is required.

We claim that for every \(\gamma\in\mathcal H\) there is a
polynomial \(B_\gamma\) with
\begin{align}
 \sum_{\substack{l\le x\\ l\bmod q_*=\gamma}} b_l
       &=x B_\gamma(\log x)+O(x^{1-\epsilon_1}),\quad x\ge1,
                   \label{raypoly19}\\
 {}[t^{\ell-1}] B_\gamma(t)&=
       \frac{D_0}{|\mathcal H|},\qquad
 D_0=\frac{G(1)}{(\ell-1)!}\prod_i r_i,\qquad
 \deg B_\gamma=\ell-1 .\notag
\end{align}
Here and below the positive error exponents may be decreased.

For details of the convolution, suppose a product of \(j\)
ideal counts at prescribed residues has coefficients \(a_l\ge0\)
with cumulative sum \(A(x)=x B(\log x)+O(x^{1-\epsilon_0})\),
where \(B\) has degree \(j-1\) and leading coefficient \(D\).
Let the next count have coefficients \(e_l\ge0\) and sum
\(M_e(x)=r x+O(x^{1-\epsilon_0})\), with \(0<\epsilon_0<1\)
common to the two estimates. For \(y=\sqrt x\), the sum of the
convolution is exactly
\[
 \sum_{l\le y}a_l M_e(x/l)+\sum_{l\le y}e_l A(x/l)-A(y)M_e(y).
\]
The errors after substitution cost
\(O(x^{1-\epsilon_0/2}(1+\log x)^j)\), since dyadic summation
gives
\(\sum_{l\le y}(a_l+e_l)l^{\epsilon_0-1}
      \ll y^{\epsilon_0}(1+\log y)^{j-1}\).
By partial summation, for constants \(C,C_k\),
\[
 \begin{split}
 \sum_{l\le y}\frac{a_l}{l}
    &= B(\log y)+\int_0^{\log y}B(t)\,dt+C+O(y^{-\epsilon_0}),\\
 \sum_{l\le y}\frac{e_l(\log l)^k}{l}
    &=\frac{r(\log y)^{k+1}}{k+1}+C_k
                 +O(y^{-\epsilon_0}(1+\log y)^k)
                 \qquad (0\le k<j).
 \end{split}
\]
The constants come from the convergent integrals of the errors
against the derivatives of the respective weights, with the lower
endpoint included. After expanding \(B(\log x-\log l)\), the
integrals from the two sums combine to \(rx\int_0^{\log x}B(t)\,dt\).
All other main terms are \(x\) times polynomials of degree at most
\(j-1\) in \(\log x\). This yields the next leading coefficient
\(rD/j\), with a power saving after decreasing the exponent.

For prescribed residue of the product, the fibers of
\(\prod_i H_i\to\mathcal H\) from the external direct product
by multiplication have the same size. Thus before convolution
with \(G\) the leading coefficient is
\(\prod_i r_i/(|\mathcal H|(\ell-1)!)\) in every class.
For the \(g_l\) term take the polynomial in residue
\(\gamma(l\bmod q_*)^{-1}\) at \(\log x-\log l\), with weight
\(g_l/l\). The sum of polynomials extends to infinity with a power
saving in the resulting count, since
\(\sum_l |g_l|l^{-3/4}<\infty\) and for \(l>x\) the logarithmic
powers are \(O_\ell(l^{1/8})\). Taking the preceding convolution
error exponent below \(1/4\) also bounds its sum against \(g_l\)
by a power saving. This proves \eqref{raypoly19}.

\smallskip\noindent\emph{Integration of the polynomial.}
Put \(s_0=2-4/n>1\). Partial summation including the lower endpoint
gives, for \(x\ge1\) and \(0<\epsilon_1<1/4\) sufficiently small,
\[
 \begin{split}
 U_\gamma(x)&:=\sum_{\substack{l>x\\l\bmod q_*=\gamma}}b_l l^{-s_0}
   =x^{1-s_0}D_\gamma(\log x)+O(x^{1-s_0-\epsilon_1}),\\
 D_\gamma(y)&=s_0\int_0^\infty e^{-(s_0-1)t}B_\gamma(y+t)\,dt
                                              -B_\gamma(y).
 \end{split}
\]
The polynomial \(D_\gamma\) has leading coefficient
\(D_0/(|\mathcal H|(s_0-1))\). The same error bound for this
expansion holds on \(0<x<1\), since the sum is bounded there and
\(x^{\epsilon_1}(1+|\log x|)^{\ell-1}\) is bounded.

For each residue \(\gamma\in\mathcal H\), take primitive pairs at
\(S_0\) satisfying the fixed local prescriptions. Omitting null
zero sets, put
\[
 m_0=\prod_{\mathfrak p\in S_0}
       (N\mathfrak p)^{\lfloor v_{\mathfrak p}(P(z_{\mathfrak p}))/2\rfloor}.
\]
Determine the allowed matrices from the projective data and, if
present, the signed coordinate
\((P(z)/m_0^2)\gamma^{-2}\bmod q_*\). The quotient is integral
locally at every prime dividing \(q_*\). Restrict to data with
at least one allowed matrix and put
\[
 W_\gamma=m_0^{2/n}\min_{A\ {\rm allowed}}\frac{J(Av)}{e_A(z)},
 \qquad d\nu_\gamma=m_0^{4/n}\,d\mu_{S_0}\,dv .
\]
Here \(\mu_{S_0}\) is product Haar probability restricted to the
indicated data and \(dv\) ranges over the cone with the real
signs and \(0<\mathcal P(v)\le1\). The norm of the square part
is \(m_0 l\). All allowed heights fail exactly when
\(W_\gamma l^{2/n}>Z\). Consequently, with
\(\mathcal C_F=h_{\rm cl}(F)/(w_\mu(F)D_F)\), nonnegative integration in
\eqref{heightconstant18} gives
\[
 c(\infty;\Omega)-c(Z;\Omega)=\mathcal C_F
 \sum_{\gamma\in\mathcal H}
       \int U_\gamma\big((Z/W_\gamma)^{n/2}\big)\,d\nu_\gamma .
\]
Both \(\nu_\gamma\) and its moment of order
\(\lambda+\xi\), \(\xi=n\epsilon_1/2\), in \(W_\gamma\) are finite.
Indeed \(W_\gamma\ll m_0^{2/n}J(v)\).
The resulting exponent of \(m_0\) is
\((4+2(\lambda+\xi))/n=1+\epsilon_1<2\).
At each fixed prime the cost for exponent \(j\) is
\(O_{\mathfrak p,P}((N\mathfrak p)^{-2j})\) by the bounded
projective root count in Lemma~\ref{sqtail16}, including at bad
primes. For the archimedean integral repeat the polar argument
for \eqref{conv17}. The exponent of \(\mathcal P(\omega)^{-1}\)
is \((2+\lambda+\xi)/n=(1+\epsilon_1)/2<1\).
The assertions of \eqref{conv17} and the local root count used
here require only separability and the degree condition, as is
seen in the first paragraph of that lemma's proof.

Since \((s_0-1)n/2=\lambda\), integrating the expansion gives
the stated error and the polynomial
\[
 \mathcal L_\Omega(y)=\mathcal C_F\sum_{\gamma\in\mathcal H}
  \int W_\gamma^\lambda
       D_\gamma\big(\tfrac n2(y-\log W_\gamma)\big)\,d\nu_\gamma .
\]
The coefficients converge absolutely by the extra moment at
infinity and boundedness of \(w^\lambda(1+|\log w|)^{\ell-1}\)
for \(0<w\le1\). In particular
\[
 K_\Omega=
 \frac{\mathcal C_F D_0}{|\mathcal H|(s_0-1)}
 \left(\frac n2\right)^{\ell-1}
 \sum_{\gamma\in\mathcal H}\int W_\gamma^\lambda\,d\nu_\gamma .
\]
This is positive because the total coefficient is positive and
\(W_\gamma>0\) almost everywhere on each contributing piece.
Integration of the normalized tail against \(hZ^{h-1}\,dZ\)
proves the moment assertion including divergence at equality.

For uniformity, keep the matrix representatives fixed.
There exist \(0<c_1\le c_2\) independent of the test with
\[
 c_1 J(v)\le J(Av)/e_A(z)\le c_2 J(v)
\]
for every matrix, by invertibility at each infinite place,
finiteness of the group and the determinant bound on \(e_A\).
At fixed square part and local pair a contribution to the tail
means at least one matrix is allowed but all allowed matrices
fail the height test. Then even the minimum over \emph{all}
matrices exceeds \((c_1/c_2)Zm^{-2/n}\). Thus the tail for
any test is bounded by the tail without the extra test at
\((c_1/c_2)Z\). Apply the expansion just proved to this fixed
unrestricted test. This argument does not require a uniform
lower bound for the mass.
\end{proof}

\begin{corollary}[Balanced logarithmic cutoff]\label{logcut18}
Let \(\ell\) be the factor count of Proposition~\ref{tail18}. In the rational case with maximum factor degree six, set
\(\rho_*=0.7043/(g+1)\). At \(Z=(\log T)^{\rho_*}\), with
arbitrary joint tests in the
range of Theorem~\ref{height18},
\[
 S(Y,Z;\Omega)=\frac{T^2}{|A_P|}\,c(\infty;\Omega)
   +O\left(T^2(\log T)^{-\rho_*(g-1)}
                      (1+\log\log T)^{\ell-1}\right).
\]
For a rational irreducible sextic this saves
\((\log T)^{0.7043/3}\) relative to \(T^2\).
\end{corollary}
\begin{proof}
Apply the uniform upper bound of Proposition~\ref{tail18}. Since \(g\ge2\), the
chosen \(\rho_*\) lies strictly inside the permitted interval.
Equating \(0.7043-2\rho_*\) with \(\rho_*(g-1)\) gives the
formula. Here \(c(\infty;\Omega)\) describes the full limiting
volume. The count itself still imposes the height cutoff.
\end{proof}

\subsection{Moments in the counted families}
\begin{corollary}[Moments and critical weighting]\label{empirical19}
Fix the tests of Theorem~\ref{height18}, assume
\(c_\infty=c(\infty;\Omega)>0\), and put
\(F_\Omega(t)=c(t;\Omega)/c_\infty\) for \(t>0\).
Use \(\ell,\lambda,K_\Omega\) as in Proposition~\ref{tail18}.
Let \(B=B(T)\to\infty\) be in the range for \(Z\) of
Theorem~\ref{height18} with \(B^\lambda E(T)=O(1)\).
Choose a class uniformly among the \(S(Y,B;\Omega)\) classes
and let \(W\) be its least qualifying height divided by \(T\).
For \(0<h<\lambda\) and at \(h=\lambda\), respectively,
\begin{align*}
 \lim_{T\to\infty}\mathbb E(W^h)
   &=\int_{(0,\infty)} t^h\,dF_\Omega(t),\\
 \mathbb E(W^\lambda)&\sim
          \frac{\lambda K_\Omega}{\ell c_\infty}(\log B)^\ell .
\end{align*}
If instead each class receives probability proportional to
\(W^\lambda\), the variable \(\log W/\log B\) converges in
distribution to the law on \([0,1]\) with distribution function
\(v^\ell\) there.
For \(h>\lambda\), returning to uniform sampling and assuming
in addition \(B^\lambda E(T)=o((\log B)^{\ell-1})\), one has
\[
 \mathbb E(W^h)\sim
    \frac{\lambda K_\Omega}{(h-\lambda)c_\infty}
           B^{h-\lambda}(\log B)^{\ell-1}.
\]
In this case, giving each class weight \(W^h\) and normalizing
to probability, \(W/B\) converges in distribution to the law
on \([0,1]\) with distribution function \(v^{h-\lambda}\) there.
\end{corollary}
\begin{proof}
The least height exists by finiteness of points of bounded
height over the fixed field. Denote by \(W_d\) the corresponding
normalized height for a class \(d\). Put
\(N_0=T^2 c_\infty/|A_P|\). Theorem~\ref{height18} gives
\(S(Y,t;\Omega)/N_0=F_\Omega(t)+O(E(T))\) uniformly for
\(0<t\le B\). In particular the family has size asymptotic to
\(N_0\). For \(1\le x\le B\) and fixed \(h>0\), summing
\(W_d^h=x^h-\int_{W_d}^x ht^{h-1}\,dt\) gives
\begin{align*}
 \frac{1}{N_0}\sum_{W_d\le x} W_d^h
 &= x^h F_\Omega(x)-h\int_0^x t^{h-1} F_\Omega(t)\,dt
      +O_h(x^h E(T))\\
 &=h\int_0^x t^{h-1}(1-F_\Omega(t))\,dt
      -x^h(1-F_\Omega(x))+O_h(x^h E(T)).
\end{align*}
The first two terms are the truncated moment of \(F_\Omega\)
through \(x\), including any mass at the endpoint. At \(x=B\)
the error tends to zero for \(h<\lambda\). At equality the
integral over \([2,x]\) including the factor \(h\) has leading
term \(\lambda K_\Omega(\log x)^\ell/(\ell c_\infty)\)
by Proposition~\ref{tail18}. Both the endpoint term and the
integrated remainder are \(O(1+(\log x)^{\ell-1})\), and the
counting error is bounded. Taking the ratio for \(x=B^v\)
and \(x=B\) gives \(v^\ell\) for fixed \(0<v<1\).
The weight below one is negligible, and \(W\le B\), proving
the asserted weak convergence. Finally if \(h>\lambda\),
integration of the leading term at \(x=B\) gives the factor
\(h/(h-\lambda)\) times
\(K_\Omega B^{h-\lambda}(\log B)^{\ell-1}/c_\infty\).
All lower log powers and the integrated remainder are of
smaller order by integration by parts. Subtraction of the
endpoint replaces this factor by \(\lambda/(h-\lambda)\).
The hypothesis on \(B^\lambda E(T)\) absorbs the counting error.
For \(0<v<1\) the same calculation at \(x=vB\) gives a moment
sum asymptotic to \(v^{h-\lambda}\) times the sum at \(x=B\),
since \(\log(vB)/\log B\to1\). This proves the last assertion.
\end{proof}

For factors of degree at most five one may take \(B=T^\theta\)
with \(0<\theta<\min\{a-1,\kappa'/\lambda\}\) for all the moment
formulas. For a largest factor of degree six over \(\Q\), take
\(B=(\log T)^\rho\) with \(0<\rho<0.7043/(g+1)\).
The balanced cutoff of Corollary~\ref{logcut18} also works
through the critical moment, and for all orders if \(\ell>1\).
Thus for an irreducible rational
sextic at that cutoff the mean of \(W\) is asymptotic to
\[
       \frac{0.7043 K_\Omega}{3 c_\infty}\log\log T ,
\]
and weighting by the least height makes the normalized
logarithm asymptotically uniform on \([0,1]\).

\subsection{Ramification and the least height}
Multivariate normal laws for prime divisors of points, including
general criteria for integer sequences, were developed by El-Baz,
Loughran and Sofos \cite{els19}. Bary-Soroker and Legrand \cite{bs19} prove a central
limit theorem for ramified primes as an integral specialization
parameter varies. Here the sampling unit is a
distinct square class. The sieve, orbit quotient and the
least-height test all matter for this change of measure.

\begin{proposition}[Independent ramification statistics]\label{normal19}
In either part of Theorem~\ref{height18} fix all tests, including
\(\Omega\), with \(c_\infty=c(\infty;\Omega)>0\).
Use any admissible upper cutoff \(Z_T\to\infty\). Choose uniformly
among the classes counted by \(S(Y,Z_T;\Omega)\). Let \(W\)
be the least qualifying height divided by \(T\).
For an odd prime ideal \(\mathfrak p\) of good reduction let
\(s_{\mathfrak p}\) be the number of projective roots of \(P\)
in its residue field. Take any fixed finite list of pairwise
disjoint sets \(\mathcal A_j\) of these primes for which
\[
 b_j(T)=\sum_{\substack{\mathfrak p\in\mathcal A_j\\N\mathfrak p\le T}}
                  s_{\mathfrak p}/N\mathfrak p\longrightarrow\infty .
\]
Write \(\nu_j(d)\) for the number of primes in \(\mathcal A_j\)
where \(d\) has odd valuation. Then
\[
 \left(W,\ \left(\frac{\nu_j(d)-b_j(T)}{\sqrt{b_j(T)}}\right)_j\right)
 \ \Longrightarrow\ 
                  (W_\infty,(G_j)_j).
\]
All coordinates on the right are independent. The \(G_j\) are
standard normal, and \(W_\infty\) has distribution function
\(c(Z;\Omega)/c_\infty\) for \(Z>0\).
\end{proposition}
\begin{proof}
Fix \(Z>0\). Use the union of translates in the proof of
Theorem~\ref{height18} for \(W\le Z\). Every direction in it
has height \(O_Z(T)\). The statistic is constant on a twist
class. The multiple-orbit and stabilizer exceptions in that proof
cost \(o(T^2)\) even upon insertion of any indicator on classes.
We may thus work with directions and divide by \(|A_P|\).
Use the fixed content representatives, the unit cone and the
division by \(w_\mu(F)\) of Proposition~\ref{directions17}.

We spell out the approximations, since summing a logarithmic
error for moving local tests over all the primes in a moment
would be insufficient. First fix a square-part ideal \(\mathfrak m\).
Separate the finitely many possibilities for the content,
the factors \(e_A(z)\) and the allowed matrices. At the prescribed
places and the primes of \(\mathfrak m\), impose the exact orders
\(2v_{\mathfrak p}(\mathfrak m)\) or
\(2v_{\mathfrak p}(\mathfrak m)+1\) after content removal and all
the local tests. With \(\mathfrak m\) fixed these are finite residue
conditions, including the signed test, since the orders are bounded
and local unit square classes are open. Include primes dividing the
chosen contents, the determinants and the bad primes in this
finite set. Elsewhere impose primitivity and exclusion of prime
squares only through norm \(L\), with \(L\) fixed for now.

The resulting sets are finite unions of congruence classes in
fixed bounded regions dilated by \(T^{1/b}\), \(b=[F:\Q]\).
As in Proposition~\ref{directions17}, the regions have a lattice
counting error \(O(T^{2-1/b})\) for any fixed residue class,
also uniformly for a translate of any sublattice by the
successive-minima bound used there. Zero-volume pieces cost
\(o(T^2)\). For a positive-volume piece, count divisibility
of \(P(v)\) at primes outside the entire fixed modulus, omitting
in particular every prime of norm at most \(L\).
With \(q=N\mathfrak p\) the residue probability is
\[
 \theta_{\mathfrak p}=\frac{1+(q-1)s_{\mathfrak p}}{q^2}
                    =s_{\mathfrak p}/q+O_P(q^{-2})
\]
by counting the origin and the nonzero points of the root lines.
For any squarefree product of these primes of norm \(D\), the
joint probability differs from the product of these probabilities
by \(O(D^2 T^{-1/b})\), summing the lattice errors over at most
\(D^2\) residue classes and dividing by the size of the piece.

Put \(a_T=(\min_j b_j(T))^{-1/4}\) for large \(T\). Retain only
primes up to \(T^{a_T}\). The norm of each nonzero value is
\(O(T^n)\), so at most \(O(1/a_T)\) distinct prime divisors are
omitted, negligible on every indicated scale. Also the loss from
\(b_j(T)\) is \(O(1+\log(1/a_T))\) by the prime ideal Mertens
estimate. For each fixed total degree \(h\), expansion of the
centered moments gives the corresponding independent Bernoulli
moments up to \(O_h(T^{3h a_T-1/b})=o(1)\). Indeed there are
\(O_h(T^{h a_T})\) ordered tuples, repetitions collapse for
indicators and \(D\le T^{h a_T}\). Center each indicator at
\(\theta_{\mathfrak p}\) in this expansion. The total mean and
variance of each Bernoulli sum are both
\(b_j(T)+O(1+\log(1/a_T))\), since \(\sum q^{-2}<\infty\).
Each cumulant of fixed order at least three is
\(O_h(\sum\theta_{\mathfrak p})\), by expanding
\(\log(1+\theta_{\mathfrak p}(\exp(x)-1))\) at zero. Thus all
higher normalized cumulants tend to zero, and mixed ones vanish
by disjointness. The moment method gives the product Gaussian
limit, since the Gaussian law is moment determinate. The bounded
errors from the finitely many excluded primes and the omitted
large primes do not affect weak convergence.

Restore the infinite sieve for this fixed \(\mathfrak m\).
We bound the discarded pairs in the entire enclosing box before
any congruence restriction, so the following error constants are
independent of \(L\).
Pairs failing primitivity above \(L\) cost \(O(T^2/L)\) by the
ideal packing bound of Proposition~\ref{directions17}. Among
primitive pairs the presence of a square divisor at a prime of
norm above \(L\) costs \(O(T^2/L)+o(T^2)\) in the iterated limit
with \(L\) fixed first. For rational sextic factors this is
Lemma~\ref{sextictail18}. Otherwise sum the root bound of
Lemma~\ref{cells16} through norm \(T\), giving
\(O(T+T^2/L)\). Larger primes imply
\(N\mathfrak m(u)>T\), costing \(o(T^2)\) by
Lemma~\ref{sqtail16} with \(H\asymp T\) and small \(\epsilon\).
On the surviving pairs divisibility agrees with odd order outside
the fixed primes. Thus for every Gaussian continuity rectangle
the difference between the joint count and its Gaussian
probability times the unrestricted count for this ideal is
\(o(T^2)\), by letting \(L\) tend to infinity. The same argument
without a statistic gives its term in \eqref{heightconstant18}
by the finite residue densities and scaling.

Sum first over any fixed finite set of square-part ideals.
The residual mass divided by \(T^2\) can be made arbitrarily small
by absolute convergence and the total count at \(Z\) in
Theorem~\ref{height18}, applied to the full union of directions
before division by the orbit size. This proves the product
formula at \(Z\). Divide by the total count at \(Z_T\) and use
continuity and \(c(Z;\Omega)\to c_\infty\) to conclude.
\end{proof}

\begin{corollary}[A sextic and a cubic splitting restriction]\label{sexticjoint19}
Over \(\Q\) take \(P=x^6-2z^6\). Let \(\mathcal A\) consist of
primes \(p\nmid 138\) satisfying all three conditions
\[
 X^3-6\text{ irreducible modulo }p,\qquad
 \left(\frac{-23}p\right)=1,\qquad
 X^6-2\text{ split completely modulo }p.
\]
In Proposition~\ref{normal19} one may use
\(b(T)=\tfrac16\log\log T\) for this set. In particular for every
fixed \(k\) the proportion of counted classes with at least
\(k\) ramified primes in \(\mathcal A\) tends to one.
\end{corollary}
\begin{proof}
Put \(E=\Q(\zeta_3)\) for a primitive cube root \(\zeta_3\).
The classes of \(2,6\) modulo cubes in \(E\) are independent,
by taking valuations first over \(3\), where \(6\) has order two,
and then over \(2\). Thus their cube roots give degree nine
over \(E\). The square roots of \(2,-23\) give an independent
degree-four extension there by the valuations at \(2,23\).
The two extensions are disjoint by coprime degrees. Their
compositum is Galois of degree \(72\) over \(\Q\).
Complete splitting of the sextic forces the Frobenius to fix
\(E,\sqrt2,\sqrt[3]2\), and these conditions suffice.
The remaining requirements fix \(\sqrt{-23}\) and allow either
nonidentity action on \(\sqrt[3]6\) over \(E\). This gives
two elements, a conjugacy-stable set of density \(1/36\).
Chebotarev for this fixed field and partial summation give
\(\sum_{p\in\mathcal A,\ p\le T}1/p=(\log\log T)/36+O(1)\).
Indeed the fixed-field prime counting error is integrable against
\(dt/t^2\), including any fixed exceptional real zero term.
Equivalently use the Mertens formula for Chebotarev sets
in \cite{mertens19}, taking logarithms and summing the absolutely
convergent higher powers. Multiply by six and apply Proposition~\ref{normal19}.
\end{proof}

The cubic and quadratic tests are a restriction on individual
ramified primes. This result permits other ramified primes and
imposes no Selmer condition on the twist.

\subsection{A conditional product law at all small primes}\label{kubproof20}
For the Kubilius model with a total variation error compare
Ford \cite{ford20} on shifted primes and Gorodetsky \cite{gor20}
on sequences with a positive level of distribution.
Pouly \cite{pouly20,poulyb20} studies finer total variation
and deletion questions for polynomial values at integer arguments,
including sampling laws with prescribed residue uniformity.
Here we condition on the square part of an orbit of primitive
directions and sample distinct represented square classes.
For
discriminants in abelian field families compare the
Erd\H os--Kac theorems of Miller \cite{mill20}.
We give the elementary sieve argument we need for a family of
product laws indexed by the square part. In the rational sextic
case the error from large squares is only logarithmically small.
It will be charged once, on the space of entire vectors, before
using the sieve argument.

Write \(\mathcal P_y=\{\mathfrak p\notin S_T:N\mathfrak p\le y\}\).
For a positive finite measure \(M\) on the pairs
\((\mathfrak a,B)\), \(\mathfrak a\in\mathcal D,\ B\subseteq\mathcal P_y\),
and \(J\subseteq\mathcal P_y\), put
\[
 M_J(\mathfrak a)=\sum_{B\supseteq J}M(\mathfrak a,B),
       \qquad D_J=\prod_{\mathfrak p\in J}N\mathfrak p .
\]
Use \(\|\cdot\|_1\) for the sum of the absolute masses on a
discrete space.

\begin{lemma}[A sieve with a retained coordinate]\label{block20}
Suppose \(M,R\) are positive finite measures as above and,
conditionally on the first coordinate, \(R\) is a product law
on the prime indicators, of probabilities at most \(C/N\mathfrak p\).
Suppose for some \(\tau>0\) and \(A>0\) one has
\[
           \|M_J-R_J\|_1\ll T^{-A}D_J^2
                \qquad(D_J\le T^\tau).
\]
For \(3\le y\le T\), \(u=\log T/\log y\), one then has
\[
 \|M-R\|_1\ll T^{-A+4\tau}
       +\|R\|_1\exp(-c u\log(2+u))
\]
with \(c>0\) depending on \(F,C,\tau\). The implied constant
also allows the constant in the hypothesis.
\end{lemma}
\begin{proof}
For bounded \(u\) use the triangle inequality and the hypothesis
at \(J=\varnothing\). Otherwise take \(k=\lfloor\tau u/4\rfloor\).
Group the primes into blocks \(j\ge0\) by
\[
       y^{2^{-j-1}}<N\mathfrak p\le y^{2^{-j}},
       \qquad k_j=k+j .
\]
Use only nonempty blocks. The sum of the probabilities in a block
is \(O_{F,C}(1)\) by the prime ideal Mertens estimate, uniformly
in the first coordinate.

For a configuration \(B_j\) in one block write \(\delta_{B_j}\)
for its unit mass. Its expansion
\[
 \delta_{B_j}=\sum_{J_j\subseteq B_j} L_{J_j},\qquad
 L_{J_j}=\sum_{U\subseteq J_j}(-1)^{|J_j|-|U|}\delta_U
\]
follows from inclusion--exclusion. Keep the terms with
\(|J_j|<k_j\), calling their sum \(P_j\). Then
\[
 \|\delta_{B_j}-P_j\|_1\le r_j(B_j),\qquad
 r_j(B_j)=(1+3^{k_j})\binom{|B_j|}{k_j}.
\]
Indeed the error vanishes for \(|B_j|<k_j\). Otherwise
\(\binom{|B_j|}{i}\le\binom{|B_j|}{k_j}\binom{k_j}{i}\)
for \(i<k_j\), and \(\|L_{J_j}\|_1\le2^{|J_j|}\).
Expanding the tensor product of the unit masses plus the
individual errors shows that replacing the unit mass at \(B\) by
\(\bigotimes_jP_j\) costs at most
\[
                  r(B)=\prod_j(1+r_j(B_j))-1
\]
in \(\ell^1\). Under each conditional product law the expectation
of \(r_j\) is at most \((1+3^{k_j})C_1^{k_j}/k_j!\) for a fixed
\(C_1\), by expanding the binomial coefficient over subsets.
Independence across blocks and \(m!\ge(m/e)^m\) show that the
conditional expectation of \(r\) is
\(O(\exp(-c u\log(2+u)))\). Indeed the sum of these factorial
bounds over all integers \(m\ge k\) is \(O(\exp(-c'k\log k))\)
and \(\prod(1+x_j)\le\exp(\sum x_j)\) for \(x_j\ge0\).

Both \(r(B)\) and \(\bigotimes_jP_j\) expand in the indicators
\(\mathbf1_{J\subseteq B}\) with \(|J\cap\text{block }j|\le k_j\).
In the first expansion the coefficient is at most \(4^{|J|}\),
since each nonempty block contributes exactly \(k_j\) primes
and \(1+3^{k_j}\le4^{k_j}\). In the second the norm of a
coefficient is at most \(2^{|J|}\). All products satisfy
\[
           D_J\le y^{\sum_{j\ge0} (k+j)2^{-j}}
                    = y^{2k+2}\le T^\tau
\]
for large \(u\). Since all candidate norms exceed four,
\(4^{|J|}\le D_J\). The cost of transferring either expansion
between measures, retaining the first coordinate, is therefore
\[
 \ll T^{-A}\sum_{D_J\le T^\tau} D_J^3\ll_F T^{-A+4\tau}.
\]
Here unique ideal factorization makes the indexing products
distinct ideals and the number of ideals of norm at most \(x\)
is \(O_F(x)\). Transfer first the nonnegative error bound \(r\)
and then the truncated tensor product. The triangle inequality
now gives the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{kub20}]
Denote the two measures in the claimed estimate by \(M_*\)
and \(R_*\), in the order displayed. We first consider the
model measure \(R_*\). After the full ideal \(\mathfrak m\)
is fixed, at a prime outside \(S_T\) its only local restrictions
in \eqref{heightconstant18} are primitivity and order
\(2j\) or \(2j+1\), where \(j=v_{\mathfrak p}(\mathfrak m)\).
In particular the signed test uses the fixed integer \(m\)
and the components at primes of its test modulus. The
archimedean weight and the allowed-matrix rule impose no
additional conditions on this local pair. For \(j=0\)
the probability of the two orders together is
\(1-q^{-2}-s_{\mathfrak p}(1-q^{-1})q^{-2}\), by subtracting orders
at least two from the primitive measure. Order one has measure
\(h_{\mathfrak p}\). For \(j>0\) the two measures have ratio
\(q:1\) by simple lifting. This proves the formula for
\(\pi_{\mathfrak p}\), with the bound \(O_P(1/q)\).
The local indicators are independent for fixed \(\mathfrak m\)
and their law depends only on \(\mathfrak m^\circ\). Thus summing
over the remaining part of \(\mathfrak m\) preserves that law.
These statements apply equally to the difference of the two
nested height volumes defining \(c_I\).

On the counting side use the union of full orbits for \(Z_+\)
minus the corresponding union for \(Z_-\). Outside \(S_T\) an
allowed symmetry sends a primitive pair to a primitive pair and
scales the value by a unit, so it preserves
\(\mathfrak m^\circ\). The valuation parities are intrinsic.
For a class meeting just one orbit with trivial stabilizer in
the larger range, division of this difference by \(|A_P|\)
is exact also with the retained coordinates. For all others
the cost in \(\ell^1\) is bounded by the number of exceptional
classes plus the number of their directions divided by \(|A_P|\),
before the normalization in \(M_*\). As proved in the collision
arguments for Theorem~\ref{height18}, both counts are
\(O(T^2 E(T))\). Indeed each discarded direction charges a
bounded number of directions in its orbit, and at most one
additional retained orbit needs to be charged to it in a
class with just one retained orbit. If several retained
orbits occur, the number of these is bounded by twice the
number of distinct unordered pairs of orbits. This also
handles the possible choice between different minimizing
directions.

\smallskip\noindent\emph{Factors of degree at most five.}
Let \(M\) denote the measure from the difference of orbit unions,
giving each direction mass \(1/T^2\). Thus \(\|M-M_*\|_1\ll E(T)\).
With \(R=R_*\) we claim
\[
        \|M_J-R_J\|_1\ll T^{-3\kappa'/2}D_J^2 .
\]
To prove the claim assign arbitrary real weights of modulus at
most one to \(\mathfrak m^\circ\), zero outside \(\mathcal D\).
It suffices to obtain the displayed bound for the weighted
difference, since the signs can be chosen for each coordinate.
Use both upper cutoffs separately. In the proof for
Theorem~\ref{height18}, insert the weight for the candidate
\(\mathfrak m\) before the two inversions. For every
\(\mathfrak p\in J\) also impose
\[
 v_{\mathfrak p}((P(v))\mathfrak c^{-n})
                     \ge 2v_{\mathfrak p}(\mathfrak m)+1 .
\]
The true square part makes this exactly the odd-order condition,
and every wrong candidate still cancels on primitive vectors,
since the new weight and tests are independent of the inversion
indices. The measure computation with the restored inversions
gives the weighted \(R_J\) by the first paragraph.

For clarity, the auxiliary ordinary modulus
\(\mathfrak q_0(\mathfrak m\mathfrak k)^2\mathfrak l\)
already contains the required even powers as factors. Multiply
it by \(\prod_{\mathfrak p\in J}\mathfrak p\) for the one
additional digit. Thus the \(R_0^2\) cost of
Lemma~\ref{proj18} increases by \(D_J^2\), independently of
all overlaps, while the projective modulus and, over \(\Q\),
the signed modulus are unchanged. With \(\delta=\delta'\)
the two lattice savings before arbitrary losses are
\[
 \frac{\eta-8\delta}{2b}-68\delta,\qquad
 \frac{\eta-20\delta}{2}-68\delta ,
\]
both at least \(122\delta\). The other estimates use
absolute majorants and hence hold unchanged for these weights
and tests. The discarded odd product at the moving modulus
saves \(2\delta\), the two inversions and the square-part cutoff
save at least \(\min(\delta,2-a\sigma)\), and the archimedean
and measure tails save at least \(\delta/2\), before arbitrary
losses. In the archimedean truncation the characteristic function
is bounded by the original untested count. All these margins
are at least \(2\kappa'\), giving the claim after absorption of
the losses. Apply Lemma~\ref{block20} with \(A=3\kappa'/2\)
and \(\tau=\kappa'/12\).

\smallskip\noindent\emph{Rational sextic factors.}
Here we use two intermediate positive measures \(M,R\).
Use exactly the finite sieve for Theorem~\ref{height18}, with
\(L=(\log T)^{3/4}\), square-part cutoff \((\log T)^2\)
and \(t\le T^{\eta/4}\). For \(M\) use integral pairs of that
finite sieve in the difference of the two height regions, each
of mass \(1/(2T^2)\). Retain the candidate \(m^\circ\) and
outside \(S_T\) record the indicator of
\(p^{2v_p(m)+1}\mid P(v)\). Thus above \(L\) one records
ordinary divisibility, with no primitivity test at these
exterior primes. For \(R\) use the same restrictions, weights
and indicators in the finite Haar and archimedean volume
calculation of that proof.

We have
\[
             \|M_*-M\|_1+\|R_*-R\|_1\ll E(T).
\]
For the first comparison the exceptional orbits were accounted
for above. Outside the discarded sets every pair has the
correct \(m\), the correct \(t\), the correct minimum test for
its orbit and the entire vector of correct indicators. A
discrepancy of any length therefore costs at most twice the mass
of an exceptional pair. In the enclosing box of radius
\(X\asymp T(\log T)^\rho\), the omitted primitivity and square
conditions cost
\[
 \ll X^2\left(1/L+(\log T)^{-0.7043}\right)
\]
before normalization by Lemma~\ref{sextictail18} and the common
divisor bound there. The large smooth square part and large \(t\)
have the bounds in the same finite sieve. The small-prime
orders determine the candidate \(m\), and the projective
test-prime orders determine \(t\), so this cost is paid once
over all pairs. For the second comparison the same argument
uses Haar measure. The omitted conditions have unscaled cost
\(O(X^2/L)\), since the probabilities of failure sum to
\(O(\sum_{p>L}p^{-2})\), each archimedean region has area
\(O(X^2)\) in the unscaled box and the retained events for
\(m,t\) are disjoint. Restoration of large square parts and
large \(t\) costs \(O(T^2E(T))\) as in that proof. Projecting to
the indicated coordinates can only decrease the error.
In particular the logarithmic error has not been summed
over the subsets \(J\).

Given \(m^\circ\), the indicators in \(R\) are independent.
Through \(L\) they have the same probabilities as before.
Above \(L\), the exterior pairs are unrestricted and give
\((1+(p-1)s_p)/p^2\) by counting the origin and the root
lines. All probabilities are \(O_P(1/p)\). For \(M_J,R_J\)
weight by a bounded function of \(m^\circ\) as in the first
case. The ordinary auxiliary modulus dividing a fixed multiple of
\(m^2\prod_{p\le L}p^2\) is enlarged by at most \(D_J\).
Since the other moduli have \(\Delta_*\le T^{2-3\eta/4+o(1)}\)
and there are \(T^{o(1)}\) choices of \(m,t\),
Lemma~\ref{proj18} gives
\[
 \|M_J-R_J\|_1\ll T^{-3\eta/8+o(1)}D_J^2 .
\]
Apply Lemma~\ref{block20} with \(A=\eta/4\) and
\(\tau=\eta/32\). The power saving is absorbed into \(E(T)\),
and \(\|R\|_1\le C_I+O(E(T))\). This proves the asserted bound.

Finally summing the masses and using \(C_I/E(T)\to\infty\)
and \(u\to\infty\) justifies normalization. The total variation
distance for probabilities is half the \(\ell^1\) distance.
This proves Theorem~\ref{kub20}.
\end{proof}

\begin{corollary}[Moving tests and prime blocks]\label{law20}
Suppose \(C_I/E(T)\to\infty\) in Theorem~\ref{kub20} and
sample the selected classes uniformly. Take finitely many
pairwise disjoint, possibly moving sets \(\mathcal A_j\) of
primes outside \(S_T\). Let \(\nu_j(d)\) count the ramified
primes in \(\mathcal A_j\), and put
\[
 b_j=\sum_{\mathfrak p\in\mathcal A_j,\ N\mathfrak p\le T}
            s_{\mathfrak p}/N\mathfrak p,\qquad
 \Theta_j(\mathfrak a)=
 \sum_{\mathfrak p\in\mathcal A_j,\ N\mathfrak p\le T}
            \pi_{\mathfrak p}(\mathfrak a).
\]
If every \(b_j\to\infty\), the variables
\[
       \frac{\nu_j(d)-\Theta_j(\mathfrak m^\circ(d))}
                 {\sqrt{\Theta_j(\mathfrak m^\circ(d))}}
\]
converge jointly to independent standard normals. One may
replace \(\Theta_j\) throughout by \(b_j\) if
\((1+\log\log\log T)^2=o(b_j)\), or without this growth
requirement when \(q_*=1,\ Z_-=0\) and \(\mathcal D\) is unrestricted.

In the same limit take finitely many further pairwise disjoint
prime blocks \(\mathcal B_i\) outside \(S_T\) and disjoint from
the \(\mathcal A_j\), with
\[
   (\log T)^2<N\mathfrak p\le T^{o(1)},\qquad
   \sum_{\mathfrak p\in\mathcal B_i}
           \frac{s_{\mathfrak p}}{N\mathfrak p}\longrightarrow
                             \lambda_i<\infty.
\]
Their unnormalized counts converge jointly to independent
Poisson variables of parameters \(\lambda_i\), independent
of the normals. This last assertion also applies on its own.
\end{corollary}
\begin{proof}
Take \(y\) to be the maximum of three, all block norms and
\(T^{(\min_j b_j)^{-1/4}}\), omitting the last entry in the
absence of normal variables. Thus \(y=T^{o(1)}\).
For every ideal in the model support,
\[
 \Theta_j(\mathfrak a)\asymp_P b_j,\qquad
 \sum_{\mathcal A_j,\ N\mathfrak p\le T}\pi_{\mathfrak p}(\mathfrak a)^2
 \ll_P1.
\]
Indeed \(\pi_{\mathfrak p}\asymp_P s_{\mathfrak p}/q\) when
\(s_{\mathfrak p}>0\), and both vanish otherwise. The same
support property holds for the actual square parts by reduction
of a primitive pair. Above \(y\) the loss in a model mean through
\(T\) is \(O_P(1+\log u)\) by Mertens, and in an actual count
the loss even over all larger primes is at most \(nu\) by
\(R_2(d)\le T^n\). Both losses are negligible on the smallest
normal scale. The conditional sums through \(y\) have variances
\(\Theta_j+O_P(1+\log u)\). The bounded summands give the normal
limit uniformly in the ideal, for example by expanding the
centered log characteristic function at each fixed frequency.
The sum of absolute third centered moments is \(O_P(\Theta_j)\),
giving remainder \(O_P(\Theta_j^{-1/2})\) after normalization.

All actual ideals satisfy \(N\mathfrak m^\circ\le T^{C_2}\)
for a fixed \(C_2\) by the height bound, fixed contents and
\eqref{content17}. By Theorem~\ref{kub20} the model assigns
probability \(1-o(1)\) to this same range. On this range
the primes of \(\mathfrak a\) in any Poisson block contribute
\(O(1/\log T)\) to its reciprocal sum, since there are
\(O(\log T)\) such primes. At all other primes
\(\pi_{\mathfrak p}=s_{\mathfrak p}/q+O_P(q^{-2})\).
Thus the mean on each block is \(\lambda_i+o(1)\) uniformly
and the maximum probability tends to zero. Expanding the
logarithm of the generating function on the unit circle gives
\(\lambda_i(z-1)+o(1)\) as the sum of the squared probabilities
tends to zero. Conditional independence across all disjoint
sets, uniformity, and Theorem~\ref{kub20} prove the joint claim.

For the deterministic centering, the discrepancy satisfies
\[
 |\Theta_j(\mathfrak a)-b_j|\ll_P
            1+\sum_{\mathfrak p\mid\mathfrak a}1/N\mathfrak p
        \ll_{F,P} 1+\log\log\log T
\]
in the same range, by splitting at \((\log T)^2\) and using
Mertens. Under the extra assumptions in the second alternative
the discrepancy is bounded in probability, even for the
moving tests. Indeed in the coefficient with no lower cutoff,
replacing a square-part exponent \(j'>0\) by zero at an exterior
prime can only increase the remaining archimedean volume.
The local tests at other primes and the allowed matrices do
not change, since the signed integer test is absent. Relative to
exponent zero the local weight at \(j'\) is
\(O_P(q^{-(2-4/n)j'})\) by the probabilities computed after
\eqref{conv17}. Summation over the remaining part of the ideal
shows that \(\mathfrak p\mid\mathfrak a\) has model probability
\(O_P(q^{-2+4/n})\), uniformly after normalization. Thus the
reciprocal sum has bounded model expectation. Markov's
inequality and the total variation estimate give boundedness in
probability for the actual sum, as required.
\end{proof}

For instance in Corollary~\ref{sexticjoint19} a block of the
indicated splitting set from \(\exp((\log T)^\gamma)\) to
\(\exp(r(\log T)^\gamma)\), with \(0<\gamma<1,\ r>1\)
fixed, has reciprocal prime sum tending to \((\log r)/36\)
by the Mertens theorem for Chebotarev sets \cite{mertens19}.
Thus it has limiting Poisson parameter \((\log r)/6\).
For a simultaneous normal count on the same splitting set,
first omit the block and then restore its bounded-in-probability
contribution. This proves independence from the limiting normal
in that example.

\begin{corollary}[Two obstructions]\label{limit20}
Even for fixed tests of positive mass, unrestricted
\(\mathcal D\), fixed finite \(S_T\) and \(I=(0,Z_+]\)
with \(Z_+\to\infty\), the normalized total variation distance
in Theorem~\ref{kub20} stays bounded away from zero for
\(y=T^\delta\) with fixed \(0<\delta\le1\).
More generally, writing \(d_{\rm TV}\) for this distance,
when \(u\to\infty\) and \(u\log(2+u)=o(\log(1/E(T)))\),
\[
          -\log d_{\rm TV}\asymp u\log(2+u).
\]

Also, the primes in the test modulus cannot in general be
included in the normal law with the original deterministic
centering. Over \(\Q\) in either range of Theorem~\ref{height18},
with no initial prescriptions and any fixed \(Z_+>0\),
\(Z_-=0\), one can impose moving projective-modulus tests of mass
\((\log T)^{-o(1)}\) such that the count \(\nu(d)\) at
\emph{all} good odd primes satisfies
\[
       \frac{\nu(d)-b(T)}{\sqrt{b(T)}}\Longrightarrow N(\xi,1)
       \quad\text{for any prescribed }\xi>0,\qquad
       b(T)=\sum_{\substack{p\le T\\p\ {\rm good,\ odd}}}s_p/p.
\]
\end{corollary}
\begin{proof}
Consider primes splitting completely in a fixed splitting
field of \(P\), of norms between \(T^{\delta/2}\) and \(T^\delta\).
Their reciprocal sum tends to a positive multiple of \(\log2\)
by the Mertens theorem for Chebotarev sets \cite{mertens19}.
Every product law in the mixture dominates independent indicators
on these primes with probabilities \(c_3/q\) for some fixed
\(c_3>0\), by coupling with independent uniform variables.
Their count has a nondegenerate Poisson limit by the generating
function argument above. More than \(2n/\delta\) such primes
therefore occur with probability bounded below in the model.
This event is impossible in the sample by \(R_2(d)\le T^n\).

For growing \(u\) use the same primes in \((\sqrt y,y]\) and
take \(k=\lfloor2nu\rfloor+1\). In the dominated product law
write \(p_i\) for the probabilities \(c_3/q\) and \(s=\sum_i p_i\).
Then \(s\) is bounded above and bounded away from zero. We have
\(k^2/\sqrt y=o(1)\) since \(\log y=(\log T)/u\) grows faster
than \(\log(2+u)\). In \(k\) independent draws with probabilities
\(p_i/s\) the chance of a repetition is at most
\(\binom{k}{2}\max_i p_i/s=o(1)\). Hence
\[
 \Pr(\text{exactly }k\text{ successes})
 \ge \prod_i(1-p_i)\sum_{|J|=k}\prod_{i\in J}p_i
 \gg s^k/k!\ge\exp(-C k\log(2+k))
\]
for some fixed \(C>0\). This gives the required lower bound
for the distance, since the larger product law dominates
the event of at least \(k\) successes. The upper bound follows
from Theorem~\ref{kub20}, since the limiting mass is positive
and \(E(T)\) is absorbed in the exponential error.

For the second assertion \(b(T)\asymp_P\log\log T\) by the
same splitting argument and the upper bound \(s_p\le n\).
With no moving test choose one fixed square part of positive
weight in \eqref{heightconstant18} at \(Z_+\). Such a term
exists by positivity at infinity and by scaling toward zero.
Force odd valuation at the first
\(k=\lfloor\xi\sqrt{b(T)}\rfloor\) completely split primes
outside the fixed exceptional set and this square part.
Take their product as projective modulus with no restriction
on the direction itself and use the full set of ideals.
By Chebotarev its logarithm is \(O_P(k\log(2k))=o(\log\log T)\).
In the chosen term the cost of imposing the conditions is a
factor at least \(\prod_p c_4/p\) over these primes, with a
fixed \(c_4>0\), by the order-one probabilities. The mass thus
dominates \(E(T)\) in both cases. The exterior count has the
standard normal limit by Corollary~\ref{law20}. The loss in the
centering is \(O_P(1+\log(2k))=o(\sqrt{b(T)})\) even by the
harmonic sum bound for \(k\) distinct integers. Adding back the
\(k\) forced primes and the bounded number of fixed exclusions
proves the shift.
\end{proof}

\subsection{Truncated counting on powers of the line}\label{repsec21}

Here we change the external input. Write \textup{(TVP)} for the
following restricted form of truncated Vojta. We require it over
the fixed number field \(F\), for log resolutions of powers of
the line with the boundaries below. For a smooth projective
geometrically integral \(X/F\), a reduced simple normal crossings
divisor \(D\), an ample line bundle \(A\) and every \(\epsilon>0\),
off a proper closed set containing \(D\) one has
\[
 h_{K_X+D}(x)\le N^{(1)}(D,x)+\epsilon h_A(x)+O(1)
     \qquad (x\in X(F)).
\]
Heights are logarithmic and relative to \(F\).
The sum \(N^{(1)}\) charges \(\log Nv\) once for each finite place
where the reduction meets the boundary, outside any fixed
sufficiently large set of places. This counts the union, including
when several components meet. This is the rational-point case
of the input in \cite{octbl}, with degree bound one and the
constant field discriminant absorbed. In the comparator
declaration, \texttt{count} uses the single predicate
\texttt{Hit} for the support, and multiplication by \([F:\Q]\)
undoes the absolute normalization. We use the geometric
inequality as stated here and do not certify the underlying
formal comparison.

Let \(P\) be a reduced integral binary form of degree \(n\ge1\),
meaning that its geometric zero divisor \(B\) on the line
is reduced. Write \(\mathcal R_P(u)\) for the norm of the
radical of the integral ideal \((P(v))\mathfrak c^{-n}\)
using the content convention of \eqref{content17}. This definition
also works in odd degree, and \(u\) will always be off \(B\).
For a finite set \(S\) of finite primes put \(A_S=\prod_{v\in S}Nv\)
and let \(\mathcal R_{P,S}\) omit those primes from \(\mathcal R_P\).
For fixed \(S\) the estimate below follows from the curve
estimate in \cite[Proposition~9.1]{ma21} by restricting the weighted
sum to a shell. We give a proof with a chain of diagonals
and one infinite place. The dependence on a varying \(S\)
will allow us to reuse primes at successive steps of a tuple.

\begin{proposition}[Counting by radical deficit]\label{repulsion21}
Assume \textup{(TVP)}. For \(H\ge2\), \(W\ge1\),
\[
 \#\{u\in\mathbb P^1(F)\setminus B:H/2<H_F(u)\le H,\
                 \mathcal R_{P,S}(u)\le W\}
 \ll_{F,P,\epsilon} (H A_S)^\epsilon\max\{1,W/H^{n-2}\}.
\]
The bound is uniform in \(W,S\). It suffices to use a single
power of the line depending on \(n,\epsilon\).
\end{proposition}
\begin{proof}
Fix an integer \(k\ge2\). On \(Y=(\mathbb P^1)^k\) let
\(D_0\) be the sum of the coordinate pullbacks of \(B\) and
let \(D_1\) be the sum of the \(k-1\) consecutive diagonals
\(u_i=u_{i+1}\). Each divisor separately has simple normal
crossings. For \(D_1\) the differences along any consecutive
block form part of a coordinate system, using the same affine
chart for coordinates equal at the point under consideration.
The union need not have normal crossings. Take an embedded
log resolution \(\pi:X\to Y\) in characteristic zero, isomorphic
away from this union, and let \(D\) be its reduced total
inverse image. We can take \(X\) projective.
Write \(K_{X/Y}\) for the divisor of the Jacobian. Both
\[
 E_i=K_{X/Y}+D-\pi^*D_i\qquad(i=0,1)
\]
are effective. Indeed a local generator of top differentials
with logarithmic poles on \(D_i\) is a wedge of ordinary
differentials and \(dt/t\) for boundary parameters. Its
pullback has at most logarithmic poles along \(D\), since
a pulled back boundary parameter is a unit times a monomial
in local equations of \(D\). This proves effectivity over
the algebraic closure and hence over \(F\).
In particular,
\[
 K_X+D=\pi^*(K_Y+D_0)+E_0,\qquad
 E_0=E_1+\pi^*D_1-\pi^*D_0 .
\]

We spell out the local comparison. Outside a fixed finite
set of places all divisors and identities above extend to
proper models, with the effective differences still effective.
This follows by spreading out the maps and their finitely
many divisor and section identities. In particular if the
reduction of a lift \(x\) meets \(D\) but its image misses
\(D_0\), the local height of \(E_0\) is at least \(\log Nv\),
since \(K_{X/Y}\) is effective. Otherwise this local height is
nonnegative. The primes where the image meets \(D_0\) are
among those charged to at least one \(\mathcal R_P(u_i)\).
For primes in \(S\) the whole truncated sum costs at most
\(\log A_S\), regardless of \(k\). We keep the places of bad
reduction fixed throughout, independently of \(S\).
Choose one infinite place \(w\), with weight \(n_w=1\) at
a real place and \(2\) at a complex place. Using the model functions at
good places and continuous metrics elsewhere, with local
heights including the local weights, gives
\[
 h_{E_0}(x)\ge N^{(1)}(D,x)-\log A_S-\sum_{i=1}^k\log\mathcal R_{P,S}(u_i)
                         +\lambda_{E_0,w}(x)-O(1).
\]
At every discarded place the lower bound by a constant follows
from effectivity and compactness. At \(w\) the second expression
for \(E_0\) gives
\[
 \lambda_{E_0,w}(x)\ge
 \sum_{i<k} n_w \log\frac1{\operatorname{dist}_w(u_i,u_{i+1})}
 -\sum_{i=1}^k n_w\log\frac1{r(u_i)}-O(1),
\]
where \(r(u)\) is the minimum of one and the chordal distances
to the geometric roots at \(w\). Indeed local heights for
the diagonal are given by the normalized determinant, and
only one root can be arbitrarily close since \(B\) is reduced.

The error height in \textup{(TVP)} may be bounded by
\(C_k\log H+O(1)\) away from a further proper closed set on
\(Y\). To see this, embed \(X\) by a very ample bundle and
express the rational inverse of \(\pi\) by fixed forms of a
common degree in Segre coordinates on a dense open set. The
height estimate follows from evaluation of these forms.
Use the inequality with coefficient small enough to make
the resulting error at most \(\nu\log H+O(1)\), for any
fixed \(\nu>0\). Since \(K_Y+D_0\) has multidegree
\((n-2,\ldots,n-2)\), the preceding inequalities imply
\[
 k(n-2)\log H+\lambda_{E_0,w}(x)
       \le k\log W+\log A_S+\nu\log H+O(1)
\]
outside a fixed proper closed subset of \(Y\), independent of
\(H,W,S\). Here we include the image of the exceptional set of
\textup{(TVP)}, which is closed and proper by properness and
dimension, and we also exclude all equal-coordinate diagonals.

Put \(s=\max(0,\log W/\log H-n+2)\). If \(s\ge2\) the
trivial height count suffices. Otherwise partition the points
being counted according to \(R/2<r(u)\le R\) with dyadic \(R\).
There are \(O(\log H)\) bins, since the local height for \(B\)
is at most \(n\log H+O(1)\) by the global height and the lower
bounds at the remaining places. In each bin cover the
neighborhoods of the roots by \(O_{F,P}(H^\gamma)\) cells
of chordal diameter \(O_F(R H^{-\gamma/n_w})\), where
\(\gamma=s+\epsilon\log(HA_S)/(2\log H)\). This follows by subdivision in one
real or one complex coordinate, including the bin at \(R=1\).
For a tuple from one cell we have
\[
 \lambda_{E_0,w}(x)\ge (k-1)\gamma\log H
                -n_w\log(1/R)-O(1)
       \ge \big((k-1)\gamma-n\big)\log H-O(1).
\]
Take \(\nu=1\) and \((k-1)\epsilon/2>n+4\). Then
\((k-1)\gamma-n>ks+1+\log A_S/\log H\) with a uniform positive margin.
For large \(H\) every tuple in the cell must lie in the
fixed proper closed set above.

A nonzero polynomial vanishing on that set in an affine chart
cannot vanish on a Cartesian power of more elements than its
maximum individual degree, by successive univariate
interpolation. Removing the one point at infinity if necessary,
each cell therefore contains \(O_{F,P,\epsilon}(1)\) directions.
Summing and absorbing the logarithm proves the assertion.
\end{proof}

\begin{corollary}[The cost of new primes]\label{newcost21}
Assume \textup{(TVP)}. Suppose \(q\mid n\), \(q>1\) and
\(\lambda_q=n(1-1/q)-2>0\). For \(L\ge1\) put
\(G=L^{1/n}\). Write \(U_q(u)=T_q(P(v))\) and put
\(D(U)=\prod_{v\in U}Nv\). Uniformly for \(S\) as above and
\(Z\ge1\), the number of directions satisfying
\[
           D(U_q(u)\setminus S)\le L,\qquad H_F(u)>ZG
\]
is
\[
 \ll_{F,P,q,\epsilon}(2LA_S)^\epsilon(1+G^2 Z^{-\lambda_q}).
\]
Omitting the height test gives \(O_\epsilon((2LA_S)^\epsilon G^2)\).
Consequently, for separable forms \(P,Q\) of degree \(n\) on the
surface \(P(X_0,X_1)=Q(X_2,X_3)\ne0\), the union estimate and
moment formula of Theorem~\ref{arbitrary11} hold without a height
restriction with \(\alpha=2/n\), also when \(n=q=4\).
In particular for octics the union exponent is \(1/4\) for
each \(q=2,4,8\) and every fixed tuple length.
\end{corollary}
\begin{proof}
Clear any denominators by a fixed \(q\)-th power. The condition
\(q\mid n\) makes the test intrinsic. Write
\(\mathfrak b=(P(v))\mathfrak c^{-n}\), so
\(N\mathfrak b\ll_{F,P}H_F(u)^n\) by evaluation on balanced
coordinates. At a prime of positive order \(e\) the radical
exponent one is at most \(e/q+(1-1/q)\mathbf1_{q\nmid e}\).
Therefore
\[
 \mathcal R_{P,S}(u)\ll H_F(u)^{n/q} L^{1-1/q},\qquad
 \mathcal R_P(u)\ll H_F(u)^{n/q}(A_S L)^{1-1/q}.
\]
For one copy of the line with boundary \(B\), \textup{(TVP)}
gives \(H_F(u)^{n-2-\xi}\ll_\xi\mathcal R_P(u)\)
for every \(\xi>0\), restoring the finitely many exceptional
directions. With \(0<\xi<\lambda_q\) this implies
\begin{equation}\label{maxnew21}
 H_F(u)\ll_\xi (A_S L)^{(1-1/q)/(\lambda_q-\xi)} .
\end{equation}
Thus only \(O_{F,P,q}(\log(2A_S L))\) dyadic heights occur,
taking \(\xi=\lambda_q/2\). On a shell with upper endpoint
\(H\ge ZG\) Proposition~\ref{repulsion21} bounds the count by
\[
 \ll_{\epsilon'}(HA_S)^{\epsilon'}
       \big(1+H^{-\lambda_q}L^{1-1/q}\big)
 \le (HA_S)^{\epsilon'}\big(1+G^2 Z^{-\lambda_q}\big)
\]
up to the same implied constant. The bounded heights cost
\(O_F(1)\). Choose \(\epsilon'\) small compared with
\(\epsilon\) using \eqref{maxnew21}, then sum. The count
below \(G\) is \(O_F(G^2)\) by Lemma~\ref{cells16}.

For a prefix of a tuple take \(S\) to be its union, so
\(A_S\le Y\). Round the new cost up dyadically to \(L\le2Y\).
The preceding bound without height test costs
\(O_{\epsilon'}(Y^{2\epsilon'}L^{2/n})\) for the first direction.
For \(n\ge5\) the second direction and the relative scalar cost
\(O_{\epsilon'}(Y^{\epsilon'})\) by the prime-divisor argument
in the proof of Theorem~\ref{arbitrary11}, since the full
support has norm at most \(Y\). The only smaller degree with
\(q\mid n\) and \(\lambda_q>0\) is \(n=q=4\). After fixing the
first representative and hence its value \(b\), apply
Lemma~\ref{pairdescent} to \(Q\) with the full exponent \(4\).
The curve \(b y^4=Q(t,1)\) has genus \(3\), and every second
direction lifts, using a chart with nonzero denominator. Thus
the cost is at most \(4C^{1+|T_4(b)|}\ll_{\epsilon'}Y^{\epsilon'}\),
including the relative scalar. Multiply these estimates over
the \(j\) stages. The product of the \(L\)'s is at most
\(2^jY\), and the number of dyadic choices is logarithmic to
a fixed power. Shrinking \(\epsilon'\) proves the union bound.
The last paragraph of that proof now applies verbatim with
\(2/n\) in place of \(2\beta\), since the resulting exponent
is strictly below each allowed \(\theta\).
\end{proof}

\subsection{A canonical inequality on a single cyclic cover}\label{coversec24}

There is a different input for these counting problems. It has
empty boundary and the degree of the algebraic points is at most
\(q\), independently of the number of coordinates. This is a
specialization of the ordinary bounded-degree inequality in
\cite[Conjecture~2.1]{vojta24}. The passage from a counting
problem to ramification on a cover is classical, see
\cite[Theorem~3.1]{vojta24}. Here a single radical of a
\emph{product} suffices. We specify the variety and the dimension
needed for the octic application.

Let \(P\) be a separable binary form of degree \(n\), let \(q>1\)
divide \(n\), and write
\(\theta_q=1-1/q,\ \lambda_q=n\theta_q-2>0\).
Let \(B\) be the zero divisor on the line. Choose \(k\ge3\)
and on \(Y_0=(\mathbb P^1)^k\) let \(D_0\) be the sum of its
coordinate pullbacks. Blow up the \(n\) geometric points
\((b,\ldots,b)\), \(b\in B\), then the strict transform of
the small diagonal. Write \(\pi:Y_1\to Y_0\) for the composite
and \(E_B,E_\Delta\) for the two exceptional divisors, using
strict transform for the first. Take the normalization of \(Y_1\)
in the extension defined generically by
\[
                  z^q=\prod_{i=1}^k P(t_i,1).
\]
The right side is a section of a \(q\)-th power on \(Y_0\),
so the extension is independent of the affine charts. A simple
branch component gives an Eisenstein valuation, also geometrically.
Choose a smooth projective resolution \(f:X\to Y_1\) of this cover
that is unchanged on its smooth locus, and put \(p=\pi f\).
The map \(f\) includes the normalization map.

We use the following hypothesis \(\mathrm{K}(P,q,k)\).
For one ample height \(h_A\) on this fixed \(X\) and every
\(\epsilon>0\), outside a proper closed subset,
\[
 h_{K_X}(x)\le
 \frac{\log N_{F/\Q}\mathfrak d_{F(x)/F}}{[F(x):F]}
       +\epsilon h_A(x)+O_\epsilon(1)
\]
for points over \(p(x)\in Y_0(F)\) off the branch divisor and
the small diagonal. These points have degree at most \(q\)
over \(F\). Heights on algebraic points are absolute logarithmic
heights multiplied by \([F:\Q]\), so the fixed ground discriminant
is absorbed by the constant. This is a conditional input in its
own right. No truncated counting function occurs in it.

\begin{lemma}[Discrepancy and ramification]\label{coverdisc24}
For the preceding construction,
\[
 K_X\sim_{\Q}p^*(K_{Y_0}+\theta_qD_0)
                +(k-2)f^*E_\Delta+E
\]
with \(E\) an effective rational divisor. If \(p(x)=(u_1,\ldots,u_k)\)
is as in the hypothesis, then
\[
 \frac{\log N_{F/\Q}\mathfrak d_{F(x)/F}}{[F(x):F]}
 \le\theta_q\log D\left(\bigcup_i U_q(u_i)\right)+O_{F,P,q}(1).
\]
Here \(U_q(u)=T_q(P(v))\) for any representative \(v\), and
\(D\) denotes the product of prime norms.
\end{lemma}
\begin{proof}
The strict transform \(D'\) of \(D_0\) together with \(E_B\)
has simple normal crossings. After the first blowup the small
diagonal meets the exceptional projective space in the direction
\([1:\cdots:1]\) in common local parameters. This direction
avoids the coordinate hyperplanes, and the strict diagonal
is transverse to the exceptional divisor. Thus the second
blowup preserves the stated normal crossings. We have
\[
 \pi^*D_0=D'+kE_B,\qquad
 K_{Y_1/Y_0}=(k-1)E_B+(k-2)E_\Delta
\]
by the codimensions of the smooth centers. At a prime divisor
of \(X\) let \(b,d\) be the orders of \(f^*E_B,f^*D'\).
The cover equation gives \(q\mid kb+d\), since changes of
trivialization alter orders by multiples of \(q\).
Write \(a\) for the Jacobian order of \(f\). Then \(a\ge0\)
and \(a\ge b+d-1\): pulling back a top differential with
simple logarithmic poles on the normal crossings divisor gives
at most a simple pole along this prime. Indeed each logarithmic
differential has singular part a multiple of the same local
\(dt/t\), so two such parts wedge to zero. After subtracting
the two specified terms from \(K_X\), the remaining coefficient
is
\[
       a+(k/q-1)b-\theta_q d .
\]
It is nonnegative for \(b+d=0\) and otherwise is at least
\((kb+d)/q-1\ge0\). This proves the first assertion.

The field is generated by one \(q\)-th root of the product
of the values in \(F^\times\). Away from \(q\), a valuation
divisible by \(q\) gives an unramified extension, since after
rescaling the equation is a root of a unit with invertible
derivative. Elsewhere away from \(q\) the extension is tame
and every ramification index is at most \(q\). The normalized
different contribution is the local-degree weighted average
of \(1-1/e\) times the log norm, hence at most the stated
charge. At places over \(q\) there are only finitely many
local classes modulo \(q\)-th powers by Hensel's lemma on
deep units, giving a bounded total. Cancellation of valuations
between factors can only decrease the charge.
\end{proof}

\begin{proposition}[A bound in fixed dimension]\label{covershell24}
Assume \(\mathrm{K}(P,q,k)\) and put \(\nu_k=k/(k-2)\).
For a finite set \(S\) and \(H\ge2,\ L\ge1\), the number of
directions off \(B\) with \(H/2<H_F(u)\le H\) and
\(D(U_q(u)\setminus S)\le L\) is
\[
 \ll_\epsilon H^\epsilon
  \left(1+
  \left(\frac{A_S^{\theta_q/k}L^{\theta_q}}{H^{\lambda_q}}\right)^{\nu_k}
  \right),\qquad A_S=\prod_{v\in S}Nv .
\]
Moreover \(H_F(u)^{\lambda_q-\epsilon}\ll_\epsilon
D(U_q(u))^{\theta_q}\) for every such direction. Constants
are uniform in \(S,H,L\).
\end{proposition}
\begin{proof}
On a dense open set the ample height upstairs is bounded by
\(O(1+\sum_i h_F(u_i))\). Indeed in affine charts a lift is
given by the coordinates and one root \(z\), with
\(qh_F(z)\le n\sum_i h_F(u_i)+O(1)\). A projective embedding
of the resolution is given generically by fixed rational
functions of these coordinates, and the elementary height
bounds for sums, products and reciprocals apply. Remove
the images of all excluded closed subsets upstairs, including
the supports of exceptional terms when needed. They are proper
closed subsets downstairs by properness and dimension. Enlarge
this fixed excluded set by the branch locus, the diagonals
and coordinate infinities.

For an arbitrarily small \(\xi>0\), the hypothesis and
Lemma~\ref{coverdisc24} yield off this set
\begin{equation}\label{jointcover24}
 (\lambda_q-\xi)\sum_i h_F(u_i)+(k-2)h_{E_\Delta}(\pi^{-1}(\mathbf u))
 \le \theta_q\log D\left(\bigcup_i U_q(u_i)\right)+O_\xi(1).
\end{equation}
Here the height of \(E\) is bounded below by effectivity,
and \(K_{Y_0}+\theta_q D_0\) has multidegree
\((\lambda_q,\ldots,\lambda_q)\). The second term on the
left is bounded below as well. If
\((\lambda_q-\xi)h_F(u)-\theta_q\log D(U_q(u))\) exceeds a
sufficiently large constant, the entire \(k\)-fold Cartesian
power of the set of such directions must lie in the fixed
excluded set. As in Proposition~\ref{repulsion21}, univariate
interpolation bounds its cardinality by a constant. Increasing
the original constant absorbs these finitely many exceptions.
This proves the individual assertion using the same \(X\).

For the shell choose an infinite place \(w\) with weight \(n_w\)
as in Lemma~\ref{cells16}. Group the directions by
\(R/2<r(u)\le R\) with dyadic \(R\), where \(r\) is the
truncated distance to the roots at \(w\) used in
Proposition~\ref{repulsion21}. There are \(O(\log(2H))\) bins
by the height bound for a fixed divisor. Each bin is covered
by \(O(J)\) cells of diameter \(O(RJ^{-1/n_w})\) for any
real \(J\ge1\). For points in one cell,
\[
             h_{E_\Delta}(\pi^{-1}(\mathbf u))\ge\log J-O(1).
\]
Indeed the small diagonal ideal pulls back to
\(\mathcal O(-E_B-E_\Delta)\): at the first centers each
linear difference takes one exceptional factor and the
remaining equations cut out the strict transform. The local
height of this ideal at \(w\) equals the negative weighted
logarithm of the largest chordal distance to \(u_1\), up to
a bounded term, by its affine difference generators. The
local height of \(E_B\) is at most \(n_w\log(1/R)+O(1)\),
using the distance of \(u_1\) to the nearest root. Subtraction
gives the claim since the other local heights of the effective
divisor \(E_\Delta\) are bounded below with summable constants.

The union on the right of \eqref{jointcover24} costs at most
\(A_S L^k\). Choose
\[
 J=C_\xi\max\left\{1,
      \left(A_S^{\theta_q/k} L^{\theta_q}
                   H^{-\lambda_q+\xi}\right)^{\nu_k}\right\}
\]
with \(C_\xi\) sufficiently large. Every tuple from one cell
then belongs to the excluded set. Interpolation again bounds
the number of directions per cell. Choose \(\xi\) small and
absorb the logarithmic number of bins to finish.
\end{proof}

For instance assuming \(\mathrm{K}(P,q,k)\) for arbitrarily
large \(k\) gives Corollary~\ref{newcost21} for this \(P,q\).
Indeed only logarithmically many shells occur by the individual
bound. Choose \(k\) so large that both \(A_S^{\theta_q/(k-2)}\)
and \(L^{2\theta_q/(k-2)}\) cost arbitrarily small powers of
\(A_SL\). The remaining term \(L^{\theta_q}/H^{\lambda_q}\)
is at most \(G^2 Z^{-\lambda_q}\) for \(H\ge ZG\), where
\(G=L^{1/n}\). This gives both bounds there and the identical
tuple argument applies. We next keep the dimension fixed.

\begin{lemma}[Recovering the cost at the first exceptional divisor]\label{oldcover24}
In Proposition~\ref{covershell24}, if \(k\ge 2q-1\), one may
replace the shell estimate by
\[
 \ll_\epsilon (HA_S)^\epsilon
       \left(1+\left(\frac{L^{\theta_q}}{H^{\lambda_q}}\right)^{\nu_k}\right).
\]
\end{lemma}
\begin{proof}
In the coefficient calculation of Lemma~\ref{coverdisc24},
when \(b\ge1\) we have
\((kb+d)/q-1\ge(k/q-1)b\). Hence \(E\) contains
\((k/q-1)f^*E_B\), and the left side of
\eqref{jointcover24} may include the additional term
\((k/q-1)h_{E_B}(\pi^{-1}(\mathbf u))\).

At the primes of \(S\) outside a fixed bad set record the
exact subset in \(U_q(u)\) and at each such prime record
the root to which \(u\) reduces. The choices number at most
\((1+n)^{|S|}\ll_\epsilon A_S^\epsilon\). Write \(M_0\) for
the product of the norms in this recorded subset. For any
tuple within one choice, all its coordinates reduce to the
same branch point at each recorded prime. The ideal of the
first blowup centers pulls back to \(\mathcal O(-E_B)\).
Indeed the second center is not contained in the first
exceptional divisor. Thus at each such place the associated
local height is at least \(\log Nv\), by evaluating generators
of the ideal in primitive local charts. We can omit the
finitely many primes where the centers or these ideal
identities have bad reduction. At the remaining places
effectivity gives the usual summable lower bounds. It follows
that \(h_{E_B}\ge\log M_0-O(1)\). The right side of
\eqref{jointcover24} costs at most
\(\theta_q\log(M_0L^k)+O(1)\). Since \(k/q-1\ge\theta_q\),
the old cost cancels. Repeat the cell argument within each
choice with \(A_S\) replaced by one and sum over the choices.
\end{proof}

\begin{lemma}[Medium divisors and large primes]\label{covermedium24}
Take \(q=2,\ n=2g+2\ge6\). Assume \(\mathrm{K}(P,2,k)\)
with \(k\ge4\) and put \(\sigma=4/3\). Alternatively, if
\(P\) splits over \(F\), put \(\sigma=8/7\) with no height
hypothesis in this lemma. Under the archimedean restrictions
of Lemma~\ref{cells16} with product \(R\), fix a squarefree
ideal \(\mathfrak l\) of norm \(M\). The number of directions
of height at most \(H\ge2\) with
\(\mathfrak l\mid\mathfrak a(u)\) and
\(N\mathfrak m(u)\ge V\ge1\) in \eqref{content17} is
\[
  \ll_\epsilon (HM)^\epsilon
       \left(H^\sigma+\frac{H^2R}{MV}\right).
\]
\end{lemma}
\begin{proof}
In the divisor step of Lemma~\ref{sqtail16} use the modulus
\(\mathfrak l\mathfrak e^2\) for
\(\mathfrak e\mid\mathfrak m(u)\). The required divisibility
holds even at shared primes by \eqref{content17}, and the
same local Hensel argument bounds the number of classes by
\(O_\epsilon((M N\mathfrak e)^\epsilon)\). Summing over
\(\min(V,H^{2-\sigma})\le N\mathfrak e\le H^\sigma\)
gives the desired bound. In the split case the remaining
directions satisfy Lemma~\ref{split16} by the divisor argument
there, so we can discard the extra condition for these.

For \(\sigma=4/3\) the missing divisor implies a prime factor
of \(\mathfrak m(u)\) of norm \(>H^{4/3}\), by multiplying
successive primes below \(H^{2/3}\) as in Lemma~\ref{sqtail16}.
On a subshell of upper height \(H'\le H\), evaluation of the
form gives \(N\mathfrak a(u)\ll (H')^n/H^{8/3}\).
Use Proposition~\ref{covershell24} with \(S=\varnothing\)
and this last bound for \(L\), ignoring empty shells. Since
\(\lambda_2=n/2-2\), the resulting cost is at most
\[
 \ll_\epsilon H^\epsilon
  \left(1+\big((H')^2/H^{4/3}\big)^{\nu_k}\right)
 \ll_\epsilon H^{4/3+\epsilon},
\]
using \(\nu_k\le2\). Sum with a smaller preliminary loss.
This part works for every branch orbit size.
\end{proof}

\begin{proposition}[The tuple exponent from one cover]\label{covertuple24}
Assume \(\mathrm{K}(P,2,k)\) and take either \(k\ge4\) with
\(\sigma=4/3\), or \(k\ge3\) and \(P\) split with
\(\sigma=8/7\). If
\[
                 1+\frac4{k(g-1)}<\frac2{\sigma},
\]
the unrestricted conclusions of Theorem~\ref{arbitrary11}
hold for odd supports with \(\alpha=2/n\), and also for
\(T_{q'}\) with any even divisor \(q'\) of \(n\).
For all octics \(k=5\) suffices, and for split octics
\(k=3\) suffices.
\end{proposition}
\begin{proof}
Put \(T=L^{1/n}\). We prove that for \(S\) already used,
the number of directions with \(D(U_2(u)\setminus S)\le L\)
is \(O_\epsilon((2A_S L)^\epsilon T^2)\).
Record the exact old subset of \(U_2(u)\) and denote its
ideal by \(\mathfrak l\), of norm \(M\). The number of subsets
is \(O_\epsilon(A_S^\epsilon)\). Then \(N\mathfrak a(u)\le ML\).
All heights are polynomially bounded in \(2A_S L\) by
Proposition~\ref{covershell24}. It suffices to prove the bound
per dyadic shell, with arbitrarily small preliminary losses.
For \(H^2\le MT^2\), Lemma~\ref{lattice11} gives it immediately
after prescribing a root at each old prime outside the fixed
bad set, at cost \(O_\epsilon(M^\epsilon)\).

Suppose \(H^2>MT^2\). Fix \(a\) strictly between the two
endpoints in the statement. If \(H>T^a\), apply
Lemma~\ref{oldcover24}, which applies since \(q=2\)
and \(k\ge3\). Its nonconstant term before losses satisfies
\[
 \big(T^{n/2}H^{-(g-1)}\big)^{\nu_k}
 = \big(T^2(T/H)^{g-1}\big)^{\nu_k}
 \le T^2
\]
by the choice of \(a\). If \(H\le T^a\), group the
archimedean distances of \eqref{normshell17} dyadically as
in Lemma~\ref{tight16}, writing \(R\) for their product
after rounding. There are only logarithmically many choices
to a fixed power by \eqref{normshell17} and integrality.
In each such cell
\(N\mathfrak m(u)\gg H^{n/2}R^{1/2}(ML)^{-1/2}\).
Use Lemma~\ref{covermedium24} with this lower bound or one,
whichever is larger. Its two terms before losses are bounded by
\[
 H^\sigma\le T^2,\qquad
 \frac{H^2R}{M V}\ll H^{2-n/2} T^{n/2}(R/M)^{1/2}\le T^2 .
\]
This concludes the direction count. Round the new products
up dyadically at each stage and apply the second-direction
and moment arguments in Theorem~\ref{arbitrary11}.
For even \(q'\) each \(T_{q'}\) contains \(T_2\), so the tuple
bound follows by inclusion, and the ideal argument applies
to the actual \(T_{q'}\)-unions.
\end{proof}

\subsection{Unrestricted twists under truncated counting}\label{fullsec21}
Return to the notation of Theorems~\ref{gran16}, \ref{height18}
and \ref{kub20}. In particular \(n=2g+2\ge6\),
\(T=Y^{1/n}\) and \(b=[F:\Q]\). In this subsection set
\(\delta=\eta/(400b)\) and \(\kappa=\delta/4\) for \(0<\eta<1\).

\begin{proposition}[All branch degrees and all heights]\label{full21}
Assume \textup{(TVP)}. For every fixed separable form \(P\)
of the indicated even degree, without restrictions on the
sizes of the branch orbits, the conclusion of
Theorem~\ref{height18} holds for all \(0<Z\le\infty\) with
\(E(T)=T^{-\kappa}\). Explicitly,
\[
 S(Y,Z;\Omega)=\frac{T^2}{|A_P|}c(Z;\Omega)+O(T^{2-\kappa})
\]
uniformly under \eqref{joint19}, including the single-orbit
conclusion with the same absolute error. The constants may
depend on \(F,P,\Sigma,\eta\). At \(Z=\infty\) there is no
height restriction. With no extra test the unrestricted
conclusions of Theorem~\ref{gran16} and
Corollary~\ref{disctwist17} follow with this saving.
Theorem~\ref{kub20} also holds in this range, including
\(Z_+=\infty\), and Proposition~\ref{normal19} holds even
with \(Z_T=\infty\) throughout.
\end{proposition}
\begin{proof}
First we record the other large-divisor estimate needed in
the sieve. For \(X\ge2\), \(M\ge1\),
\begin{equation}\label{bigsq21}
 \#\{u:H_F(u)\le X,\ P(u)\ne0,\ N\mathfrak m(u)>M\}
 \ll_\epsilon X^\epsilon(1+X^2/M).
\end{equation}
Indeed, on a shell of upper height \(H\) the radical is at most
\(N(\mathfrak a(u)\mathfrak m(u))\ll H^n/M\) by
\eqref{content17}. Apply Proposition~\ref{repulsion21} with
\(S=\varnothing\) and sum, ignoring empty shells when the
upper bound on the radical is below one.

We check the changes in the proof of Theorem~\ref{height18}
for small factors. Use the union of translates there, keeping
the minimum over qualifying directions, and put
\[
 X=T^{1+\delta},\qquad M=T^{3\delta},\qquad
 C=T^{12\delta},\qquad D=T^{4\delta}.
\]
By Corollary~\ref{newcost21} with \(q=2\), \(S=\varnothing\),
\(L=Y\) and \(Z=T^\delta\), all directions above \(X\)
with \(R_2(d)\le Y\) cost
\(O_\epsilon(T^\epsilon(1+T^{2-(g-1)\delta}))\).
This bound is independent of the desired minimum and its tests.
The cost below \(X\) of \(N\mathfrak m(u)>M\) is
\(O_\epsilon(T^{2-\delta+\epsilon})\) by \eqref{bigsq21}.
Either bound remains valid after charging a whole orbit for
each discarded direction, since its size is bounded.
The tests at the retained minimum may therefore use the
original matrices, with no requirement that every translate
of a retained vector lie in the box.

Here are the remaining margins, in powers of \(T\) saved
relative to \(T^2\), before arbitrarily small losses.
The restriction \(N\mathfrak t\le D\) in the proof of
Theorem~\ref{height18} saves \(2\delta\) on the omitted
terms by the same projective congruence bound.
For the first inversion of Proposition~\ref{directions17}
the omitted terms still force \(N\mathfrak m(u)>M\),
with multiplicity \(O_\epsilon(T^\epsilon)\) by the ideal
divisor bound. The content inversion costs
\(O(X^2M^2/C)\), saving \(4\delta\).
The lattice savings there with the moving tests, by
Lemma~\ref{proj18}, are respectively
\[
 (\eta-8\delta)/(2b)-68\delta,\qquad
 (\eta-20\delta)/2-68\delta ,
\]
the second for the joint rational test. Both exceed or equal
\(122\delta\). Only the degree bound on the number of roots
of a separable reduction enters here. The archimedean
conditions for an infinite endpoint simply omit the upper
test on the minimum. Thus the same bounded semialgebraic
family on the truncated box suffices.

Restoring content in measure again costs \(O(X^2M^2/C)\).
Restoring squarefreeness costs \(O_\epsilon(X^2M^{-1+\epsilon})\).
The volume tail and the omitted series cost respectively
\(O(T^{2-\delta/2})\) and
\(O_\epsilon(T^2 M^{-1+4/n+\epsilon})\) by \eqref{conv17},
valid for every \(n\ge6\) here. These are absolute estimates
even when all permitted residues vary. Thus the density is
exactly \eqref{heightconstant18}, evaluated at the prescribed
endpoint. At infinity the untested density is \eqref{const17}
by monotone convergence.

For collisions the retained pairs in distinct orbits cost
\(O_\epsilon(M^2 X^{7/4+\epsilon}(\log T)^{O_F(1)})\)
by the scalar and surface argument of Theorem~\ref{gran16}.
That argument uses separability and \(n\ge6\), independently
of the large-square estimate. The saving before losses is
\(1/4-31\delta/4\). Charge one retained orbit to a discarded
one in classes with only one retained orbit and some discarded
orbit, as in that proof. The stabilizer exceptions are finite.
All margins are at least \(2\kappa\), proving the formula
and exception estimate after division by the orbit order.
For the discriminant assertion apply the finitely many dyadic
rescalings in Corollary~\ref{disctwist17}, omitting the trivial
class.

For the retained exterior ideal and the ramification vector,
use the proof of Theorem~\ref{kub20} for small factors.
The two endpoint estimates above apply separately. Inserting
an arbitrary weight bounded by one on the candidate exterior
ideal leaves each absolute tail bound unchanged. For a set
\(J\) of primes where odd order is required, the one extra
digit at each such prime multiplies the lattice error by at
most \(D_J^2\), with \(D_J=\prod_{\mathfrak p\in J}N\mathfrak p\).
All other margins remain at least \(2\kappa\) before losses.
Thus, in the notation of that proof,
\(\|M_J-R_J\|_1\ll T^{-3\kappa/2}D_J^2\), using signs for
the retained coordinates. The exceptional orbits cost
\(O(T^{-\kappa})\) after normalization. Apply
Lemma~\ref{block20} with \(A=3\kappa/2\) and
\(\tau=\kappa/12\). The local probabilities are unchanged.
Finally in the proof of Proposition~\ref{normal19} for a
fixed finite endpoint, primes of norm between a fixed \(L\)
and \(T\) cost \(O(T+T^2/L)\) by the same sum over
simple roots. Larger prime squares cost
\(O_\epsilon(T^{1+\epsilon})\) by \eqref{bigsq21}.
Let \(L\) tend to infinity after \(T\) as there. The total
count just proved allows an infinite upper endpoint in the
final normalization, giving the asserted joint limit.
\end{proof}

\begin{corollary}[All heights from one quadratic cover]\label{coverall24}
Let \(P\) be any separable binary form of degree \(2g+2\),
\(g\ge2\). Choose \(k\ge4\) and \(\sigma=4/3\), or if \(P\)
splits choose \(k\ge3\) and \(\sigma=8/7\). Suppose that
\[
            1+\frac{4}{k(g-1)}<\frac2\sigma .
\]
Then \(\mathrm{K}(P,2,k)\) alone implies every conclusion
of Proposition~\ref{full21} with its stated errors. One can
take \(k=9\) for every genus, \(k=5\) for every octic and
\(k=3\) for a split octic. The points tested on each cover
have degree at most two.
\end{corollary}
\begin{proof}
We verify the three uses of truncated counting in that proof.
Keep \(\delta,\kappa,X,M\) as there. First
Lemma~\ref{covermedium24} with the unit ideal bounds the cost
of \(N\mathfrak m(u)>M\) up to \(X\) by
\[
 O_\epsilon\big(T^\epsilon(T^{(1+\delta)\sigma}+T^{2-\delta})\big)
       =O_\epsilon(T^{2-\delta+\epsilon}).
\]
Second choose \(a\) strictly between the stated endpoints
with \(a\ge 1+2\delta\) and \(a\sigma\le2-2\delta\) as shown below. The worst lower endpoint in the
general case is \(1+4/9\), since \(k(g-1)>8\) is integral.
In the split case it is \(1+4/6\), since \(k(g-1)>16/3\).
Thus \(a=13/9+1/36\) in the general case and \(a=17/10\)
in the split case always satisfy both extra requirements.
For \(X<H_F(u)\le T^a\), repeat Lemma~\ref{tight16} using
Lemma~\ref{covermedium24} with \(M=1\) in its notation.
Its bound before losses is \(O(T^{2-\delta})\), because
\(H^\sigma\ll T^{2-2\delta}\) and \(H/T\ge T^\delta\)
on the shells. Above \(T^a\) use
Proposition~\ref{covershell24} with \(S=\varnothing,\ L=Y\).
The largest nonconstant term is at most
\[
              T^{\nu_k(2-(g-1)(a-1))}.
\]
Its exponent is at most \(2-1/36\). Indeed the saving equals
\(\nu_k(g-1)(a-1-4/(k(g-1)))\). There are
\(O(\log(2T))\) shells by the individual height bound.
Consequently all directions above \(X\) cost
\(O_\epsilon(T^{2-\delta+\epsilon})\), enough for both
endpoint tests and the weighted inversions. Finally the
prime-square tail for norms above \(T\) with a fixed finite
height endpoint costs \(O_\epsilon(T^{4/3+\epsilon})\)
by Lemma~\ref{covermedium24} with the unit ideal.
This is \(o(T^2)\), as required in the normal limit.
The rest of the sieve, the orbit argument and the discriminant
rescaling in Proposition~\ref{full21} are unchanged.
\end{proof}

For the rational count following Theorem~\ref{gran16},
the same constant now applies to both signs counted together
with no height cutoff, for every squarefree \(f\) of degree
\(n-1\) or \(n\). The excluded direction at infinity costs at
most one class. Thus degrees \(6,8,10\) of the branch divisor
give powers \(Y^{1/3},Y^{1/4},Y^{1/5}\), respectively,
including irreducible forms. This addresses the rational
nonbranch-point asymptotic in \cite[Conjecture~1(ii),
author manuscript]{granville11} with the counting convention
specified here, under the higher-dimensional input. No
assertion about integral points follows from this argument.

\begin{corollary}[Moments without a cutoff]\label{moments21}
Under the assumptions of Proposition~\ref{full21} fix the
tests with \(c_\infty>0\) as in Corollary~\ref{empirical19}
and sample uniformly among all represented classes.
Put \(\lambda=g-1\). For \(0<h<\lambda\) the limit for
\(\mathbb E(W^h)\) in that corollary holds. Moreover
\[
 (\log T)^\ell\ll\mathbb E(W^\lambda)\ll_\epsilon T^\epsilon,
 \qquad
 \mathbb E(W^h)\ll_{h,\epsilon}
 T^{2(h-\lambda)/\lambda+\epsilon}\quad(h>\lambda).
\]
\end{corollary}
\begin{proof}
By \eqref{maxnew21}, \(W\ll_{\epsilon'}T^{2/\lambda+\epsilon'}\)
for any \(\epsilon'>0\). Corollary~\ref{newcost21} bounds
the probability \(\Pr(W>t)\) for \(t\ge1\) by
\(O_{\epsilon'}(T^{\epsilon'}(t^{-\lambda}+T^{-2}))\),
since each such class supplies a direction and the count is
of order \(T^2\). Integrating against \(ht^{h-1}\,dt\)
to the maximum and taking \(\epsilon'\) sufficiently small
gives the upper bounds (at equality absorb \(\log T\)).
For \(0<h<\lambda\) set \(B=T^\theta\) with
\(0<\theta<\kappa/\lambda\). Integrating from \(B\) and
adding \(B^h\Pr(W>B)\) bounds the omitted moment by
\[
 O_{h,\epsilon'}\big(T^{\epsilon'}B^{h-\lambda}
       +T^{-2+2h/\lambda+(1+h)\epsilon'}\big)=o(1)
\]
for small enough \(\epsilon'\). Apply the proof of
Corollary~\ref{empirical19} up to \(B\) with
Proposition~\ref{full21}. The truncated family has relative
size tending to one. This gives the claimed limit and, by
positivity at equality, the stated lower bound.
\end{proof}

\begin{corollary}[One cover for a prescribed moment]\label{subweight24}
Fix \(0<h<\lambda=g-1\) and the tests of
Corollary~\ref{moments21}. Take an admissible \(k\)
in Corollary~\ref{coverall24} so large that
\[
       2(\nu_k-1)<(\kappa/\lambda)(\nu_k\lambda-h),
       \qquad \nu_k=k/(k-2).
\]
Such a \(k\) exists. Then the same limit for
\(\mathbb E(W^h)\) follows from \(\mathrm K(P,2,k)\)
alone among the conjectural height inputs.
\end{corollary}
\begin{proof}
Choose \(0<\theta<\kappa/\lambda\) with
\(2(\nu_k-1)<\theta(\nu_k\lambda-h)\). The individual
bound of Proposition~\ref{covershell24} implies
\(W\ll_{\epsilon'}T^{2/\lambda+\epsilon'}\).
For \(t\ge1\) sum its shell estimate for
\(H\ge tT,\ L=Y,\ S=\varnothing\). There are only
logarithmically many shells. Each class with \(W>t\)
supplies a direction counted there and the full count
is of order \(T^2\) by Corollary~\ref{coverall24}.
Since \(Y^{1/2}=T^{\lambda+2}\), this gives
\[
 \Pr(W>t)\ll_{\epsilon'}
 T^{\epsilon'}\left(T^{-2}+T^{2(\nu_k-1)}t^{-\nu_k\lambda}\right).
\]
Here the exponent in the shell estimate can be chosen
arbitrarily small first. Integrating above \(B=T^\theta\)
including the term \(B^h\Pr(W>B)\) costs at most a
constant times
\[
 T^{-2+2h/\lambda+(1+h)\epsilon'}
    + T^{2(\nu_k-1)-\theta(\nu_k\lambda-h)+\epsilon'},
\]
which tends to zero for small enough \(\epsilon'\).
Below \(B\), the uniform error \(O(T^{-\kappa})\) in
the normalized distribution costs \(O(B^h T^{-\kappa})=o(1)\)
by integration. The limiting law has finite \(h\)-moment
by its tail in Corollary~\ref{empirical19}. This proves
convergence. Finally \(\nu_k\to1\), making the condition
possible for each fixed \(h<\lambda\).
\end{proof}

\subsection{Open questions}
Can the moving-test normal law in Corollary~\ref{law20} be
strengthened to a local limit theorem for the full count under
conditioning on intervals of least heights? What model captures
the dependence at primes of polynomial size exhibited by
Corollary~\ref{limit20}? Is deterministic centering sufficient
for arbitrarily slowly divergent sums with a moving signed test?

Corollary~\ref{coverall24} replaces truncated counting by
a particular canonical inequality in bounded degree. The
remaining issue is the dimension of the input. Can one
remove the height restriction for degree eight using
only the one-dimensional radical input, even for split forms
under \(\mathrm{ABC}_F(\lambda')\) for every
\(\lambda'>1\)? Lemma~\ref{belyi11} allows heights up to
\(T^{2+\epsilon}\), whereas the term \(T^{a\sigma}\) in
Lemma~\ref{tight16} stops saving at \(a=7/4\). It would suffice
for the leading term to show that only \(o(T^2)\) additional
classes have their least qualifying height above \(T^a\) for
some \(1<a<7/4\). This asks for control of classes with no
small representative, even if there are many large directions
on classes already counted.

Without the higher-dimensional input, for rational
irreducible sextics can the logarithmic
enlargement in Theorem~\ref{height18} be replaced by a positive
power of \(T\)? Is there a corresponding growing range over a
general number field? The expansion for the coefficient alone
does not give the requisite bound for large prime squares.

For varying tests of small mass, in what ranges can one obtain
errors smaller than \(T^2 c(Z;\Omega)\) when this quantity tends
to infinity? Even for fixed tests, can one estimate the moments
above the critical order in larger windows, including the
balanced cutoff for an irreducible sextic? The absolute error in
Theorem~\ref{height18} can there be as large as the predicted
contribution of the upper end of the window.

\section{Code and reproducibility}
The code, reference outputs and reproducibility instructions for this article are available on Zenodo at \href{https://doi.org/10.5281/zenodo.25880816}{\texttt{10.5281/zenodo.25880816}}.

The earlier suite is included as \texttt{R18\_Reproducibilidad.zip}.
From the extracted archive run \texttt{python verify\_all.py}
to compare the CPU checks with the reference outputs.
All paths to individual programs are relative to \texttt{checks/}
unless prefixed by that directory.

Here is a local example for Theorem~\ref{height18}.
Over \(\Q\) take \(P(x,z)=z(x^5-2z^5)\). The quintic is
Eisenstein at two. Any rational projective symmetry must
fix the unique rational root at infinity, hence acts by an
affine map permuting the five finite roots. Their mean is zero,
so the translation is zero. The multiplier is a rational fifth
root of unity and therefore one. In particular \(A_P\) is trivial.

For each prime \(q\ne 2,5\), the number of projective roots
modulo \(q\) is two if \(q\not\equiv1\bmod 5\), by bijectivity
of the fifth power map. Otherwise it is six if
\(2^{(q-1)/5}\equiv1\bmod q\), and one if this fails, by cyclicity.
The respective densities for one, two and six roots are
\(1/5,3/4,1/20\). Indeed adjoining a fifth root of two and
the fifth roots of unity gives a splitting field of degree
twenty, since the two degrees are coprime. On the finite roots
its Galois group acts faithfully by affine permutations of
\(\F_5\), so all twenty occur. There are four nonidentity
translations, fifteen maps with exactly one fixed point and
the identity. Chebotarev gives the claimed densities.

The program \texttt{local18.py} counts \(791\,615\), \(2\,968\,598\)
and \(197\,594\) primes in these three categories through
\(2^{26}\). It also tests all residues for \(q<5000\).
At each of \(2^{25}\) and \(2^{26}\), the ordered stream of pairs
(prime in four little-endian bytes, root count in one byte)
gave identical digests in two runs, one using Eratosthenes and the
other using PrimeLabCUDA on an RTX 3050 Laptop GPU for prime
generation and host arithmetic for the remaining steps.
The file \texttt{local18\_cuda.txt} records both checkpoints.

The script \texttt{height18.py} enumerates the two primitive
charts modulo fourth powers of five primes on three sextics and
checks the local coefficients in Proposition~\ref{tail18}. It
also verifies the balance in Corollary~\ref{logcut18} for
\(2\le g\le100\), using rational arithmetic.

Run the following programs from the \texttt{checks} directory
with Python 3.12 and assertions enabled. The polynomial calculations
use SymPy 1.14.0. For instance, \texttt{python iib17.py} prints the
three counts recorded in \texttt{iib17.txt}. Each other script also
has a reference output with the same stem.

The script \texttt{checks/iib18.py} enumerates projective lines
over finite rings, including the lines through nonprimitive
vectors. It checks the leading digit of an odd-order value and
the union of height tests for a rational involution with a
nonunit determinant. Compare the output with
\texttt{checks/iib18.txt}. These tests verify finite steps of
Theorem~\ref{height18}.

The program \texttt{checks/iib17.py} checks the two M\"obius inversions with signed residue classes modulo \(24\), projective lifting at \(5\) and \(7\), and the split divisor selection on a finite grid. These are finite identities. They do not establish asymptotic estimates.

The program \texttt{checks/support6.py} tests the three averaging rules in Corollaries~\ref{orbitsplit} and~\ref{orbitequal} on all 256 subsets of eight marks. It also tests the union multiplicity in Corollary~\ref{octmean} for a finite support model.

The script \texttt{octic\_cover.py} checks the two disjointness
resultants in Corollary~\ref{octjoint24} and the arithmetic of
the fixed-dimension bounds on a finite grid. The geometric and
height inequalities are proved or assumed separately above.

The script \texttt{pairs5.py} checks relative scalars and class compatibility for finite-field models and recomputes the resultants and discriminants used above. It does not test \textup{(TV)} or any assertion about all number fields.

The accompanying scripts \texttt{identities.py}, \texttt{octic\_classes.py} and \texttt{pencil.py} check the polynomial identities, finite coefficient models and the discriminants of the pencil. The lower bound in Theorem~\ref{manyfields} need not have the optimal exponent. The field asymptotic of Theorem~\ref{composita8} concerns its selected family. The proofs for the exceptional curves neither establish the arithmetic non-density of the whole surface nor bound the height of every rational point outside the curves.
\subsection*{Scope of the supplementary checks}
The accompanying directory \texttt{Checks26} includes Lean~4.36.0 source files for selected steps. The file \texttt{RingIdentities.lean} verifies polynomial identities for the parametrized octic over a commutative ring. The declarations \texttt{octicPlane}, \texttt{octicProduct}, \texttt{octicCross}, \texttt{octicSquare} and \texttt{octicFactor} isolate the steps of elimination. They do not imply the geometric degree computation or any of the height hypotheses.

\section*{Provenance}

ChatGPT and Codex assisted with literature searches, proof development and review, calculations, programs and drafting. The external formal proofs cited here were not independently replayed.

\end{document}